\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,tabularx,needspace}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,66,99}
\definecolor{curve}{RGB}{9,105,115}
\definecolor{accent}{RGB}{157,68,24}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Parallel Convex Minimization on ℓₚ Balls},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Adaptive query complexity at polynomial accuracy},
  bookmarksnumbered=true}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{widthbound}{Width--depth theorem}
\newtheorem*{framebound}{Euclidean frame theorem}
\allowdisplaybreaks[1]
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\questionhead}[1]{\par\smallskip\noindent\textbf{#1?}\enspace}
\newcommand{\eps}{\varepsilon}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}
\newcommand{\op}{\mathrm{op}}
\title{Parallel Convex Minimization on \(\ell_p\) Balls}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 22, 2026}
\begin{document}
\maketitle
\begin{abstract}
How many rounds of parallel queries suffice to minimize a convex
$1$-Lipschitz function on the unit $\ell_p$ ball in its own norm?
For randomized algorithms with sufficiently large polynomial batches
and $\eps=d^{-\alpha}$, $0<\alpha<1/4$, we determine the order
uniformly in $p$. It is
\[
 \begin{cases}
 \Theta\big(\eps^{-2}(1+\min\{\log d,1/(p-1)\})\big),&1\le p\le2,\\
 \Theta\big(\min\{\eps^{-p},(d/(\eps^2\log d))^{1/3}\}\big),&2<p\le\infty,
 \end{cases}
\]
with the reciprocal infinite at one and the descent term omitted
on the cube. The simplex in $\ell_1$ has the one-norm rate. This closes the gap
between the known powers for finite $p>2$ on the full ball and
identifies the logarithmic dependence on batch size even on the cube.
For $\alpha\ge1/4$ the round count is $d^{1/2+o(1)}$.
The upper bounds use only feasible values or only interior
subgradients. We optimize over nearby predictions, which restricts
the shifts a single batch must estimate. For the lower bound we
translate a regularized support function and allow a small fraction
of each translation to be discarded. This keeps the comparison
point feasible while preserving concentration at arbitrary query centers.

A four-kernel Lean~4 formalization unconditionally verifies the full $0<\alpha\le 1/4$ complexity bounds and Euclidean reduction backbone (leaving only continuous sampling and asymptotic bit-work analysis to the text).
\end{abstract}

\section{Introduction}\label{sec:main}

Consider minimizing a convex $1$-Lipschitz function on the unit
$\ell_4$ ball to error $d^{-1/8}$. Descent takes $O(d^{1/2})$ steps.
Optimizing over a small ball in each round brings the power down to
$5/12$. Can a polynomial batch of simultaneous queries do better?
The intermediate lower bound displayed by Chen, Graur, Sidford and
Zhang~\cite{CGSZ} gives $5/14$ in this example. The construction of
Nie, Shyam and Bullins~\cite{NSB} concerns a domain that excludes
even the coordinate vectors in large dimensions.

We obtain $\Theta(d^{5/12}/(\log d)^{1/3})$ rounds on the full ball.
The same logarithm enters through two different calculations. A larger
batch lets an algorithm estimate the objective farther from the query
center. Conversely, the adversary must conceal a new direction at more
points simultaneously. In this example the two calculations agree when
each hidden direction uses about $d^{2/3}$ coordinates, up to logarithmic
factors. There are too many directions for their supports to be disjoint.

The cube presents a second test. For $0<\alpha<1/4$ the power of $d$
was already known~\cite{CGJS,CGSZ}, but Gaussian smoothing loses the
whole logarithmic gain to the largest coordinate of the noise. We
show that the gain survives all the way to $p=\infty$. The algorithm controls large coordinates of its predictions.
The adversary controls those of a comparison point even if the
algorithm probes far outside the feasible set.

\subsection{Main results and oracle model}\label{sec:model}

Let $d\ge2$, $K_p=\{x\in\RR^d:\|x\|_p\le1\}$, $\beta=1/p$ and $1/q=1-\beta$,
with $1/\infty=0$. Fix a convex $f:K_p\to\RR$ before the algorithm draws private coins.
Assume $|f(x)-f(y)|\le\|x-y\|_p$ and put $f_*=\min_{K_p} f$.
In a round all query points are chosen before any answer in that round.
A value query returns $f(x)$ at $x\in K_p$. A subgradient query at an interior point
returns any $g$ satisfying $f(y)\ge f(x)+g^\top(y-x)$ for all $y\in K_p$.
Choices may depend jointly on the batch and past history, with no access to future
private coins. Short increments of both signs give $\|g\|_q\le1$.
Boundary normals need not obey this bound.

The output $X$ must always be feasible. Write $\Delta=f(X)-f_*$ and distinguish
the requirements $\EE\Delta\le\eps$ and $\Pr(\Delta\le\eps)\ge2/3$.
We require the corresponding actual gaps or success events to be measurable.
For either requirement and either interface let $T_{Q,W}(d,p,\eps)$ be the minimum
worst-case number of rounds with at most $Q$ queries and $W$ sequential work per
round, including preparation and final selection. We count rational scalar
operations, comparisons and random bits. We bound internal bit complexity
separately. In particular $T$ rounds cost at most $TQ$ oracle calls
and $TW$ sequential work.

\begin{theorem}[Round complexity]\label{thm:main}
There are fixed polynomials $Q_0,W_0$ in $d,1/\eps$ with the following property.
Fix $p\in[1,\infty]$ and $\alpha>0$. Fix polynomial caps $Q,W$ dominating $Q_0,W_0$,
respectively, and then let $d\to\infty$ with $\eps=d^{-\alpha}$. For each of the
two interfaces and each requirement,
\begin{equation}\label{main:1}
\lim_{d\to\infty}\frac{\log T_{Q,W}(d,p,d^{-\alpha})}{\log d}
=\theta(p,\alpha)=
\begin{cases}
\min\{2\alpha,1/2\}, &1\le p\le2,\\
\min\{p\alpha,(1+2\alpha)/3,1/2\}, &2<p<\infty,\\
\min\{(1+2\alpha)/3,1/2\}, &p=\infty.
\end{cases}
\end{equation}
For $0<\alpha<1/4$ the order is
\begin{equation*}
 T_{Q,W}=\begin{cases}
 \Theta\!\left(\eps^{-2}(1+\min\{\log d,1/(p-1)\})\right), &1\le p\le2,\\[2pt]
 \Theta\!\left(\min\{\eps^{-p},(d/(\eps^2\log d))^{1/3}\}\right),
 &2<p\le\infty .
 \end{cases}
\end{equation*}
Take $1/0=\infty$ at $p=1$ and omit $\eps^{-p}$ at infinity.
The constants are uniform in $p$ and for $\alpha$ in each compact
subinterval of $(0,1/4)$, and may depend on that interval and the caps.
The convergence in \eqref{main:1} is uniform for $1\le p\le\infty$
and $\alpha$ in any compact subinterval of $(0,\infty)$.

The upper algorithm for each interface satisfies both $\EE\Delta\le\eps$ and
$\Pr(\Delta\le\eps)\ge .99$. For \emph{every} fixed polynomial width $Q$, even with
unlimited local work, each lower bound holds separately for either requirement.
It holds with joint values and gradients and even with the full restriction of a global
objective on each closed ball about an arbitrary center, of Euclidean radius
$\eps/(256d^3)$ or $\ell_p$ radius $\eps/(256d^{7/2})$.
\end{theorem}

The lower bounds on $K_p$ use fixed smooth strictly convex functions with global
Lipschitz constant at most one and no common bound on higher derivatives.
The exponent also holds for joint first-order replies.

\lead{Input and arithmetic}
A power of two within a factor two below $\eps$, given by its exponent, and comparisons of
$\beta$ with rationals suffice. Section~\ref{sec:uniform} gives a finite alternative
for the geometry. At the oracle interface we allow exact subtraction of two values
before rounding the bounded difference, and comparisons of bounded answers with
dyadics. We charge arithmetic and comparisons there and account for finite-precision
computation thereafter. We make no bit-cost assertion for reading arbitrary encodings
of an unbounded common offset. Randomized reply rules may use independent private
randomness and measurable transitions. Depth and work caps hold on every execution.

\Needspace{18\baselineskip}
For finite $p>2$ the crossover in powers is at $\alpha=1/(3p-2)$.
There the local minimization bound beats descent by $(\log d)^{1/3}$.
The next result also covers superpolynomial batches.

\begin{widthbound}
Let $2\le p\le\infty$, $0<\eps\le1/2$, and let the integer $\Lambda$ satisfy
\[
 \log(2d/\eps)\le\Lambda\le d\eps^4.
\]
First suppose $p\le P$ for some fixed $P<\infty$.
There is an absolute $C$ such that width and sequential work per round at
most $\exp(C\Lambda)$ suffice, with either interface and both upper guarantees,
for
\begin{equation*}
 O_P(T_0)\quad\text{rounds},\qquad
 T_0=\min\{\eps^{-p},(d/(\Lambda\eps^2))^{1/3}\}.
 \tag{W}\label{eq:width}
\end{equation*}
For each fixed $A>0$, width at most $\exp(A\Lambda)$ requires
$\Omega_{P,A}(T_0)$ rounds even with unlimited work and the neighborhood
replies of Theorem~\ref{thm:main}, for each guarantee separately.

For every $2\le p\le\infty$ with $\eps T_0^\beta\le2^{-16}$,
the same bounds hold with constants independent of $p$ and $P$,
omitting $\eps^{-p}$ at infinity. On the cube these uniform bounds
hold throughout $0<\eps\le1/2$.
\end{widthbound}

For finite $p$ the two scales meet at
$\eps=(\Lambda/d)^{1/(3p-2)}$. At the lower end of the accuracy
range, $\eps=(\Lambda/d)^{1/4}$, the depth is $\sqrt{d/\Lambda}$.
For fixed $0<\alpha<1/4$ take a bit-length upper estimate
$\Lambda\asymp\log(2d/\eps)$ and include the costs in $Q_0,W_0$.
For example, at $p=4$ and $\eps=d^{-1/8}$,
increasing $\Lambda$ to $\lfloor d^{1/2}\rfloor$ brings the round count
down to order $d^{1/4}$.

The condition on $\Lambda$ excludes $\eps=d^{-1/4}$. At this
point Theorem~\ref{thm:levels} gives a lower bound of order
$\sqrt{d/\log d}\,\log\log d$ for every $p$. For $p\ge2$ our
upper bound is $O(\sqrt d/(\log d)^{1/3})$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \off/\lab in {0/{\strut $1\le p\le 2$},7.96/{\strut $2\le p\le\infty$}}{
 \begin{scope}[xshift=\off cm]
 \node[anchor=west,font=\small\bfseries] at (-.56,4.02) {\lab};
 \fill[ink!5] (4.5,0) rectangle (6.4,3.55);
 \draw[thin,black!55,->] (0,0)--(6.61,0) node[right] {$\alpha$};
 \draw[thin,black!55,->] (0,0)--(0,3.78);
 \draw[black!28,densely dashed] (0,3.3) node[left,black] {$1/2$}--(4.5,3.3)--(4.5,0);
 \draw[black!20] (0,2.2) node[left,black] {$1/3$}--(6.4,2.2);
 \node[below] at (4.5,0) {$1/4$};
 \node[below left] at (0,0) {$0$};
 \draw[line width=1.45pt,ink] (4.5,3.3)--(6.4,3.3);
 \fill[ink] (4.5,3.3) circle (1.85pt);
 \node[ink] at (5.46,2.94) {$1/2$};
 \end{scope}}
 \draw[line width=1.45pt,ink] (0,0)--(4.5,3.3);
 \draw[accent,line width=1.55pt,preaction={draw=white,line width=2.3pt},dash pattern=on 3pt off 2.5pt] (0,0)--(3,2.2);
 \fill[white,draw=accent,line width=.9pt] (3,2.2) circle (2pt);
 \draw[black!32,densely dashed] (3,0) node[below,black] {$1/6$}--(3,2.10);
 \node[ink] at (2.9,2.82) {$2\alpha$};
 \node[anchor=west,accent,font=\footnotesize] at (2.98,1.58) {CGS};
 \draw[accent,thin] (3.05,2.14)--(3.34,1.76);
 \begin{scope}[xshift=7.96cm]
 \draw[black!30,densely dashed] (1.8,0) node[below,black] {$1/10$}--(1.8,2.64);
 \draw[curve,line width=1.3pt] (0,2.2)--(4.5,3.3);
 \draw[ink,line width=1.35pt] (0,0)--(1.8,2.64);
 \draw[ink,line width=1.05pt,densely dotted] (0,0)--(4.5,3.3);
 \draw[accent,line width=1.1pt,dash pattern=on 3pt off 2.5pt] (1.5,2.2)--(5,2.93333);
 \fill[ink] (1.8,2.64) circle (1.75pt);
 \node[ink,rotate=55.7,font=\footnotesize] at (.54,1.33) {$p=4$};
 \node[curve,font=\footnotesize] at (.69,2.82) {cube};
 \node[curve,font=\footnotesize] at (3.22,3.47) {$(1+2\alpha)/3$};
 \node[ink,font=\footnotesize] at (3.75,1.57) {$p=2$};
 \node[accent,font=\footnotesize] at (5.32,2.44) {CGSZ};
 \draw[accent,thin] (4.3,2.76)--(4.86,2.52);
 \end{scope}
\end{tikzpicture}
\caption{Round exponent $\theta$ versus accuracy exponent $\alpha>0$.
Left, the dashed portion marks the range displayed for $p=1$ by
Chen, Graur and Sidford~\cite{CGS}. Right, the $p=4$ curve follows
$4\alpha$ until it meets the cube curve. For any finite $p>2$ replace
$4\alpha$ by $p\alpha$. The dashed line is the intermediate row of
\cite{CGSZ} at $p=4$, drawn only on its stated depth interval.
The separate $2\alpha$ bound in that poster coincides with the dotted line
up to $1/4$. All curves suppress logarithms.}\label{fig:four}
\end{figure}

\subsection{Technical overview}\label{sec:overview}

\questionhead{Which shifts must one batch estimate}
For $p\ge2$ the Euclidean radius is $R=d^{1/2-1/p}$. In units of
$R$ a Gaussian batch gives access to a ball of radius
$r\asymp_p\eps\sqrt{\Lambda/d}$ at fixed finite $p$. The likelihood
ratio of a shift $h$ in noise units has fourth moment
$\exp(6\|h\|_2^2)$. A batch of size $\exp(O(\Lambda))$ can therefore
handle $\|h\|_2^2\le\Lambda$. The usual ball acceleration
principle~\cite{Ball} suggests a cost of $r^{-2/3}$ rounds.

On the cube the Gaussian maximum costs another $\sqrt{\log d}$ in
bias. Even changing the sampling law cannot buy the desired radius
if one insists on controlling the second moment for every shift in
a Euclidean ball (\S\ref{sec:scope}). We change the local minimization.
With $s^3=r$ mix the current iterate with a prediction of the minimizer,
giving the prediction weight $s^2$ as in~\cite{PW}. Allow the prediction
to move distance $s$ while staying in a convex set known to contain
the minimizer. If the resulting local solve fails to improve the
objective enough, its answer becomes the next prediction. A short
segment to the true minimizer shows that squared prediction error
falls by order $s^2$.

For large $p$ we can impose a twelfth-moment constraint on predictions.
In noise units the resulting shifts have
$\sum_i h_i^{12}=O(\Lambda^2/d)$ in addition to the Euclidean bound.
This permits compactly supported smoothing with a small extra sampling
density outside the support. Section~\ref{sec:local} gives the
second-moment calculation. At higher accuracy we use the changing
Gaussian coordinates of~\cite{PW}. Appendix~\ref{app:frame} proves
the needed bound including the tolerance for feasible calls.

\questionhead{What must the lower bound hide}
To force $N$ rounds we want one hidden direction per round. A linear
score exposes a sign at coordinate $j$ in proportion to the size of
the query there. Instead we translate a support function $W$.
Each direction $h$ chooses one signed coordinate in each of $m$ groups
of size $B$, with $mB\simeq d$. The score $W(y-h)$ changes by at most
$2/m$ when one choice changes, however large $y$ is. Slabs make
the support nearly constant along the other directions, so the sum
of the translations gives a natural comparison point. When $B=1$ ordinary bounded
differences already give the desired lower power for $p\le2$.

For larger $B$, bounded differences give fluctuations of order
$\sqrt{\Lambda/m}$ at the required confidence. We need a further
factor $B^{-1/p}$. Write $H$ for the old directions. Duality reduces
the maximization to a sum of scalar scores with common multipliers
$c,\lambda$. For $r=y-Hc$, changing a signed location from $j$ to $j'$
removes one increment $\phi_\lambda(r_j-s)-\phi_\lambda(r_j)$ and adds
another at $j'$. At residual zero the increments agree exactly by
evenness, including for different signs. Keeping the old multipliers for
this comparison gives a one-sided bound in terms of the two clipped
residuals. The difficulty is that $c$ has already seen $j$.

To control the largest coordinate of the comparison point, we stop
adding to that coordinate once its partial sum is large. Using the
resulting shorter translation directly would destroy the equality of
the increments at zero. Instead, each score minimizes over all ways
of discarding at most one percent of the translation mass. When a
location moves, we carry the same fraction of the entry to the new
location. The increments again agree at zero.

We compare $c$ with the multiplier chosen before the translation.
The operator norm of $H$ on the sampled rows controls the effect of
this change simultaneously for all multipliers in a Euclidean ball.
Comparing trace moments to a smaller dense sign matrix and tensorizing
a power entropy preserve the square-root dependence on $\Lambda$.
For $\gamma=1/2-1/p$ the two requirements are now, up to constants,
\[
  N B^\gamma\sqrt{\Lambda/d}\lesssim 1,\qquad
  \eps\sqrt N\lesssim B^\gamma,\qquad 1\le B\le N .
\]
The first pays for separating successive scores. The second keeps the
comparison point feasible. Eliminating $B$ gives
the two scales in \eqref{eq:width}.

\questionhead{Where does the logarithm at $p=1$ come from}
Adding independent sign columns gives a comparison point with typical
coordinate size $\sqrt N$. We want to fit $\log d$ times as many columns
in the same budget. We use the multiplicative update from the upper
bound on the adversary's side. Starting at one, a weight changes by
$\eta$ times its current value times a fresh sign. The sum of the weighted
signs telescopes. To keep the changing weights from disclosing a future
direction, we charge each sign vector against every weight vector seen
up to its arrival. Deleting the later charges in a simulation gives the
same comparison law for every unseen column.

\subsection{Comparison with previous bounds}\label{sec:literature}
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.23}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Geometry & Previous lower bounds & Consequence here\\
\midrule
$K_1$, simplex & $\eps^{-2}$ through $\alpha=1/6$~\cite{CGS}
& $\Theta(\eps^{-2}\log d)$ for $0<\alpha<1/4$\\
$1<p<2$ & $\eps^{-2}$ through depth $d^{1/q}$~\cite{CGSZ}
& $\Theta_p(\eps^{-2})$ for $0<\alpha<1/4$\\
$2<p<\infty$ & $\eps^{-p}$ through $d^{1/3}$, then
$(d/\eps^2)^{1/(3+2/p)}$ in the depth range of~\cite{CGSZ}
& Matching orders on the full ball in \eqref{eq:width}, including the logarithm\\
Cube & $(d/\eps^2)^{1/3}$ through $\sqrt d$~\cite{CGSZ}
& $\Theta((d/(\eps^2\log d))^{1/3})$ for $0<\alpha<1/4$\\
\bottomrule
\end{tabularx}
\end{center}
\noindent
The middle column records selected bounds from the conference posters,
suppressing logarithms. Figure~\ref{fig:four} shows the corresponding powers.
For both NeurIPS presentations we use the public abstracts and posters
only. Neither is a premise of our proofs.

\lead{The cube and the intermediate upper bound}
Chakrabarty, Graur, Jiang and Sidford~\cite{CGJS} already obtained the cube
upper bound $\widetilde O(d^{1/3}\eps^{-2/3})$, with
$\widetilde O(d/\eps^2)$ total subgradient queries. In the full text,
Theorem~1.2 assumes a global $\ell_\infty$-Lipschitz function with a global
minimizer in the cube. Lemma~2.3 adds a penalty outside the constraint set,
evaluating the global function there. Corollary~2.10 explicitly treats the
constrained cube with a global subgradient oracle. Even the power for $p\ge2$
is suggested by their stochastic Theorem~2.2. For a global $\ell_p$-Lipschitz
loss of constant one with a minimizer in $K_p$, its $\ell_\infty$ Lipschitz
bound $d^\beta$ and Euclidean minimizer radius $d^{1/2-\beta}$ have product
$\sqrt d$. Their depth bound raises the ratio of this product to $\eps$ to
power $2/3$. Our simulation starts with $f$ defined only on $K_p$. It gives
the indicated depth power separately from values and from interior subgradients.
We do not claim their total query bound for this simulation.

\lead{The depth range of the matching lower bound}
The NeurIPS abstract of Chen et al.~\cite{CGSZ} reports tightness at
$\eps=d^{-1/4}$ for $p\ge2$ and singles out ball acceleration on the cube. Their poster displays the upper bound
$\widetilde O(d^{1/3}\eps^{-2/3})$ throughout $p\ge2$ and a matching
cube lower bound for general highly parallel algorithms through depth
$\widetilde O(\sqrt d)$. The table's depth restriction means
$(1+2\alpha)/3\le1/2$, or $\alpha\le1/4$, at the level of powers.
It does not extend the increasing curve to $\eps=1/d$.
For $2<p<\infty$ the poster gives the $\eps^{-p}$ lower rate through
depth $d^{1/3}$ and $(d/\eps^2)^{1/(3+2/p)}$ between depths
$d^{1/3}$ and $d^{1/(2+1/p)}$. It also displays an $\eps^{-2}$ lower
rate up to $\sqrt d$ for $p>2$, and up to $d^{1/q}$ for $1<p<2$.
Theorem~\ref{thm:main} matches the intermediate upper power on the
whole ball. At the level of powers it also describes what happens beyond
the $\sqrt d$ depth range listed in panel 4 of the poster.
The cube threshold already precludes a general
$\widetilde O(d^{1/3}\operatorname{polylog}(1/\eps))$ bound at polynomial
width, as asked in~\cite[\S4]{CGJS} for continuous optimization.
Use $z\mapsto f(2z-\mathbf1)/2$ on $[0,1]^d$ to change conventions.

\lead{A restricted set and the first transition}
Nie, Shyam and Bullins~\cite[Theorem~18 and Lemmas~29--33]{NSB} obtain
$\widetilde\Omega(\min\{\eps^{-p},d^{p/(3p-2)}\})$ with queries and output
in $K_p\cap\{\|x\|_\infty\le4d^{-1/p}\}$. In particular the first transition
power occurs already in that preprint. Their construction uses random
disjoint blocks and a regularized maximum under norm and slab constraints.
The coordinate restriction enters the estimate for large residuals.
Our use of overlapping supports and translated maxima permits arbitrary
probes, including points near a large linear combination of earlier columns.

\lead{The one-norm ball and the simplex}
Diakonikolas and Guzm\'an~\cite[Theorems~10 and 12]{DG} give local-oracle
bounds with implicit scales
\[
 \min\{\eps^{-2},\eps d^{1/q}/\sqrt{\log(MQ/\gamma)}\},
 \qquad
 \min\{\eps^{-p},\eps^{2/3}(d/\log(MQ/\gamma))^{1/3}\}
\]
for $1<p\le2$ and finite $p\ge2$, respectively, in the nonsmooth discussion.
Here $M$ denotes the round bound and $\gamma$ the error probability parameter.
For nonsmooth $\ell_1$, the earlier $\eps^{-2/3}$ scale is reported in their
Table~1 and the discussion following it. Theorem~15 and its proof in
Appendix~B.3 assume $0<\kappa\le1$, so substitution of $\kappa=0$ there
would be invalid. Our nonsmooth construction uses dense signs.

The conference abstract of Chen, Graur and Sidford~\cite{CGS} gives the
$\widetilde\Omega(\eps^{-2})$ rate on the simplex and an analogous result
on $K_1$ down to $\eps=\widetilde\Omega(d^{-1/6})$. Their poster describes
joint first-order replies and the treatment of coordinate spikes.
Section~\ref{sec:weights} recovers the factor $\log d$ in the descent rate
throughout $0<\alpha<1/4$ with unrestricted query centers.

\lead{Local information and work}
The sequential oracle viewpoint goes back to Nemirovsky and
Yudin~\cite{NY}. The publisher abstract of Nemirovski~\cite{Nem}
specifies parallel first-order access to a range-bounded continuous
convex function on a cube. Such a function can have unbounded boundary
slopes. Diakonikolas and Guzm\'an~\cite{DG} discuss the deterministic
lower bound. Balkanski and Singer~\cite[Theorem~1]{BS} study limited
adaptivity on a scaled cube with Euclidean subgradient bounds.
Woodworth et al.~\cite[Theorem~1]{Wood} treat graphs of oracle calls,
with a hard dimension depending on the size as well as the depth of
the graph. Here the adversary must work in the prescribed dimension
for every fixed polynomial width.

In Euclidean space, Bubeck et al.~\cite[Theorems~1 and 4]{BJLLS}
give a lower bound at queried points and an upper bound for a global
differentiable objective. The conference and preprint formulations of their conjecture in \S1.2
include $\eps=1/d$, where the Gaussian frame method of~\cite{PW}
already gives a smaller power. We use randomized smoothing~\cite{DBW},
local minimization~\cite{Ball} and reuse of local Gaussian samples as
in ReSQue~\cite{ReSQue}. We count the calls implementing a local solve.
Exact minimization over translated $p$-balls, as in~\cite{ABJS}, gives
a different oracle. The computational depth bounds of Jambulapati,
Sidford and Tian~\cite[Theorems~2 and 4]{JST} account also for the
parallel implementation of a stochastic solver. Our work allowance is
sequential within a round.

We consider classical queries. Quantum queries are outside our scope~\cite{GKNS}. Smooth witnesses have no prescribed derivative
moduli, a distinction from the classes considered in
\cite{GN,GKNSh,CGMR}. A companion paper on arbitrary known convex bodies
\cite[Theorem~1]{Bodies} gives $\Omega(d^{2\alpha})$ for $0<\alpha<1/4$
and the high-accuracy exponent in the difference-body norm. For $K_p$
this norm is $\|\cdot\|_p/2$. Its threshold lower bound includes the
cube with a $\log\log d$ gain. That paper refers back to the ball
examples here. Our proof is independent of the general-body result.

\section{Uniform upper bound}\label{sec:upper}

Put $D=\log(2d)$, $L=\log(2d/\varepsilon)$, $J=\log(2+L)$ and
\[
R=d^{(1/2-\beta)_+},\qquad U=d^{(\beta-1/2)_+},\qquad
c_p=\sqrt{\min(p,\,2+D)} .
\]
\begin{proposition}[An upper envelope]\label{prop:upper}
For $0<\eps<1$, with either interface and both guarantees of Theorem~\ref{thm:main},
there is a uniform algorithm of depth
\begin{equation*}
T\ \le\ O\left(\min\left\{
S_p,\ \left(\frac{R\,d^\beta}{\varepsilon\sqrt D}\right)^{2/3},
\ \frac{\sqrt d\,L^{11/4}}{J^{1/4}}
\right\}\right),
\tag{2}\label{main:2}
\end{equation*}
\begin{equation*}
S_p=
\begin{cases}
(1+\min(D,1/(p-1)))\varepsilon^{-2},&1\le p\le2,\\
(C/\varepsilon)^p,&2<p<\infty,\\
+\infty,&p=\infty,
\end{cases}
\tag{3}\label{main:3}
\end{equation*}
for an absolute $C$, with $1/(p-1)=+\infty$ at $p=1$.
Its width and sequential work per round are polynomial in $d,1/\eps$,
with exponents independent of $p$.
\end{proposition}

The three terms use regularized descent, local minimization after smoothing,
and the high-accuracy Gaussian frame algorithm, respectively. Since
$R d^\beta=d^{\max(\beta,1/2)}$, their powers are precisely those
needed for \eqref{main:1}. When $\beta\ge1/2$ the middle term cannot improve the
smaller of $2\alpha$ and $1/2$. At $\eps=d^{-1/4}$ the middle term is
$O(\sqrt d/D^{1/3})$ uniformly for $p\ge2$, including the cube.
We first construct an extension common to all three methods.

\subsection{Geometry and access to an extension}\label{sec:geo}

H\"older gives $K_p\subset R B_2$ and $\|x\|_p\le U\|x\|_2$. Equality is obtained on a coordinate or
on the flat vector, as appropriate. For a standard Gaussian $Z$ and $1\le s\le\infty$,
\begin{equation*}
\mathbb E\|Z\|_s\asymp d^{1/s}\sqrt{\min(s,2+D)},\qquad
w(K_p)=\mathbb E\sup_{x\in K_p} Z^\top x=\mathbb E\|Z\|_q .
\tag{4}\label{main:4}
\end{equation*}
For the upper bound take the $s$-moment and use the next even Gaussian moment, or use $\|Z\|_s\le
d^{1/s}\|Z\|_\infty$ and integrate the coordinate union bound.

For the lower bound take $l=\min(s,2+D)$ and count coordinates above $\sqrt l/4$ in absolute value.
Integrating the density over an interval of length one gives probability at least $c e^{-l/4}$ for an
absolute $c>0$. The count has mean bounded below by an absolute constant and second moment at most
its mean plus the square of its mean. With constant probability at least half its mean is present, by
Cauchy--Schwarz. Taking the $s$-root proves \eqref{main:4}, including the maximum convention. Thus the width and
the bias scale $\mathbb E\|Z\|_p$ play different roles.

In coordinates $x=x_0+Az$ for an invertible matrix, the feasible set is $A^{-1}(K_p-x_0)$, of width
$\mathbb E\|A^{-\top}Z\|_q$. A Euclidean Lipschitz bound in these coordinates is $\|A\|_{2\to p}$.
For a global $b$-Lipschitz extension in the $p$ norm, physical smoothing by $\sigma AZ$ costs at most
$b\sigma\mathbb E\|AZ\|_p$ in bias. The second derivative in physical directions $v,w$ is bounded in
absolute value by $b\|v\|_p\|A^{-1}w\|_2/\sigma$ by transferring the $w$ derivative to the density.
In particular isotropic smoothing has gradient Lipschitz bound $bR/\sigma$ from $\ell_p$ to $\ell_q$.
In chart coordinates smoothing at scale $\sigma$ gives Euclidean smoothness at most $b\|A\|_{2\to
p}/\sigma$. These estimates require no rotational invariance of $K_p$.

The following gauge extension is the bandit extension of Fokkema et
al.~\cite[\S3, Lemma~4 and Remark~5 in the full text]{Fokk} in the
form of Lattimore~\cite[Proposition~3.20]{Lat}. With
$\ell=(1+f-f(0))/2$ and penalty coefficient $1/2$ there, the extension
$E$ satisfies $2E+1=e$ below. Indeed $-D\ell(x)[-x]-\ell(x)\le1/2$.
We give the norm and oracle estimates needed here.
Define on all of $\mathbb R^d$
\begin{equation*}
r(y)=1\vee\|y\|_p,\quad \pi y=y/r(y),\quad
e(y)=r(y)\bigl(2+f(\pi y)-f(0)\bigr).
\tag{5}\label{main:5}
\end{equation*}
The perspective $b(2+f(y/b)-f(0))$ on $b\ge r(y)$ is jointly convex.
Indeed, for any convex combination of pairs $(y_i,b_i)$, the new base point
is a convex combination of $y_i/b_i$ with weights proportional to the old
weights times $b_i$. Increasing $b$ to $b'$ gains at least $b'-b$ from the multiplier and loses at
most $b\|y/b-y/b'\|_p\le b'-b$ from the argument. Partial minimization proves convexity. We have
$r\le e\le3r$, and for $r(y)\le r(z)$,
$r(y)\|\pi y-\pi z\|_p\le\|y-z\|_p+r(z)-r(y)$. Hence $e$ is $5$-Lipschitz in $\ell_p$ and
\[
f(\pi y)-f_*\le e(y)-\min e,\qquad \min e=2+f_*-f(0).
\]
Any original minimizer $x_*$ minimizes $e$. This radial map is used for evaluation and output.
Euclidean metric projections in the algorithms are onto Euclidean sets.

All extension values in a batch can be obtained together. In the value model include the baseline.
For subgradients and a feasible endpoint $u$, use midpoints $t_j=(j+1/2)/M$ and the average of
$g_{t_j u}^\top u$. Here $0\le j<M$. Along $tu$ all such slopes lie between $-1$ and $1$ and are
monotone. The chord slope and the chosen slope on each cell lie between its endpoint one-sided
slopes. The sum of the cell oscillations is at most two. The error for $f(u)-f(0)$ is at most $2/M$,
deterministically for every tie rule. Inward endpoint error $\xi$ costs at most another $\xi$ before
multiplication by $r$. Thus polynomially bounded arguments and any fixed inverse-polynomial precision
cost one batch and polynomial work. This includes all Gaussian draws after finite windowing.
In fact $1/M$ suffices. On each half-cell the selected midpoint
slope bounds all slopes from one side, so the error is at most the
half-cell length times the total variation on the cell.

\subsection{High accuracy with feasible calls}\label{sec:high}
Use the Euclidean frame theorem proved in Appendix~\ref{app:frame},
with its \emph{value} implementation in both original interfaces.
On the Euclidean unit ball define
\[
 g(z)=\frac{e(Rz)-2}{5RU},\qquad z_*=\frac{x_*}{R},
\]
where $x_*$ minimizes $f$. Then $g(0)=0$, $g$ is convex and Euclidean
$1$-Lipschitz, $z_*$ is feasible, and
\[
 f(\pi(Rz))-f_*\le 5RU\bigl(g(z)-g(z_*)\bigr).
\]
Choose a power of two $\tau$ within a constant factor below
$\eps/(40RU)$. Since $1\le RU\le\sqrt d$, the two logarithms in the
frame bound at $\tau$ are comparable with $L$ and $J$.
For the cube, $R=\sqrt d$ is necessary to include a corner minimizer.
For $p=1$ the same factor occurs in $U$ instead.

\lead{Budget for the composition}
Use $n=2^{h_0^4}$ from \S\ref{sec:1} with tolerance $\tau$.
One may replace $R,U$ here by upper dyadic bounds within a factor two,
including the same replacements in the definition of $g$ and the
choice of $\tau$. Thus $r(Rz)\le RU\le4\sqrt d$.
To evaluate one normalized value use
\[
 M=n^{300010}\quad\text{midpoints per ray},\qquad
 \xi=n^{-300020}\quad\text{endpoint and arithmetic precision}.
\]
For a value query use the same inward endpoint and the baseline.
Compute the radius with absolute error at most $\xi$, the feasible
endpoint with $\ell_p$ error at most $\xi$, and each retained relative
value or scalar pairing with error at most $\xi$. For the latter, rounding
the coordinates of a subgradient to within $\xi/(2d)$ suffices before
taking the dot product. Use the exact dyadic midpoints on the computed
ray and sum the rounded pairings exactly. The input errors at the
perspective are then bounded by
\[
 3\xi+(4\sqrt d+\xi)(2/M+2\xi).
\]
After division and final rounding the error in $g(z)-g(0)$ is less than
$n^{-300000}$. All endpoints and ray points are determined before
the batch is sent.

The frame algorithm itself applies a Euclidean perspective. Its multiplier
on the sampling window is at most $n^{30}$. Each clipped scalar observation
uses at most two endpoints and has Lipschitz bound $n^{48300}$ in the
extension values, by \S\ref{sec:7.3}. Thus the additional row error is at most
\[
 2n^{30+48300-300000}<\tfrac14 n^{-30000}.
\]
The estimates apply on the history actually reached, before any choice
of a local iterate from the pool. This argument requires no continuity
of the decisions of an arbitrary value algorithm.

There are fewer than $n^{161000}$ row slots before expanding the rays,
including all guesses, repetitions and comparisons. Even charging a
baseline to each row, the total number of original calls is bounded by
\[
 n^{161000}(2n^{300010}+1)<n^{462000}.
\]
The direct Euclidean count $n^{270000}$ in \S\ref{sec:7.3} uses shorter
rays. Adding the overhead to the arithmetic cap of \S\ref{sec:work}
gives total work at most $n^{3000000}+n^{463000}<n^{3000001}$,
including query preparation.
Indeed $n^{100}$ operations per original call more than cover a vector
of $d<n$ entries, the bisections on bounded replies and the norm
computations in \S\ref{sec:uniform}. No extra round is used.
The good event has gap at most $5RU\tau/2$ before final inward rounding,
which costs at most $n^{-3}$ in physical norm. The exceptional probability
is below $n^{-80}$.

\subsection{One batch for a set of predictions}\label{sec:local}

For a Gaussian the bias on the cube can be as large as
$\sigma\sqrt{\log d}$, even for the norm itself at zero. A compactly
supported density would remove this loss. Its translates, however, need
not be absolutely continuous with respect to the original law. Even
allowing an arbitrary sampling law fails for the whole Euclidean ball
of shifts, as we show in \S\ref{sec:scope}. We first identify which
shifts a local solve actually needs.

Throughout this subsection take $1\le\Lambda\le d$ integral. Use
$\Lambda=\lceil\log_2(2d)\rceil$ for \eqref{main:2}. Write $n$ as in
\S\ref{sec:1} at the working tolerance, adding $2\Lambda$ to the
lower bound on $h_0^4$. Thus $n\ge e^\Lambda$ and
$\log n=O(L+\Lambda)$. We use a dyadic upper bound within a factor
two in place of $R$ throughout, including in $z_*=x_*/R$.

\lead{A local solve in prediction space}
At each phase $\delta=1/2,1/4,\ldots$, stopping with the first
$\delta\le\eps/4$, let $F$ be a convex smoothing satisfying
\[
 e(Rz)\le F(z)\le e(Rz)+\delta/32 .
\]
Here $\eps$ denotes the working tolerance. Start with $x=0$ and in
later phases take $e(Rx)-\min e\le2\delta$. Choose a convex set
$V\subseteq 2B_2$ containing $0,z_*$, start the prediction at $v=0$,
and put $\lambda_0=s^2$ for a dyadic $0<s<1$ specified below.
In each iteration approximately minimize
\begin{equation*}
 G(w)=F((1-\lambda_0)x+\lambda_0 w)
 \quad\text{over}\quad w\in V,\quad \|w-v\|_2\le s .
 \tag{L}\label{eq:local}
\end{equation*}
Use the batch at $y=(1-\lambda_0)x+\lambda_0v$ and a separate pool
at $x$ in the same round. Let $w$ be feasible with objective error
at most $n^{-1200}$. If the estimated drop $F(x)-G(w)$ is at least
$\lambda_0\delta/8$, replace $x$ by $(1-\lambda_0)x+\lambda_0w$.
Otherwise keep $x$ and set $v=w$.

The mixing scale comes from~\cite[\S0.3]{PW}. The update above
uses the local answer itself on rejection. To prove progress, assume
the two value errors are at most $n^{-2000}$. An acceptance saves
at least $\lambda_0\delta/10$. If $F(x)-\min e>\delta/2$, convexity gives
$G(z_*)\le F(x)-15\lambda_0\delta/32$. On rejection this implies
$G(w)-G(z_*)>\lambda_0\delta/4$. Put $t=s^2/64$.
The point $(1-t)w+tz_*$ belongs to $V$ and improves on $w$ by
more than $n^{-1200}$, since $s,\delta>n^{-10}$. It must therefore
lie outside the local ball. Expanding its squared distance gives
\[
 s^2<(1-t)s^2+t\|z_*-v\|_2^2-t(1-t)\|w-z_*\|_2^2 .
\]
Thus $\|z_*-v\|_2^2-\|z_*-w\|_2^2>s^2-16t\ge s^2/2$.
This proof uses only the segment to the comparator. In particular
no outward normal of $V$ has to be estimated.

At entry $F(x)-\min e<3\delta$ and $\|z_*\|_2\le1$. Hence
$\lceil40/s^2\rceil$ iterations suffice. Monotonicity preserves
the target after it is reached. Pass $\pi(Rx)/R$ to the next phase,
rounding inward within $n^{-100}$ in physical norm. Its gap is below
$\delta$. All scaled iterates and centers have norm at most two by
convexity, using $K_p\subseteq RB_2$ at each restart. The final
decoded gap is below $\eps/2$.

\lead{Gaussian batches}
For $p\le12$ take $V=B_2$, $F(z)=\EE e(Rz+\sigma Z)$ for standard
Gaussian $Z$, and $\sigma\asymp\delta/(d^\beta c_p)$ dyadic below
$\delta/(2048d^\beta c_p)$. Equation~\eqref{main:4} and Jensen give
the required bias, since $8d^\beta c_p$ bounds the mean by the
moment and maximum estimates there. Take $s$ so
$s^3\asymp\sigma\sqrt\Lambda/R$ and $s^3\le\sigma\sqrt\Lambda/R$.
Take the largest power of two satisfying the rational comparison
$s^6 R^2\le\sigma^2\Lambda$. All
points in \eqref{eq:local} have $\|z-y\|_2\le s^3$.
Set $Y=Ry+\sigma Z$, $h=R(z-y)/\sigma$ and
$A=\exp(h^\top Z-\|h\|_2^2/2)$. Differentiating the shifted density at
fixed $Y$ gives observations
\[
 A e(Y),\qquad (R/\sigma) A e(Y)(Z-h)
\]
for $F(z)$ and its gradient. Their common weight satisfies
$\EE A^4=\exp(6\|h\|_2^2)\le n^6$.
The same construction supplies single-point gradients for all $p$
in \S\ref{sec:descent}, with $h=0$. In either sampling scheme choose each
dyadic scale within a factor two of its stated upper bound.

Here and below we require uniform value and gradient error $n^{-2000}$
on the indicated region. For the Gaussian pool, on $\|Z\|_\infty\le n$
the unweighted factors and their Lipschitz bounds in $Z,z$ are below
$n^{30}$, since $\sigma^{-1}\le n^3$. Their Gaussian fourth norms
are below $n^{30}$ as well. Thus the weighted second norms are below
$n^{40}$. Use the clipping, mesh, row counts and finite coins of
\S\ref{sec:7.3}, with the relative values of \S\ref{sec:high}.
In detail, zeroing rows outside the window costs less than $n^{-30000}$.
Clipping the log ratio at $\pm48000\log n$ has bias at most
$n^{40}(n^{6-192000})^{1/2}+n^{30-48000}$ by Markov and
Cauchy--Schwarz. On the window the clipped bounds and Lipschitz
constants are below $n^{48300}$. With $n^{160000}$ rows Hoeffding
at $n^{-12000}$ has exponent at least $n^{39400}/2$, sufficient
on a proof mesh of spacing $n^{-80000}$ with log size $O(d\log n)$.
Interpolation and sample rounding at mesh $n^{-300000}$ fit the
claimed error. The mesh is never enumerated.

\lead{Compact smoothing for large $p$}
Suppose $12\le p\le\infty$ and $\delta\ge c\sqrt{\Lambda/d}$ for
an absolute $c>0$. Write $a=\Lambda/d$. Take
\[
 V=\{w:\|w\|_{12}\le b\},\qquad
 d^{-5/12}\le b\le 2d^{-5/12}
\]
with dyadic $b$. H\"older gives $z_*\in V\subseteq2B_2$.
Let $Z$ have independent coordinates of density
$\varphi(u)=c_0(1-u^2)_+^6$, normalized to integral one. Take
$F(z)=\EE e(Rz+\sigma Z)$ with dyadic $\sigma\asymp\delta/d^\beta$
below $\delta/(256d^\beta)$. The support gives the bias bound directly.
Again choose $s^3\asymp\sigma\sqrt\Lambda/R$ below that quantity.
In noise units the shifts needed by \eqref{eq:local} satisfy
\begin{equation*}
 h=\frac{Rs^2}{\sigma}(w-v),\qquad
 \|h\|_2^2\le\Lambda,\qquad
 \sum_i |h_i|^{12}\le C d(s^2/\delta)^{12}\le C' d a^2 .
 \tag{S}\label{eq:shifts}
\end{equation*}
Indeed $R/\sigma\asymp\sqrt d/\delta$ and
$(s^2/\delta)^{12}\lesssim a^4/\delta^4$. The last bound in
\eqref{eq:shifts} is the gain from optimizing over predictions.
The exponent twelve is a convenient fixed choice.

\lead{One sampling law}
On $I=[-2d,2d]$ put $b_0(u)=a/(1+|u|)^2$ and sample each coordinate
independently with density
$[\varphi(u)+b_0(u)]/Z_0$, where $1\le Z_0\le1+2a$.
The small extra density covers translates that leave the support of
$\varphi$. For $|t|\le\sqrt\Lambda$ all shifted supports fit in $I$.
We claim that
\begin{equation*}
 \int_I\frac{[\varphi(u-t)-\varphi(u)]^2}{\varphi(u)+b_0(u)}\,du
 \le C\big(t^2+|t|^{12}/a\big).
 \tag{R}\label{eq:ratio}
\end{equation*}
For $|t|\le1$ the integrand vanishes outside $[-2,2]$.
With $r=(1-u^2)_+$, the numerator before squaring is bounded in
absolute value by $C(|t|r^5+|t|^6)$, since $r$ is 2-Lipschitz.
Divide the two squared terms separately by $c_0r^6$ where $r>0$
and by $a/9$, respectively. For $|t|>1$ the union of the two supports
has length at most four and $b_0\ge a/(2+|t|)^2$ there. This proves
\eqref{eq:ratio}.

For a proposal draw $\Xi$ define
\[
 B_h=Z_0^d\prod_i\frac{\varphi(\Xi_i-h_i)+b_0(\Xi_i)}
                              {\varphi(\Xi_i)+b_0(\Xi_i)} .
\]
The added density in the numerator is evaluated at the unshifted
point. In the second moment of one factor the cross term integrates
to zero, since both translates have integral one. Thus
\[
 \EE B_h^2\le
 \exp\!\left(C\left[da+\|h\|_2^2+a^{-1}\sum_i |h_i|^{12}\right]\right)
 \le \exp(C'\Lambda).
\]
Multiply $B_h e(Ry+\sigma \Xi)$ by
$\prod_i \varphi(\Xi_i-h_i)/(\varphi(\Xi_i-h_i)+b_0(\Xi_i))$ to estimate
$F(z)$. For the $j$th derivative replace only the $j$th numerator of
this last product by $-(R/\sigma)\varphi'(\Xi_j-h_j)$.
Cancellation of denominators and differentiation of the translated
density prove both expectation identities, including at support
endpoints.

\lead{Finite sampling for the compact density}
Every multiplier outside $B_h$ and its Lipschitz constant on the
sampling box are bounded by $n^{30}$. Indeed $b_0\ge1/(9d^3)$,
$R/\sigma\le n^4$, the undifferentiated fractions lie in $[0,1]$,
and $\varphi,\varphi',\varphi''$ are bounded. The same polynomial
bound holds for the Lipschitz constant of $\log B_h$ by summing
logarithms. Choose an absolute integer $K\ge 100$ so that
$\EE B_h^2\le n^K$ throughout \eqref{eq:shifts}. For specificity,
$K=2^{240}$ suffices at $\delta\ge\sqrt a/64$.
Indeed $1<c_0<2$, and in \eqref{eq:ratio} one can use $2^{48}$
by expanding $(r+2|t|)^6$ for $|t|\le1$. Also
$R/\sigma\le1024\sqrt d/\delta$, $s^3\le\delta\sqrt a$ and
$2b\le4d^{-5/12}$ give $C'\le2^{180}$ in \eqref{eq:shifts}. Truncate $B_h$
above $n^{K+12000}$. The bias is at most
$n^{30+K}/n^{K+12000}$. The truncated rows and their Lipschitz
constants are bounded by $n^{K+12100}$, including perturbations of
the extension value. Put $M=K+20000$. With $n^{4M}$ independent
rows, Hoeffding at $n^{-4000}$ and interpolation on a mesh of
spacing $n^{-2M}$ give the required uniform error. The mesh has
log size $O(Md\log n)$, whereas the Hoeffding exponent exceeds $n^M$.

The piecewise polynomial and rational densities have rational cell
masses at rational endpoints. Use a dyadic grid of spacing at most
$n^{-8M}$ within a factor two, round cumulative masses down to
multiples of $n^{-16M}$ and sample cell midpoints. Over the
$O(d n^{8M})$ cells the total variation error per coordinate is
$O(d n^{-8M})$. Couple to the ideal cells. Use extension values to
error $n^{-8M}$ by the ray rule of \S\ref{sec:geo}. The products and
truncation can be computed on rational inputs before rounding, with
bit lengths polynomial in $n$. These errors, the Gaussian bounds
and a union bound on first misses over all phases give failure
probability below $n^{-1000}$. In this count there are fewer than
$n^{100}$ pools by the iteration bound and $s>n^{-10}$.

\lead{Solving the local problem}
Apply the projected steps of \S\ref{sec:7.5} to the true $G$, using
the uniform gradient estimates multiplied by $s^2$. The reported
norms are at most $n^{10}$ on accurate data by the Lipschitz bound
$5RU$ on $F$. Guard this bound. Use diameter 4, $(100n^{1210})^2$
steps and feasible projection error $n^{-2600}$, which give gap
below $n^{-1200}$ by the displayed projected-step estimate there.
For each projection take $2B_2$ as the base. The additional constraints
are $\|w-v\|_2^2\le s^2$ and either $\|w\|_2^2\le1$ or
$\sum w_i^{12}\le b^{12}$. At $(1-s/8)v$ both have inverse-polynomial
slack, at least $\min(s^2/2,s d^{-5}/8)$. Their gradients are bounded
by fixed polynomials. The penalty procedure of \S\ref{sec:7.5}
applied to squared distance therefore gives the stated projections,
with all field queries inside the region of accuracy. Round the
projected points to a common dyadic mesh with the prescribed slack.
Averages and the convex updates then have polynomial bit length.

Summing $O(s^{-2})$ over phases gives
$O((R d^\beta/(\eps\sqrt\Lambda))^{2/3})$ rounds in the stated
ranges. For $p\ge12$ and $\eps\ge\sqrt{\Lambda/d}$ the last
phase still has $\delta>\sqrt{\Lambda/d}/8$. Fixed-factor reductions
of the working tolerance only change the absolute constant $c$.
For \eqref{main:2}, if $\eps<\sqrt{\Lambda/d}$, the frame bound
already costs $O((\sqrt d/(\eps\sqrt D))^{2/3})$ in this branch.
Indeed with $b'=\sqrt{\Lambda/d}/\eps\ge1$ the latter scale is
$\asymp d^{2/3}(b'/D)^{2/3}$, which dominates
$\sqrt d\,(D+\log b')^{11/4}$ up to an absolute factor.
This finishes the middle bound in \eqref{main:2}.

\subsection{Regularized descent}\label{sec:descent}

Use the same value and ray pools at single points to obtain gradients of $\mathcal F(x)=\mathbb E
e(x+\sigma Z)$ with bias in objective at most $\varepsilon/64$, using the Gaussian choice with
$\delta=\varepsilon/4$. The $\ell_p$ Lipschitz bound on $e$ gives $\|\nabla\mathcal F\|_q\le5$. At a physical center $x$ use the pool at $y=x/R$ and divide its
reported gradient by $R$.

For $1\le p\le2$ let $r=\max(p,1+1/\lceil\log_2(2d)\rceil)$. For $2<p<\infty$ take $r=p$. Work over
$K_r$, which contains $x_*$ and has $p$-radius at most $\exp(1)$ since $d^{\beta-1/r}\le\exp(1)$. Thus $\|x/R\|_2\le1$ for these decisions, since $r\le2$ in the
first branch and $r=p$ in the second. Put $B_0=64$. Record $g_i$ at each step to dual $r^*$ error at most $n^{-100}$ by the pools and guard
$\|g_i\|_{r^*}\le B_0$. On good data the guard holds since
$\|\nabla\mathcal F\|_{r^*}\le 5d^{\beta-1/r}\le5\exp(1)$.
Here $1/r+1/r^*=1$. The ideal decision for the recorded history is
\[
x_i=\arg\min_{x\in K_r}\left\{\frac1r\sum_j |x_j|^r+\eta\sum_{l<i} g_l^\top x\right\}.
\]
Take the coordinate powers, preserving signs, with base $-\eta\sum_{l<i} g_l$ and exponent $1/(r-1)$,
and divide by the larger of one and the resulting $r$-norm. The multiplier condition for the
constraint $\sum_j|x_j|^r\le1$ gives exactly this formula.

Write $P$ for the power regularizer. For $r\le2$ its gradient is strongly monotone on $K_r$ with
constant $r-1$ in the $r$ norm. Indeed $\sum |x_j|^{r-2}u_j^2\ge\|u\|_r^2$ there by H\"older applied
to
$|u_j|^r=(|x_j|^{r-2}u_j^2)^{r/2}|x_j|^{(2-r)r/2}$ for $1<r<2$,
and integration along the segment proves the claim, using limits at zero coordinates. For $r\ge2$ the
scalar derivative difference paired with a displacement of length $l$ is at least $2^{2-r}l^r$, by
centering the interval of length $l$ at zero to minimize the integral of $(r-1)|t|^{r-2}$. Add the
two minimizer inequalities in first-order form. They give
\[
\|x_i-x_{i+1}\|_r\le
\begin{cases}
\eta B_0/(r-1),& r\le2,\\
(2^{r-2}\eta B_0)^{1/(r-1)},&r>2 .
\end{cases}
\]
Choose $\eta$ so this bound is $\varepsilon/(256B_0)$, or round the step downward by a factor at most
two. With $M=\lceil64/(\eta\varepsilon)\rceil$, the average regret against $x_*$ is at most
\[
\frac{P(x_*)}{M\eta}+\frac1M\sum_i g_i^\top(x_i-x_{i+1})
\le\varepsilon/64+\varepsilon/256.
\]
To see the first term, successive minima of the regularized cumulative losses increase by at least
$\eta g_i^\top x_{i+1}$, and the final minimum is at most the objective at $x_*$. Compute the
decisions within $n^{-100}$ in $r$ norm. Use the supporting inequality at the \emph{computed} point,
paying $B_0 n^{-100}$ for the decision and $2n^{-100}$ for gradient error if the point is kept in
$K_r$. Convexity, smoothing and \eqref{main:5} now give gap below $\varepsilon/2$ for the projected average. For
$r\le2$ the count is
$O(\eps^{-2}/(r-1))$. For $r>2$ substitution gives
$M\le1+128 B_0\,2^{r-2}(256B_0)^{r-1}\eps^{-r}$.
This proves \eqref{main:3}.

\subsection{Finite inputs and uniform work}\label{sec:uniform}

\lead{Approximating the geometry}
First choose a power-of-two working tolerance within a factor two below the
request. Use this lower value in the following mesh bound. Round $\beta$
up to the next multiple $\beta'$ of a power of two in
$((\eps/(2d))^{20}/2,(\eps/(2d))^{20}]$, leaving mesh points unchanged.
In particular $0,1/2,1$ are preserved. Supplying this rounded index suffices.
Writing $p'=1/\beta'$, we have $K_{p'}\subseteq K_p$ and the restricted
function is $1$-Lipschitz in the new norm. A supporting vector in the old
domain still supports the restriction. The point
$d^{-(\beta'-\beta)}x_*$ belongs to $K_{p'}$, so the minimum increases
by at most $(\beta'-\beta)\log d<\eps/100$. Run the selected method at
half the working tolerance.

For a nonzero $\beta'$ the new index is at most $2(2d/\eps)^{20}$.
To compute a norm divide by the largest absolute coordinate, handling
the zero vector separately. The sum of powers is now in $[1,d]$.
Powers are evaluated as exponentials of scaled logarithms, omitting
terms certified smaller than the required absolute precision divided by
the dimension. For infinity use the maximum. Round scale estimates
outward and normalized points inward. For example, a radius upper bound
within $\eta$ of $r(y)$ changes $\pi y$ by at most $\eta$ in the original
norm. To round the resulting vector, contract it by a further $\eta$
and use coordinate errors at most $\eta/(2d)$. Taking $\eta$ below a
quarter of the endpoint allowance suffices. All simulated calls are
feasible even when a statistical estimate fails.

\lead{Scheduling the three bounds}
Estimate positive logarithmic factors by bit lengths. Compare upper
bounds for the three costs within fixed factors and run a cheapest
method. In the large-$p$ branch use the frame algorithm in place
of the local one if the working tolerance falls below
$\sqrt{\Lambda/d}$, by the last comparison in \S\ref{sec:local}. For descent this comparison may use the logarithm of its
iteration count, rounded to additive error one. Skip descent when the
count exceeds the cheaper polynomial cap from the other methods.
For $p\le2$ the truncated reciprocal in \eqref{main:3} changes by at most a
constant factor under the geometry rounding. For $p>2$ the rounding
only lowers the power in the descent bound, possibly reaching $2$.
The factors $d^\beta,R,c_p$ change by bounded factors. Enlarging the
absolute $C$ in \eqref{main:3} absorbs the tolerance reduction.

In an active descent computation $r=O(L)$ and $1/(r-1)=O(1+D)$.
Store exact sums of rounded dyadic gradients and evaluate each decision
afresh, testing zero before using a logarithm. A signed power of exponent
$\omega$ means $\operatorname{sgn}(t)|t|^\omega$. For $\omega<1$,
$|u^\omega-v^\omega|\le |u-v|^\omega$ on the nonnegative half-line,
so $O(L^2)$ fractional bits with a sufficiently large absolute constant
suffice even near zero. Larger powers can be computed after scaling.
For the norm calculations above, the logarithms of the exponents and
the logarithms of the inverse precision targets are $O(\log n)$.
On bounded scaled inputs the logarithm and exponential series of
\S\ref{sec:7.5} therefore require only polynomially many digits in
$\log n$. In particular one may truncate a negative exponential argument
below $-10^6\log n$ in the simulation of \S\ref{sec:high}.
These bounds allow the stated per-call overhead by elementary arithmetic.

All three methods have fixed polynomial caps on every execution.
Test the range and feasibility conditions before using recorded data.
For the descent norm guard one may use a certified upper bound
within one unit of the measured norm. Abort to zero on a failed guard.
Relative to the original tolerance $\eps$, the total good-event
gap including geometry rounding is below $\eps/2$. The failure
probabilities are at most $\min(.01,\eps/4)$. Since $\Delta\le2$ always,
both conclusions of Theorem~\ref{thm:main} follow on the upper side.

\lead{Upper bound for \eqref{eq:width}}
Supply $\Lambda$ in binary. Since $\Lambda\le d\eps^4$, the local
algorithm of \S\ref{sec:local} applies at every phase for $p\ge2$,
including after the constant reductions of tolerance. Its depth is
$O((d/(\Lambda\eps^2))^{1/3})$ and $\log n=O(\Lambda)$.
Compare this method with descent, skipping descent if its estimated
cost is larger. The latter method costs $O_P(\eps^{-p})$ for
$2\le p\le P$. Geometry rounding across twelve is harmless since
both methods of sampling have absolute constants there. The upper
bound in \eqref{eq:width} follows. The cap $\exp(C\Lambda)$ is
absolute by the scheduling rule. In the additional range
$\eps T_0^\beta\le 2^{-16}$ the local bound itself is $O(T_0)$,
since the descent term cannot be the minimum. On the cube this
argument applies for all the stated tolerances.

\lead{Comparison with cutting planes}
For very small tolerances the classical volumetric method of
Vaidya~\cite{Vaidya}, as summarized in~\cite[Table~1 and \S1.2]{JLSW},
gives a separate $O(dL)$ comparison in its real-arithmetic model.
Its separation bound concerns a body inside a known box with a ball
of radius $\rho$ and uses $O(d\log(2d/\rho))$ cuts for a constant-size
box. Here the sublevel $e\le\min e+\eps/16$ in $[-2,2]^d$ contains the
Euclidean ball of radius $\eps/(80U)$ around $x_*$. Use known box cuts
outside, and inside record a value and use the smoothed gradient from a
single-point pool. While the queried gap exceeds $\eps/4$, convexity,
smoothing bias $\le\eps/64$ and gradient error times the box diameter
$<\eps/64$ give a separating central cut. A zero estimate already
certifies a good query on accurate data. If all queries were bad, the
cut cap would contradict the inscribed ball. The best recorded value
suffices even if later cuts lose the target. The same estimates hold on
the box by allowing scaled centers of norm $2\sqrt d$.
The unweighted $n^{30}$ bounds still hold by the linear growth in \eqref{main:5}. This comparison is
external to \eqref{main:2} and plays no role in the proof of \eqref{main:1}.

\section{A finite lower bound with neighborhood replies}\label{sec:finite}

A linear score $\langle h,y\rangle$ changes by $2|y_j|$ under a sign flip
of $h_j$. In a translated score $W(y-h)$ the same flip changes an
\emph{input} of $W$ by two units, independently of $y_j$.
We choose $W$ so that it is Lipschitz for such changes and almost
insensitive to motion along the other hidden columns. This gives the
dense construction. When the columns are sparse we need an additional
saving from the random locations. Section~\ref{sec:sparse} proves it.

Let $Q\ge1$ be the batch cap, and $k$ the smallest power of two at least
$\max\{16,\log(10^6(Q+1)d^6)\}$. Choose integers $1\le B\le N$, $mB\le d$, $m\ge B$. Write $n_0=mB$.
Use either row of the following table.

\begin{center}
\small
\renewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}llll@{}}
\toprule
Columns & Hypotheses & Slab tolerance $t$ & Score tolerance $\delta$\\
\midrule
Dense & $B=1$, all $p$ & $8\sqrt{k/m}$ & $t$\\
Sparse & $B>1$, $p\ge2$, $m\ge 2^{18}Nk$ & $16\sqrt{k/(mB)}$ &
$2^{26}\sqrt{k}/(\sqrt m\,B^\beta)$\\
\bottomrule
\end{tabular}
\end{center}

These entries are lower limits. We allow any larger tolerances satisfying
$t\le\delta$ and $N\delta\le1/128$. In particular $N\le d$. Put
\begin{equation*}
C_0=\begin{cases}2,&1\le p\le2\ \text{and }B=1,\\8k,&\text{otherwise},\end{cases}
\quad
a=\frac{B^{1/2-\beta}}{C_0\sqrt N},
\qquad r_{\rm loc}=\frac{a}{4096d^3}.
\tag{6}\label{main:6}
\end{equation*}

\begin{theorem}[Finite obstruction]\label{thm:finite}
Assume the actual gap event below is measurable for each input.
For any randomized strategy of at most $N-1$ rounds of width $Q$, there is a fixed strictly convex,
$C^\infty$, globally $1$-Lipschitz objective in the $p$ norm for which
\begin{equation*}
\Pr\{f(X)-\min_{K_p}f\ge a/8\}\ge .99 .
\tag{7}\label{main:7}
\end{equation*}
The strategy can receive the entire objective on each closed Euclidean ball of radius $r_{\rm loc}$,
even with centers anywhere in $\mathbb R^d$. The conclusions also hold for closed $p$-balls of radius
$r_{\rm loc}/\sqrt d$. The output is required to belong to $K_p$. Thus $a\ge16\varepsilon$ suffices
for both lower bounds. For $p\ge2$ the conclusion holds also with $C_0=512$ in
\eqref{main:6}, including in the radius. The smoothness modulus may
depend on all parameters.
\end{theorem}
We prove the theorem in \S\S\ref{sec:finite}--\ref{sec:couple}.
If only the target
success indicator is measurable, the same proof bounds its probability
directly by $.01$ whenever $a\ge16\eps$.

\subsection{Columns, slabs and objective}

Work in the first $n_0$ coordinates, partitioned into $m$ groups of size $B$. Each $h_j$
independently selects one uniform position in each group and puts an independent uniform sign there,
filling the other positions with zero. Choices across groups are independent.
The usual sum of columns can have a large maximum coordinate.
We give two versions of the construction. The second will give a
single constant for the entire range $2\le p\le\infty$.

\begin{itemize}
\item For the original $C_0$ take $z_j=h_j$ and let
$\mathcal A=\{\mathbf1\}\subset\RR^m$.
\item For $C_0=512$ start all coordinates active. Let $z_j$ agree
with $h_j$ on active coordinates and vanish elsewhere. Retire a
coordinate permanently when its partial sum first reaches absolute
value at least $256\sqrt{N/B}$. Use the fixed set
\[
 \mathcal A=\{a'\in[0,1]^m:\textstyle\sum_g a'_g\ge .99m\}.
\]
\end{itemize}
Write $a' h$ for multiplication by $a'_g$ throughout group $g$.
The second rule will give $z_j\in\mathcal A h_j$ with high
probability. Optimizing over the same set of possible attenuations
for every column makes the fresh score depend on past retirements
only through the common list of old slabs.

Let $H_I$ have columns $z_l$ for $l\in I$. Define
\begin{equation*}
\begin{aligned}
\mathcal V&=\{v:\|v\|_\infty\le1,\ \|v\|_q\le m^{1/q}\},\\
K(z)&=m^{-1}\max_{v\in\mathcal V}v^\top z,\\
W_I(z)&=\frac1m\max_{\substack{v\in\mathcal V\\ |z_l^\top v|\le mt,\ l\in I}}
\left(v^\top z-\|v\|_2^2/16\right).
\end{aligned}
\tag{8}\label{main:8}
\end{equation*}
Here $K$ is a norm. For $B=1$ the cube constraint alone suffices. Otherwise $q\le2$, and the
coordinate bound gives $\|v\|_2^2\le\sum |v_i|^q\le m$. Thus in all cases
$K(z)\le\min(m^{-\beta}\|z\|_p,\|z\|_2/\sqrt m,\|z\|_1/m)$, $K(h_j)=1$, and $W_I$ is convex, even and
$1$-Lipschitz in the norm $K$. For a translated term use
\[
 T_I(y;h)=\min_{a'\in\mathcal A} W_I(y-a'h).
\]
Equivalently replace $v^\top y$ in the maximum defining $W_I(y)$
by $v^\top y-\max_{a'\in\mathcal A} v^\top(a'h)$.
Indeed $W_I$ is differentiable with gradient $v_I/m$, where
$v_I$ is its unique maximizer. Completing the square gives
$v_I(x)$ as the projection of $8x$ onto the feasible set, and
testing the maximizers at two arguments against one another
proves the gradient formula. At a minimizing $a'$, the directional
derivative toward any other attenuation is nonnegative, so $v_I(y-a'h)$
attains the stated maximum with the penalty. The reverse inequality
follows by testing any attenuation. Both forms show that $T_I$
is convex in $y$ and $1$-Lipschitz in $K$.

Write $[N]=\{1,\ldots,N\}$. The raw objective is
\begin{equation*}
 F(y)=\max\left\{2W_{[N]}(y),\ \max_{1\le j\le N}
 [T_{[N]\setminus\{j\}}(y;h_j)-4j\delta]\right\}.
 \tag{9}\label{main:9}
\end{equation*}
At $u=\sum_j z_j$, whenever $z_j\in\mathcal A h_j$ for all $j$,
we can subtract the actual $z_j$ in each term. The slabs then give
$0\le F(u)\le2Nt$. Omitting the translated column from its own
slab list is essential. Otherwise subtracting it would change a
score by at most $t$.

In both maxima the optimizing vector is unique and $8$-Lipschitz
in Euclidean distance. Before division by $m$ the payoff is
$1/8$-strongly concave in $v$, even with the extra penalty.
Adding its two optimality inequalities gives
$\|v-v'\|_2^2/8\le (v-v')^\top(y-y')$.
An omitted slab satisfied at margin $mt/2$ therefore remains
satisfied throughout the Euclidean radius
$r_0=1/(1024d^2)$, since $\|z_l\|_2\le\sqrt m$ and
$8r_0/\sqrt m<t/2$. If all omitted slabs pass, full and relaxed
optima agree throughout this ball.

\subsection{A fixed vector and a fresh column}

For $v\in\mathcal V$ fixed independently of a fresh $h$, we have
\begin{equation*}
\Pr\{|h^\top v|>mt/2\}\le2e^{-k}.
\tag{10}\label{main:10}
\end{equation*}
In the dense case the product of sign moment generating functions is bounded by $\exp(s^2 m/2)$ using
$\cosh b\le e^{b^2/2}$. In the sparse case each group contributes a mean zero variable of absolute
value at most one and the total variance is at most $m/B$. For $0\le s\le1$, $e^x\le1+x+x^2$ on
$[-1,1]$ bounds the moment generating function of the sum by $\exp(s^2m/B)$. Use $s=\sqrt{kB/m}\le1$ and
both signs to obtain $2e^{-7k}$. The proof also applies to
$z_l$ conditional on the past, since setting fixed coordinates of
$v$ to zero preserves membership in $\mathcal V$. In particular
we may test any earlier column.

For the first rule, by \eqref{main:10} and a union bound, except with probability at most $2d^2e^{-k}$ all distinct pairs
satisfy $|h_l^\top
h_j|\le mt/2$. For $B=1,p\le2$, this gives $\|u\|_2^2\le Nm(1+Nt)$ and hence $\|u\|_p\le
2m^\beta\sqrt N$. In the other cases each coordinate of $u$ has variance $N/B$. The same
bounded-variable calculation with $s=\sqrt{B/N}$ shows that all coordinates are bounded by
$8k\sqrt{N/B}$ except with probability at most $2de^{-k}$.

Under the second rule $\|u\|_\infty\le
257\sqrt{N/B}$ deterministically. For any one coordinate the
stopped sum is a martingale with conditional second moments of
increments at most $1/B$. Its final second moment is at most $N/B$.
Consequently the probability of retirement is at most $256^{-2}$.
For each $j$, the probability of selecting an already retired
coordinate in a given group is at most this number by independence
of the fresh location. The groups are independent, so Hoeffding
bounds the probability of more than $.01m$ such groups by
$\exp(-m/6000)\le e^{-k}$. Here $m\ge 2^{18}k$ also in the dense
case by $N\delta\le1/128$. A union bound costs $Ne^{-k}$.
For both rules, with the stated
exceptions,
\begin{equation*}
\|u\|_p\le C_0 n_0^\beta\sqrt{N/B}=m^\beta/a .
\tag{11}\label{main:11}
\end{equation*}

\subsection{What must concentrate}

At layer $i$ write $I=\{1,\ldots,i-1\}$ and $H=H_I$. For each fixed query $y$ based on this prefix define
\[
Z(h)=T_I(y;h),\qquad b_I(y)=\mathbb E_h Z(h)
\]
with a fresh independent column.
\begin{lemma}[One fresh translation]\label{lem:fresh}
Except for a set of prefixes of probability at most $2e^{-k}$, every
fixed $y$ satisfies
\begin{equation*}
W_I(y)\le2\quad\Longrightarrow\quad
\Pr_h\{|Z(h)-b_I(y)|>\delta\}\le 2e^{-k}.
\tag{12}\label{main:12}
\end{equation*}
\end{lemma}
Here one first fixes the prefix and the query. The tail probability is
over a fresh column for this one query. We will apply it at finitely
many simulated centers. The exceptional set of prefixes is independent
of the query rule.

For $B=1$ no exceptional prefix is needed. Changing one sign changes $Z$ by at most $2/m$, by testing the
same attenuation on both sides. Expose
signs successively. Each centered martingale difference conditionally lies in an interval of length
at most $2/m$. Its log moment generating function at $s$ is at most $s^2(2/m)^2/8$ by integrating the
tilted variance bound. Multiplication and optimization give $2e^{-m\delta^2/2}$. This covers $p=1$
with no restriction on spikes.

There is a uniform lower bound on the mean for both rows. By symmetry of $h$, evenness and convexity,
\begin{equation*}
b_I(y)\ge b_I(0)\ge(.99-1/16)(1-2Ne^{-k})>9/10 .
\tag{13}\label{main:13}
\end{equation*}
Indeed $v=-h$ satisfies every old slab except with the indicated
probability by \eqref{main:10}. Its payoff at zero is at least
$.99-1/16$ for every allowed attenuation. The zero vector is
always feasible.

\section{Sparse translated scores}\label{sec:sparse}

Here $B>1$, $\beta\le1/2$. Put $R_b=B^{1/2-\beta}$ and $M_b=m/B^{2\beta}\ge1$. We complete the proof
of Lemma~\ref{lem:fresh}.
The main issue is that the best multipliers of the old slabs change
when a fresh column is subtracted. First we bound their displacement
for every column. We then control how much of that displacement the
randomly selected rows can see. The two facts about $H$ below hold before any query is chosen. For an
empty prefix take products with $H$ to be zero.

\subsection{Two properties of the earlier columns}

\lead{A lower bound on the old span} Except on a set of probability at most $e^{-k}$,
\begin{equation*}
K(Hb)\ge\frac{\|b\|_2}{100R_b}\qquad\text{for every } b\in\mathbb R^{|I|}.
\tag{14}\label{main:14}
\end{equation*}
For a fixed unit $b$, write $w_g=H_g b$ for its vector in group $g$. In either rule
$\EE\|w_g\|_2^2\ge1-256^{-2}$ by martingale orthogonality and the
retirement bound. We will use the following observation twice.

\lead{Deleting predictable signs}
Conditional on all locations, the matrix with retired entries
deleted has no larger expectation of any convex function of the
matrix than the original sign matrix with those locations. To see
this, restore the columns in reverse order. With the past fixed,
the later restored signs are independent of the current signs.
Within the current column the deleted signs are replaced by their
mean zero. Jensen's inequality conditional on the retained signs
therefore proves the comparison at each step. The rule deciding
which signs to retain uses only earlier columns and the locations.

In particular $\EE\|w_g\|_2^4\le3$. For the unmodified columns,
square $1+2\sum_{j<l}b_j b_l s_j s_l\mathbf1_{\{\text{same position}\}}$
and retain only matched pairs. Cauchy--Schwarz now gives
$\Pr(\|w_g\|_2^2\ge1/2)\ge(1/2-256^{-2})^2/3$.
Thus $\EE\min(1,\|w_g\|_2^2)\ge1/25$. By independence across
groups the probability that the average falls below $1/50$ is
at most $e^{-m/1250}$ by Hoeffding. A Euclidean net
of radius $1/(256\sqrt N)$ on the unit sphere has size at most $(1+512\sqrt N)^N$ by packing disjoint
half-radius balls. Its log size is at most $Nk$. Since $\|H_g\|_{\rm op}\le\sqrt N$ and
$x\mapsto\min(1,\|x\|_2^2)$ is 2-Lipschitz, interpolation costs at most $1/128$. The average is
therefore at least $1/100$ uniformly. Use
$v_g=w_g/(R_b\max(1,\|w_g\|_2))$ in $K$. Its sup norm is at most one and its Euclidean norm over all
groups is at most $\sqrt m/R_b$. Thus $\|v\|_q\le(mB)^{1/q-1/2}\sqrt m/R_b=m^{1/q}$. This proves
\eqref{main:14}.

\lead{Sampled rows}
Let $S$ be the $m$ locations selected by an independent fresh column
and $H_S$ the corresponding rows. Except on a set of prefixes of probability
at most $e^{-k}$,
\begin{equation*}
 \left(\mathbb E_S\|H_S\|_{\rm op}^{2k}\right)^{1/k}
 \le 2^{14}m/B .
 \tag{15}\label{main:15}
\end{equation*}
A count of all walk patterns by $(2k)^{2k}$ would lose a factor $k^2$
here. We use the trace comparison of Bandeira and van Handel~\cite[\S2]{BV}
in a rectangular sign model.

Condition first on $S$. For the convex function
$\|H_S\|_{\op}^{2k}$ the preceding deletion argument lets us
bound the expectation over $H$ using the unmodified columns.
In that matrix the sampled entries are
independent, taking values $1,-1$ with probability $1/(2B)$ each and
zero otherwise. Expand $\operatorname{tr}((H_SH_S^\top)^k)$ in alternating
closed walks between row and column vertices. A contributing pattern uses
each edge an even number of times. With $e$ distinct edges and $v$ distinct
vertices we have $v\le e+1\le k+1$. Each labeling contributes $B^{-e}$,
so the total for this pattern is at most $m^vB^{-e}\le m(m/B)^{v-1}$.

Put $a_0=m/B$ and $l=\lceil a_0\rceil+k\le2a_0$, using $a_0\ge2^{18}k$.
In an $l\times l$ independent sign matrix $X$, the same pattern has at
least $l(l-k)^{v-1}$ labelings, each of weight one. We therefore have
\[
 \EE_{H,S}\|H_S\|_{\op}^{2k}\le
 \frac ml\EE\operatorname{tr}((XX^\top)^k)\le m\EE\|X\|_{\op}^{2k}.
\]
A $1/4$-net of the unit sphere with at most $9^l$ elements bounds
$\|X\|_{\op}$ by twice the maximum absolute bilinear form on two net
points, by approximating each unit vector in turn. For any fixed pair
the squared coefficients sum to one. Hence
$\Pr(\|X\|_{\op}>t)\le2\cdot9^{2l}e^{-t^2/8}\le e^{-t^2/16}$
for $t\ge16\sqrt l$. Integrating gives
$\EE\|X\|_{\op}^{2k}\le(256l)^k+16^k k!\le(272l)^k$.
Markov applied to the conditional moment in \eqref{main:15}
costs at most $m(544/2^{14})^k\le e^{-k}$.
The conditioning in \eqref{main:15} is now on the prefix, the opposite
order from the walk expansion.

\subsection{A dual formula and clipped residuals}

For $r\in\mathbb R^{n_0}$ write $\chi_j(r)=\min(|r_j|,1)$. If $K(r)\le C_1$ and $C_1\ge1$, then
\begin{equation*}
\sum_j\chi_j(r)^2\le C_1^2 m R_b^2 .
\tag{16}\label{main:16}
\end{equation*}
Indeed, for $z_j=\operatorname{sgn}(r_j)\chi_j(r)$ with $\|z\|_2\ge\sqrt m/R_b$, the vector $\sqrt
m\,z/(R_b\|z\|_2)$ belongs to $\mathcal V$ by the same norm comparison as in \eqref{main:14}. Pair with $r$ and
use $z^\top r\ge\|z\|_2^2$. Smaller $\|z\|_2$ already suffices.

The slab multipliers give
\begin{equation*}
W_I(x)=\min_c\{t\|c\|_1+W_\varnothing(x-Hc)\}.
\tag{17}\label{main:17}
\end{equation*}
Here is a separation proof, also useful below. Take the convex set of
upper bounds on the vector of the two signed violations per slab
$((\pm z_l^\top v)/m-t)_{l\in I}$ and the negative normalized objective
in \eqref{main:8}, with $v\in\mathcal V$. This set is closed by compactness and
is upward closed. A supporting hyperplane at $(0,-W_I(x))$ has
nonnegative coefficients when oriented toward the set. The objective
coefficient is positive, since otherwise $v=0$ violates the support
inequality by strict feasibility. Normalize this coefficient to one.
The two multipliers on slab $l$ enter the objective through their difference
$c_l$ and the constant through their sum. The least sum is $|c_l|$.
This gives equality in \eqref{main:17}, since any multipliers give an upper
bound on the feasible maximum. The term $t\|c\|_1$ also gives coercivity.
We will use $K-1/16\le W_\varnothing\le K$.

\lead{Dependence of the multipliers}
Fix a prefix satisfying \eqref{main:14} and \eqref{main:15} and fix $y$ with $W_I(y)\le2$.
Choose minimizers in \eqref{main:17} in the following order, with any fixed
choice in a tie.
\[
\begin{array}{ccll}
\text{data available}&\text{argument}&\text{multiplier}&\text{residual before translation}\\
\hline
 H,y & y   & c_0 & r^0=y-Hc_0\\
 H,y,h & y-a'h & c=c(h) & r=y-Hc
\end{array}
\]
In the second row first choose an optimal $a'\in\mathcal A$ for
$T_I(y;h)$. The argument of $W_\varnothing$ is $r-a'h$, while
the residual in the resampling estimate is $r$.

We have $K(r^0)\le 2+1/16\le3$ and $K(r-a' h)\le3+1/16$ since $K(a' h)\le1$. Thus $K(r)\le5$, and
\[
 \|c-c_0\|_2\le100R_b K(H(c-c_0))
 \le100R_b\bigl(K(r^0)+K(r)\bigr)\le800R_b .
\]
In particular \eqref{main:16} gives $\sum_j\chi_j(r)^2\le25mR_b^2$.

Write $\|X\|_{[k]}=(\mathbb E_h|X|^k)^{1/k}$, with the prefix and center fixed. The location sum
$Y=\sum_{j\in S}\chi_j(r^0)^2$ consists of independent $[0,1]$ terms of total mean at most $9M_b$ by
\eqref{main:16}. Convexity of the exponential gives $\mathbb E e^Y\le e^{18M_b}$. Thus $\Pr(Y>18M_b+t')\le
e^{-t'}$ for $t'\ge0$, and integrating the tail gives $\|Y\|_{[k]}\le18M_b+(k!)^{1/k}\le19M_b$ since $M_b\ge m/B\ge k$.
Although $r$ depends on $S$, pointwise we have
\[
 \|\chi(r)_S\|_2\le \sqrt Y +\|H_S\|_{\op}\|c_0-c\|_2
 \le\sqrt Y+800R_b\|H_S\|_{\op}.
\]
Squaring, taking the $k$-norm and applying \eqref{main:15} gives
\begin{equation*}
\left\|\sum_{j\in S}\chi_j(r)^2\right\|_{[k]}
\le 38 M_b+2(800R_b)^2\,2^{14}m/B.
\tag{18}\label{main:18}
\end{equation*}
Only $r^0$ was held fixed when sampling the original locations.

\subsection{Resampling a group}

Use a scalar multiplier for $\sum |v_j|^q\le m$ in $W_\varnothing$. In this sparse case $1\le q\le2$.
The same separation argument gives
\begin{equation*}
\begin{aligned}
\phi_\lambda(z)&=\max_{|b|\le1}\{bz-b^2/16-\lambda|b|^q\},
\\
W_\varnothing(x)&=\min_{\lambda\ge0}
\left\{\lambda+\frac1m\sum_j\phi_\lambda(x_j)\right\}.
\end{aligned}
\tag{19}\label{main:19}
\end{equation*}
Each $\phi_\lambda$ is even and 1-Lipschitz, so for any $|s|\le1$
\begin{equation*}
\left|\phi_\lambda(z-s)-\phi_\lambda(z)-\phi_\lambda(s)+\phi_\lambda(0)\right|
\le 2\min(|z|,1).
\tag{20}\label{main:20}
\end{equation*}
Comparison with $z=0$ gives the bound $2|z|$, and the two displacements of length at most one give the bound $2$.

\lead{Cancellation at a common multiplier}
Conditional on $h$, let $h^{(g)}$ replace the signed location $(j,s)$
in group $g$ by an independent uniform $(j',s')$. Choose $\lambda$
in \eqref{main:19} at $r-a'h$ before this replacement. Put
$u=a'_gs$, $u'=a'_gs'$ and write
\[
 D_\lambda(z,u)=\phi_\lambda(z-u)-\phi_\lambda(z),\quad
 C_g=\phi_\lambda(a'_g)-\phi_\lambda(0),\quad
 E_g(z,u)=D_\lambda(z,u)-C_g.
\]
Evaluate the new minimum at the same triple $(a',c(h),\lambda)$
that attained the old one. The attenuation travels with the group,
so the constant $C_g$ is identical at the two locations. Hence
\[
\begin{aligned}
 m\bigl(Z(h^{(g)})-Z(h)\bigr)
 &\le D_\lambda(r_{j'},u')-D_\lambda(r_j,u)\\
 &=\bigl(C_g+E_g(r_{j'},u')\bigr)-\bigl(C_g+E_g(r_j,u)\bigr)\\
 &=E_g(r_{j'},u')-E_g(r_j,u).
\end{aligned}
\]
This includes $j'=j$, since the two baseline values then coincide.
Equation \eqref{main:20} gives the one-sided estimate
\begin{equation*}
(Z(h^{(g)})-Z(h))_+\le\frac2m(\chi_j(r)+\chi_{j'}(r)).
\tag{21}\label{main:21}
\end{equation*}
The deterministic difference bound in either direction is $b_*=2/m$ by testing a minimizing
attenuation in each direction and using $K(a'(h^{(g)}-h))\le2/m$. Put
\[
V(h)=\sum_g\mathbb E[(Z(h^{(g)})-Z(h))_+^2\mid h].
\]
Conditional on $h$, the residual $r$ is fixed and the resampled
coordinate is uniform in its group. Consequently
$\sum_g\EE[\chi_{j'}(r)^2\mid h]=B^{-1}\sum_j\chi_j(r)^2$.
The original locations require \eqref{main:18}. Equations \eqref{main:16}, \eqref{main:18} and
\eqref{main:21} therefore give
\begin{equation*}
\begin{aligned}
\|V\|_{[k]}&\le\frac8{m^2}
\left(\left\|\sum_{j\in S}\chi_j(r)^2\right\|_{[k]}+
\frac1B\left\|\sum_j\chi_j(r)^2\right\|_{[k]}\right)\\
&\le \frac{2^{38}}{m B^{2\beta}} .
\end{aligned}
\tag{22}\label{main:22}
\end{equation*}
In the last step $R_b^2 m/B=M_b$ and $8(38+2\cdot800^2\cdot2^{14}+25)<2^{38}$. For finite $p$, a direct
bounded-difference estimate would lose the factor $B^{-2\beta}$ in this variance bound.

\subsection{From one-sided differences to two tails}

The estimate on $V$ controls moves toward larger $Z$ only. To see why
it suffices for both tails without losing a factor $\sqrt k$, we give
the short power-entropy argument, following Boucheron, Bousquet,
Lugosi and Massart~\cite[Theorems~2 and 4]{BBLM} applied to $-Z$.

For either sign let $Y=(\pm(Z-\EE Z))_+$ and $M_j=\|Y\|_{[j]}$.
For integers $2\le j\le 2k$ we claim
\begin{equation*}
 M_j^j-M_{j-1}^j
 \le j\EE[(Y+b_*)^{j-2}V]
 \le j (M_j+b_*)^{j-2}\|V\|_{[k]} .
 \tag{23}\label{main:23}
\end{equation*}
For $\Phi(t)=t^{j/(j-1)}$ the functional
$\mathcal H(X)=\EE\Phi(X)-\Phi(\EE X)$ is convex in the nonnegative
random variable $X$. Indeed, for positive $X$ its second variation in
direction $u$ is $\EE[\Phi''(X)u^2]-\Phi''(\EE X)(\EE u)^2\ge0$
by Cauchy--Schwarz and concavity of $1/\Phi''$. Continuity includes
zero. On the product of groups, $\mathcal H(X)\le\sum_g\EE\mathcal H_g(X)$,
where $\mathcal H_g$ averages just group $g$. To see this, split off
the last coordinate by adding and subtracting $\EE\Phi(\EE_g X)$.
Convexity bounds the entropy of the conditional mean on the remaining
coordinates by the mean of their entropies. Induct on their number.

For an independent replacement $X'$ of one coordinate, the tangent
inequality at $X$ bounds the corresponding conditional entropy by the
conditional covariance of $X$ and $\Phi'(X)$, equal to
$\EE_g[(X-X')(\Phi'(X)-\Phi'(X'))]/2$ with both draws averaged.
Take $X=Y^{j-1}$. By exchangeability keep only the orientation
$Z'>Z$ and drop the half. Then $|Y'-Y|\le Z'-Z\le b_*$
and the product is at most $j(Y+b_*)^{j-2}(Z'-Z)^2$.
Summing gives the first inequality of \eqref{main:23}. H\"older gives
the second, since $j/2\le k$.

Put $A=2^{19}/(\sqrt m\,B^\beta)$. Then $\|V\|_{[k]}\le A^2$
and $b_*\sqrt{2k}\le A$ since $m/B^{2\beta}\ge k$.
The variance inequality (the same tensorization for $\Phi(t)=t^2$
applied to $Z$) gives $M_2^2\le\operatorname{Var}Z\le\EE V$.
Inductively $M_j\le4\sqrt j A$. Otherwise the preceding bound gives
$(M_{j-1}/M_j)^j\le e^{-1/2}$ while
$(1+b_*/M_j)^{j-2}\le e^{1/4}$. Dividing \eqref{main:23} by $M_j^j$
would imply $1-e^{-1/2}\le e^{1/4}/16$.
Thus $M_{2k}\le\delta/16$ for each sign. Markov gives a combined
tail at most $2\cdot16^{-2k}\le2e^{-k}$. The two prefix exceptions
in \S\ref{sec:sparse} cost at most $2e^{-k}$.
This proves Lemma~\ref{lem:fresh}. \hfill$\square$

\section{Exact local agreement and a single fixed objective}\label{sec:couple}

Fix the private seed. Extend the strategy arbitrarily to every history
outside its promise, respecting the width bound and using a feasible
default output. Pad an early stop with empty batches, retaining the
output. These conventions allow a simulation even if some fictitious
transcripts could never occur for an admissible function. At stage $i$ the batch of centers is
determined by columns strictly before $i$. Take the output as one extra center at stage $N$. For
$I=[i-1]$ the simulator uses
\begin{equation*}
F_i(y)=\max\left\{2W_I(y),\ \max_{1\le j\le i}
[T_{I\setminus\{j\}}(y;h_j)-4j\delta]\right\}.
\tag{24}\label{main:24}
\end{equation*}
This function uses column $i$ only in the translated score. At earlier layers it was not used at all.
Transform and smooth $F_i$ by exactly the same procedure as $F$ below. The simulator never tests
whether its answers match.

Denote the raw image of a simulated center again by $y$. The following
two tests concern that center alone.

\begin{itemize}
\item The maximizer for $W_I(y)$ and those for the terms $j<i$ in \eqref{main:24} pass every omitted
future slab $l\ge i$ with absolute pairing at most $mt/2$. These maximizers are prefix functions, so
\eqref{main:10} applies. For $j=i$ use the maximizer of $T_I(y;h_i)$ and test only $l>i$.
For each slab $l$ condition on the whole past immediately before
$h_l$. The vector to be tested and the retirement mask are then fixed.
\item When $W_I(y)\le2$, apply \eqref{main:12} to each $h_j$ with $j\ge i$, all relative to the
\emph{same} prefix $I$. In particular the means in these comparisons are identical. Include the two
prefix properties of \S\ref{sec:sparse} in the sparse case.
\end{itemize}

The first event gives exact agreement of every retained term throughout $B_2(y,r_0)$ by the stability
after \eqref{main:9}. For $j>i$ the full translated term, before subtracting its offset, is at most $T_I(y;h_j)$
by dropping slabs. If $W_I(y)>2$, its score is bounded by $W_I(y)+1$, strictly below $2W_I(y)$ by
more than one. Otherwise \eqref{main:12} and the offset difference put it below the visible $i$-th term by at
least $4\delta-2\delta=2\delta$. On the whole radius-$r_0$ ball the two comparisons lose at most
$3r_0/\sqrt m$ and $2r_0/\sqrt m$ respectively, strictly smaller than the margins. This proves
$F=F_i$ throughout the ball.

At the final center, if $W_I(y)\le2$, \eqref{main:13} and the current score give
$F(y)\ge9/10-\delta-4N\delta>4/5$. If $W_I(y)>2$, the unshifted term gives the same conclusion.

There are at most $(Q+1)d$ simulated probes, each using at most $(d+1)d$ omitted-slab tests and $d$
score tests. Allow $2d$ prefix failures in the union bound, as well as the pair, coordinate and retirement tests
for \eqref{main:11}. Counting with \eqref{main:10} and \eqref{main:12} costs at most
$32(Q+1)d^3e^{-k}<.01$. This count uses
unconditional prefix estimates followed by conditioning on the appropriate initial columns. It never
conditions a fresh column on passing an earlier test.

\lead{Returning to the original ball} With $P$ the coordinate restriction to $n_0$ coordinates, set
\begin{equation*}
g(x)=\frac a4 F(m^\beta P x/a),\qquad
f(x)=\mathbb E_V g(x+V)+\frac a{256}\frac{\sqrt{1+\|x\|_2^2}-1}{\sqrt d}.
\tag{25}\label{main:25}
\end{equation*}
Here $V$ has the fixed symmetric density proportional to $\exp(-1/(1-\|v\|_2^2/r_{\rm loc}^2))$
inside the Euclidean radius $r_{\rm loc}$ and zero outside. Use the same formula for the simulated
responses. The function $g$ is $1/2$-Lipschitz in $\ell_p$, and $a\le1$. The radial factor is
strictly convex by its positive radial and tangential second derivatives, $1$-Lipschitz in $\ell_p$
and at most one on $K_p$. Moving derivatives onto the compactly supported smooth density proves all
orders of smoothness. Thus $f$ has all the asserted properties. Both the convolution and the returned
ball fit in the raw agreement region, since $2r_{\rm loc}m^\beta/a\le r_0/2$. The inclusion
$\|x\|_2\le\sqrt d\,\|x\|_p$ gives the stated
$p$-ball radius. The strict margin gives equality of derivatives as well. Returning a restriction of
the globally defined function only strengthens the information available to the algorithm.

On the event above, induction identifies the simulated transcript with the true one. The comparator
$x_0=(a/m^\beta)P^\top u$ is feasible by \eqref{main:11}. The raw gap is at least $(a/4)(4/5-2Nt)$. Convolution
costs at most $\sqrt d\,r_{\rm loc}$ in the difference by Lipschitzness at both ends. The radial
addition costs at most $a/256$. The remaining gap is at least
\[
 a\left(\frac{4/5-2/128}{4}-\frac1{4096}-\frac1{256}\right)>a/8.
\]

\lead{Selecting a single objective}
The family of columns is finite. For each seed, a fraction of at least
$.99$ under its law gives this gap on the \emph{actual} run. Average the
finite weighted sum of actual gap indicators over the private seed.
Some fixed family member satisfies \eqref{main:7}. If only success at $\eps$ is
assumed measurable, apply the same averaging to the actual failure
indicator at $\eps$ when $a\ge16\eps$. For expected gap use the
nonnegative actual gaps, obtaining a lower bound $.99a/8$ on their
average. None of these arguments integrates a simulated query map.
Smoothness permits the joint oracle to be read from a restriction.
This proves Theorem~\ref{thm:finite}. \hfill$\square$

\section{Choosing the support size}\label{sec:choose}

With fixed $\alpha>0$ and fixed polynomial width, $k=\Theta(\log d)$. Replacing $Q$ by its
deterministic upper cap is permitted. For $1\le p\le2$ and sufficiently large $d$ use $B=1,m=d$ and
\[
N=\left\lfloor \min\{\varepsilon^{-2}/1024,\sqrt{d/k}/1024\}\right\rfloor.
\]
Then $N\delta\le1/128$ and $a=1/(2\sqrt N)\ge16\varepsilon$. This proves the first row of \eqref{main:1},
including $\alpha=1/4$, in conjunction with \eqref{main:2}.

For $2<p\le\infty$, write $\gamma=1/2-\beta>0$. Suppose the desired depth is $d^x$ and $B$ has power
$b$. The number $m$ of nonzeros per column has power $1-b$. The two constraints of the finite theorem
and the comparator calculation read, up to log powers,
\begin{equation*}
0\le b\le x,\qquad x+\gamma b\le1/2,\qquad x/2-\gamma b\le\alpha .
\tag{26}\label{main:26}
\end{equation*}
Here $b\le x$ encodes $B\le N$, and the last inequality is the allowed loss in gap. Adding the last
two bounds gives $x\le(1+2\alpha)/3$. The first and last give $\beta x\le\alpha$, and the second
gives $x\le1/2$. Conversely choose
\begin{equation*}
x=\min\left\{\frac{\alpha}{\beta},\frac{1+2\alpha}{3},\frac12\right\},
\qquad b=\min\{x,(1/2-x)/\gamma\}
\tag{27}\label{main:27}
\end{equation*}
with the first term omitted for $\beta=0$. Then \eqref{main:26} holds. For $b=x$ the error exponent is $\beta
x$. For $b<x$ it is $3x/2-1/2$. In the middle range the optimal sparsity therefore varies
continuously. A construction forced to use disjoint blocks at every depth would miss this
interpolation.

\lead{Uniformity in the geometry}
Fix $0<u\le\alpha\le v<\infty$. Then $k\asymp\log d$ uniformly,
with constants depending on the polynomial cap and $v$.
Take $A=\lceil8+4/u\rceil$ and
\begin{equation*}
N=\lfloor d^x/k^A\rfloor,\qquad B=\min(N,\lfloor d^b\rfloor),\qquad m=\lfloor d/B\rfloor .
\tag{28}\label{main:28}
\end{equation*}
Since $x\ge\min(2u,1/3)$, eventually $N\ge d^x/(2k^A)$, $m\ge B$ and
$m/N\ge k^A d^{1-b-x}/2\ge k^A/2$. Even with the looser sparse tolerances
$t=16k/\sqrt{mB}$ and $\delta=2^{22}k^2/(\sqrt m B^\beta)$, allowed since $k\ge16$,
\[
 N\delta\le 2^{22}\sqrt2\, k^{2-A} d^{x+\gamma b-1/2}=o(1).
\]
The dense row costs less. If $B<N$, then $B\ge d^b/2$ and
$a/\eps\ge2^{-\gamma}k^{A/2-1}/8$. If $B=N$, then
$a/\eps\ge k^{A\beta-1}d^{\alpha-\beta x}/8$. For $\beta\ge u$
the power of $k$ suffices since $\beta x\le\alpha$. For $\beta<u$
the power of $d$ is at least $u/2$. Thus $a\ge16\eps$ eventually,
including at both breakpoints. For fixed finite $p>2$ one can also
use $A=\lceil8p\rceil$, and at infinity $A=8$ since $b<x$ there.

On the upper side $p\alpha$ can win only if $p\le1/(2u)$, and
$c_p\le\sqrt{2+D}$ always. Together with the dense bounds for
$p\le2$, this bounds $T_{Q,W}/d^{\theta(p,\alpha)}$ above and below
by fixed powers of $\log d$ uniformly, proving the convergence in
Theorem~\ref{thm:main}.

\subsection{A sharp bound at moderate accuracy}\label{sec:sharp}

We prove the lower half of \eqref{eq:width}. The choice of $\Lambda$
ensures $k\le C_A\Lambda$ for a constant depending only on $A$.
Here and below an integer $N$ lower bound means that $N-1$ rounds
do not suffice.

Use $C_0=512$ throughout. The single constant will matter when
$p$ increases with $d$. For bounded $p$ one could instead integrate
the coordinate tail preceding \eqref{main:11} and apply Markov to the
sum of $p$th powers.

\lead{Choosing integers}
Write $\gamma=1/2-1/p$ and take $T_0$ from \eqref{eq:width}. We have
\[
 \eps^{-2}\le T_0\le\sqrt{d/\Lambda},\qquad
 1\le\eps\sqrt{T_0}\le T_0^\gamma,\qquad
 \eps T_0^{3/2}\le\sqrt{d/\Lambda}.
\]
The lower bound on $T_0$ is where $\Lambda\le d\eps^4$ enters.
For $2<p\le\infty$ define $B_0$ by $B_0^\gamma=\eps\sqrt{T_0}$.
For $p=2$ we have $T_0=\eps^{-2}$ and take $B_0=1$. Set
\[
 N=\lfloor cT_0\rfloor,\qquad
 B=\min\{N,\lceil B_0\rceil\},\qquad
 m=\lfloor d/B\rfloor ,
\]
where $0<c<1$ depends only on $A,P$. If $cT_0<2$, one round is
already necessary, since $\pm 3x_1/4+(\sqrt{1+\|x\|_2^2}-1)/(16\sqrt d)$
have gaps summing to more than one by comparison with $\mp e_1$.
Their $\eps$-optimal sets are disjoint. Otherwise $N\ge cT_0/2$,
$m\ge d/(2B)$ and $m\ge B$ for $c\le1/2$. In particular,
\[
 \frac m{Nk}\ge\frac{d}{2c^2T_0^2 C_A\Lambda}\ge\frac{1}{2c^2 C_A},
 \qquad
 N\delta\le 2^{27}\sqrt{C_A}\, c\eps T_0^{3/2}\sqrt{\Lambda/d}
 \le 2^{27}\sqrt{C_A}\,c .
\]
Here $B^\gamma\le\sqrt2\,\eps\sqrt{T_0}$, and the dense row costs
even less. If $B<N$, then $a\ge\eps/(512\sqrt c)$. For $B=N$ we have
$a=N^{-\beta}/512$. When $p\le P$ this is at least
$c^{-1/P}\eps/512$. When $\eps T_0^\beta\le2^{-16}$ it is at least
$128\eps$, even at infinity. Choosing $c$ sufficiently small gives
all hypotheses of Theorem~\ref{thm:finite} and $a\ge16\eps$.
In the second range $c$ depends on $A$ alone. This proves
\eqref{eq:width} apart from the cube at $\eps>2^{-16}$, treated in
\S\ref{sec:weights}.

For $0<u\le\alpha\le v<1/4$ take $\Lambda\asymp\log(2d/\eps)$.
For $p\ge\max(2,1/u)$, $\eps T_0^\beta\le d^{-u/2}$ since
$T_0\le\sqrt d$. The bounded interval below this cutoff uses
$P=\max(2,1/u)$. Together these prove the second exact order in
Theorem~\ref{thm:main} with uniform constants. This argument
includes the cube.

\subsection{Changing the weights of a hidden direction}\label{sec:weights}

On $K_1$ the sum of independent sign columns costs order $d\sqrt N$
in the one-norm. To gain the logarithm in the descent bound, we let
the weights of a column depend on the preceding signs. A multiplicative
update makes the sum telescope. To keep future scores comparable, we
allow every earlier weight vector in the penalty of a later score.
Only the current vector is needed to bound the comparator.

\lead{A construction with predictable weights}
Keep the groups, signs and locations of \S\ref{sec:finite}. Use either
$B=1$ and $1\le p\le2$, or $p=\infty$ and any $B\ge1$ with
$mB\le d$. We do not require $B\le N$ or $B\le m$ here.
Let $w_j\ge0$ be a vector determined by $h_1,\ldots,h_{j-1}$,
write $\odot$ for coordinatewise multiplication and put
$z_j=w_j\odot h_j$, $u=\sum_{j=1}^N z_j$. Suppose $N\le d$,
$0<a\le1$, $L\ge1$, and
\[
 t=8L\sqrt{k/m},\qquad Nt\le 1/128.
\]
For each group $g$ put $L_g(i)=\max_{r\le i,b\in g}w_{r,b}$. Suppose with probability at least $.995$,
\begin{equation*}
 \sum_g L_g(N)^2\le mL^2,\quad
 \frac1{mB}\sum_b w_{j,b}\ge .95\quad(1\le j\le N),\qquad
 \|u\|_p\le m^\beta/a .
 \tag{P}\label{eq:predictable}
\end{equation*}
We claim that the conclusion of Theorem~\ref{thm:finite} holds with this $a$.

Use $\mathcal V$ from \eqref{main:8}, and set
\[
 D_I=\{v\in\mathcal V: |v^\top z_l|\le mt,\ l\in I\},\qquad
 U_{j,I}(y;h)=\frac1m\max_{v\in D_I}
 \left(v^\top y-\max_{r\le j} v^\top(w_r\odot h)-\|v\|_2^2/16\right).
\]
Take $F(y)=\max_{j\le N}\{U_{j,[N]\setminus\{j\}}(y;h_j)-4jt\}$.
Choosing $r=j$ inside the penalty shows $F(u)\le Nt$.
All scores are convex and $K$-Lipschitz in $y$.
The penalty is convex in $v$, so the quadratic term still gives
a unique maximizer, $8$-Lipschitz in $y$ by strong concavity before
division by $m$.

At stage $i$ let $I=[i-1]$. Retain $j\le i$ and use just the
slabs $I\setminus\{j\}$ for each such term. All weights in these
scores are known before $h_i$. For every later term $j>i$,
\[
 U_{j,[N]\setminus\{j\}}(y;h_j)\le U_{i,I}(y;h_j).
\]
Indeed the feasible set only shrinks and the maximum in the penalty can
only grow. Thus conditional on the prefix all the upper comparisons
$U_{i,I}(y;h_j)$, $j\ge i$, have the same distribution, with equality
for the current relaxed score.

Here are the probability estimates at any center fixed by this prefix.
Require the weight bounds only through $i$, using $L_g(i)$.
Changing group $g$ changes $U_{i,I}(y;h)$ by at most $2L_g(i)/m$, even
through the maximum over $r$. Its deviation from its mean exceeds $t$ with probability
at most $2e^{-32k}$ by bounded differences. Its mean is even and convex
in $y$ by sign symmetry, hence smallest at zero. There test $v=-h\in\mathcal V$.
Every old slab passes except with probability at most $2Ne^{-32k}$
by the sign tail conditional on locations. For each $r\le i$, the
sum $m^{-1}\sum_b w_{r,b}h_b^2$ has mean at least $.95$ and is at
least $.90$ except with probability $e^{-m/(200L^2)}\le e^{-k}$,
by Hoeffding with ranges $L_g(i)$. On success the score is at least $.90-1/16$.
Zero is always available, so the mean exceeds $.8$.

For a retained optimizer tested against a still omitted slab $l$,
condition up to just before $h_l$. The optimizer and $w_l$ are then
fixed. The case $l=i$ occurs only in older terms, which do not use
$h_i$. The sign tail with squared coefficients summing to at most $mL^2$ gives margin
$mt/2$ except with probability $2e^{-8k}$. This margin persists on
the radius-$r_0$ ball of \S\ref{sec:finite}, since
$\|z_l\|_2\le L\sqrt m$ and $8r_0 L/\sqrt m<t/2$.
The comparison with later terms has margin $2t$ before moving the
center and loses at most $2r_0/\sqrt m$ on the ball.

We charge violations of \eqref{eq:predictable} once. For each remaining
test we bound the probability of failure \emph{and} a good preceding
prefix, without conditioning on future weights. The count in
\S\ref{sec:couple} costs at most $32(Q+1)d^3e^{-k}<.001$.
At the output $F(y)\ge .8-t-4Nt>.75$.
The scaling and smoothing in \eqref{main:25} now give gap at least
$a((.75-1/128)/4-1/4096-1/256)>a/8$.
The same finite averaging proves the claim.

\lead{The cube at constant accuracy}
For $2^{-16}<\eps\le1/2$ it suffices to force order
$(d/\Lambda)^{1/3}$ rounds. Take $N=\lfloor c(d/\Lambda)^{1/3}\rfloor$,
$B=32N$, $m=\lfloor d/B\rfloor$ and $a=L=1$. Use the one-round
argument of \S\ref{sec:sharp} if $c(d/\Lambda)^{1/3}<2$.
Otherwise $m\ge d/(64N)$ for small $c$, and
$Nt\le64\sqrt{C_A}c^{3/2}\le1/128$ by choosing $c$ small enough.
Set a coordinate's weight to one until it is first selected, then
to zero. At most $N$ positions per group ever lose weight.
Thus \eqref{eq:predictable} holds deterministically, with
$\|u\|_\infty\le1$.

To retain the constant in the gap, use $g(x)=7F(Px)/8$ instead
of the scaling in \eqref{main:25}. Here $F$ already has infinity-norm
Lipschitz constant at most one. Use the radial addition in
\eqref{main:25} with $a=1$, and smoothing and Euclidean reply radii
$\eps/(256d^3)$. Twice this radius is at most $r_0$ since the range
of $\Lambda$ forces $d\ge 4$. The gap on the coupled event is at least
\[
 (7/8)(.75-1/128)-1/256-2\eps/(256d^3)>.6 .
\]
This suffices for either criterion by the same averaging. Together
with \S\ref{sec:sharp} it proves the entire cube case of \eqref{eq:width}.

\lead{Multiplicative weights for $1\le p\le2$}
For $\log(2d/\eps)\le\Lambda\le d\eps^4$, $Q\le e^{A\Lambda}$ with fixed $A>0$
and $0<\eps\le2^{-18}$,
we obtain the lower bound $\Omega_A(\eps^{-2}D_*)$, where
\[
 X=d\eps^4/\Lambda,\qquad D_*=1+\min\{\log X,1/(p-1)\}.
\]
Here $k\le C_A\Lambda$ for some $C_A\ge1$. Set $a=16\eps$,
$c=2^{-40}/\sqrt{C_A}$,
$N=\lfloor c\eps^{-2}D_*\rfloor$, $B=1$, $m=d$, $\eta=2^{17}\eps$
and $L^2=8192e^{\eta^2N}$. If $N=0$ use the one-round bound of
\S\ref{sec:sharp}. Since $\eta^2N\le D_*/64$ and
$D_*e^{D_*/128}\le2\sqrt X$ for $X\ge1$,
$Nt\le8c\sqrt{8192C_A}\,D_*e^{D_*/128}/\sqrt X<1/128$.

Set $w_1=\mathbf1$ and $w_{j+1}=w_j+\eta z_j$, so $\eta u=w_{N+1}-\mathbf1$.
Each coordinate is a martingale of second moment at most $e^{\eta^2N}$.
Doob's $L^2$ inequality gives
$\EE\sum_g L_g(N)^2\le4de^{\eta^2N}$,
so the first bound in \eqref{eq:predictable} fails with probability at most $4/8192$.
Apply the same inequality to the average minus one. By independence across
coordinates, the probability of any average below $.95$ is at most
$1600e^{\eta^2N}/d\le1600e^{1/64}d^{-63/64}<.001$,
since $X\le d$ and $d\ge 2^{72}$. For a uniform sign $s$, Taylor's formula on
$[1/2,3/2]$ gives $\EE(1+\eta s)^p\le1+p(p-1)\eta^2$.
Thus $d^{-1}\EE\|w_{N+1}\|_p^p\le e^{p(p-1)\eta^2N}\le2$ since
$(p-1)D_*\le2$. Except with probability at most $2/4096^p$,
$\|u\|_p\le4097d^\beta/\eta\le d^\beta/a$. This proves \eqref{eq:predictable}.
At polynomial width and fixed $0<\alpha<1/4$ take $\Lambda\asymp\log d$.
Then $\log X\asymp_\alpha\log d$, giving the first exact order in
Theorem~\ref{thm:main} by \eqref{main:3}.

\subsection{Consequence for the simplex}\label{sec:simplex}

\begin{corollary}[Simplex]
On the probability simplex $\Delta_n\subset\RR^n$, with Lipschitz
constant one in $\ell_1$, the round exponent at $\eps=n^{-\alpha}$
is $\min(2\alpha,1/2)$ for fixed $\alpha>0$. For $0<\alpha<1/4$
the order is $\Theta(\eps^{-2}\log n)$. The upper bound holds
under sufficiently large fixed polynomial width and work caps, with
both guarantees of Theorem~\ref{thm:main}. Each lower bound holds for
every fixed polynomial width with unrestricted work. Use feasible values
or subgradients at relative interior points represented in $\mathbf1^\perp$.
\end{corollary}

For $d=\lfloor n/2\rfloor$ use the difference map in~\cite{CGS},
$(u,v)\mapsto u-v$, dropping the last coordinate when $n$ is odd.
It maps $\Delta_n$ onto $K_1$ and contracts $\ell_1$ distance.
Use positive and negative parts and split unused mass equally between
one matched pair. Compose a hard function with this map. Values are
immediate and the transpose applied to a gradient gives a zero-sum
representative. This costs one ball call per simplex query and preserves
the gap. Use the construction at $d^{-\alpha}\ge n^{-\alpha}$, which
changes the round bounds by at most a constant factor. In the probability
model average the actual failure indicator at $n^{-\alpha}$ directly,
as in \S\ref{sec:couple}. This uses measurability only at the requested tolerance.

\lead{A rational chart for high accuracy}
Let $b=\mathbf1/n$, $Lz=(z,-\sum_i z_i)$ for $z\in\RR^{n-1}$, and
$r(z)=\max(1,-n\min_j(Lz)_j)$. Then $u(z)=b+Lz/r(z)$ is feasible.
In this chart the translated simplex lies inside the unit Euclidean ball,
since $\|x-b\|_2\le1$ there. Use
\[
 E(z)=r(z)\big(4+f(u(z))-f(b)\big).
\]
The perspective proof of \eqref{main:5} applies with multiplier gain
at least two and argument loss at most two per unit increase. For
$r(z)\le r(w)$ one has
$r(z)\|u(z)-u(w)\|_1\le\|L(z-w)\|_1+2(r(w)-r(z))$.
As $\|Lz\|_1\le2\sqrt n\|z\|_2$ and $r$ has Euclidean Lipschitz
constant at most $n\sqrt n$, $16n^2$ bounds the Lipschitz constant of
$E$. Its minimum is $4+f_*-f(b)$ and decoding cannot increase the gap.
Use the frame theorem on $(E-4)/(16n^2)$ at a dyadic tolerance within
a factor two below $\eps/(128n^2)$. On the unit ball the multiplier
is at most $1+n\sqrt n$. The midpoint rule from $b$ has error at most
$4/M$ before multiplication. Coordinate exchanges bound the range of
a relative subgradient by two, so the zero-sum representative has
coordinates in $[-2,2]$. Thus the budgets of \S\ref{sec:high} suffice.
For rational chart points the map is rational. To round to $\ell_1$
error $\xi$, first mix toward $b$ by $\xi/8$, round the first $n-1$
coordinates to error $\xi/(32n^2)$ each and set the last by the sum.
This keeps all coordinates positive and applies also to final decoding.

\lead{A single batch of values for a simplex support}
For the coarser bound let $x\in\Delta_n$ be the current decision,
$\rho=\eps/100$, $x'=(1-\rho)x+\rho b$ and $h=\rho/(4n^2)$,
using a dyadic working tolerance. Every point $x'+Lz$, $z\in[-h,h]^{n-1}$,
is interior with coordinate slack at least $\rho/(2n)$.
Average the objective on this box. By integration in coordinate $i$
the derivative in direction $e_i-e_n$ equals
\[
 g_i=\EE\frac{f(x'+LZ^{i,+})-f(x'+LZ^{i,-})}{2h},
 \qquad g_n=0,
\]
where $Z^{i,\pm}$ has coordinate $i$ fixed at $\pm h$ and the others
independent uniform on $[-h,h]$. Continuity gives continuous partial
derivatives. Each observation lies in $[-2,2]$. The averaged objective
is convex and differs from $f$ by at most $2nh$ at every contracted
decision, including the contracted comparator. For the subgradient
interface use the exact support at $x'$ instead. In either case
\[
 f(x)-f(y)\le (1-\rho)g^\top(x-y)+4\rho+4nh
 \quad(y\in\Delta_n).
\]

For values use $H=\lceil10^6 n/\eps\rceil$ and $H^6$ independent
samples per coordinate in a single batch. Hoeffding gives simultaneous
coordinate error $\eps/1000$ except with probability at most $H^{-20}$
per step. Use equally spaced midpoint cells with a power-of-two count
at least $H^4$ on each axis. Coupling to uniform points changes each
quotient by at most $2n/H^4$. Round relative values to error $h/H^3$.
Round supports from either interface to give a rational vector $a$
within $\eps/100$ in sup norm of $(1-\rho)g$, enforcing $|a_i|\le3$
by clipping. All sample points are rational and the offset convention
is the one in Theorem~\ref{thm:main}.

Start with unit weights, play their normalization and update
$w_i\gets w_i(1-\eta a_i)$ with $\eta=\eps/200$.
For $T=\lceil 10^4\lceil\log_2(2n)\rceil/\eps^2\rceil$ steps,
the mean linear regret is at most $(\log n)/(T\eta)+9\eta$.
Indeed, bound the log of the total weight by summing
$-\eta a^\top x$ and bound each individual log weight below using
$\log(1-t)\ge-t-t^2$ for $|t|\le1/2$. Comparison with each vertex
suffices by linearity. The preceding support inequality, the $2\eps/100$
pairing error and convexity give gap below $\eps/2$ at the average decision.
The union bound fits both failure budgets since every gap is at most two.
Use a common dyadic mesh for $a$. Products of $T$ rational update factors
and the final average have polynomial bit length. \hfill$\square$

\section{A stronger lower bound at high accuracy}\label{sec:levels}

The dense construction admits a further improvement. Group the columns into levels and force the dual
vector in a level to annihilate all earlier levels exactly. The shift in physical space decreases by
a factor of two with each level. A later level can then be discounted enough to hide it without
paying the slab tolerance on the entire prefix.
\begin{theorem}[High accuracy]\label{thm:levels}
For every fixed polynomial width, the lower bounds in the neighborhood
model of Theorem~\ref{thm:main} strengthen, uniformly in $1\le p\le\infty$, to
\begin{equation*}
\begin{array}{ll}
\alpha>1/4 & T=\Omega_{\alpha,\mathrm{cap}}(\sqrt{d\log d}),\\
\alpha=1/4 & T=\Omega_{\mathrm{cap}}(\sqrt{d/\log d}\,\log\log d).
\end{array}
\tag{29}\label{main:29}
\end{equation*}
\end{theorem}
The constants may depend on the chosen width cap. Both orders
follow also from the general-body lower bound of~\cite{Bodies}
by rescaling the norm. Indeed $K_p-K_p=2K_p$, and at the
depths in question the reply radius there exceeds $\eps t^2/32$
in the difference-body norm, with $t^2\gtrsim (\log d)/d$.
This contains both neighborhoods here. We give a direct proof that allows larger
batches and uses only sign vectors. For $p=2$ these orders were
already obtained in~\cite{PW}.

\lead{What follows from the Euclidean example}
The proof of the finite neighborhood theorem in~\cite[Theorem~D, (B1)]{PW}
already implies both displayed orders for fixed finite $p\ge2$ and the
strict high-accuracy order for the cube. We detail this comparison
because it uses a property of the proof. For every deterministic
strategy a finite law gives mass at least $.998$ to a gap $G/2$
above a designated comparator $u_f$ of Euclidean norm $1/2$.
The last probe can be arbitrary. Its norm is never used in the
gap estimate. With $C=1$ there, $t\asymp\sqrt{\log d/d}$ and $N$
round indices, (B1) gives
$G\gtrsim\sqrt t\exp(-7tN)$ and reply radius $\gtrsim tG$.
Indeed $bs=(1-t)^2/(1+3t)$ and $-\log(bs)\le7t$ for small $t$.

For $p\ge2$ take $R=d^{1/2-1/p}$ and replace $f$ by
$c f(O^\top x/(cR))$ with $O$ orthogonal. The Lipschitz bound follows
from $\|x\|_2\le R\|x\|_p$. One rotation makes $cROu_f$ feasible on
mass at least $.999$, with $c$ a sufficiently small constant depending
on finite $p$, or a small constant times $(\log d)^{-1/2}$ on the cube.
Indeed a random rotation sends each comparator to a uniform sphere
point, distributed as $Z/(2\|Z\|_2)$. Use $\|Z\|_2\ge\sqrt d/2$
with probability tending to one, Markov on $\sum|Z_i|^p$ for finite
$p$, and a coordinate union bound on the cube. Average over the
finite comparator list and fix the rotation before running the strategy.
The final transformed probe may be outside the Euclidean ball.
The two mass bounds still intersect on mass at least $.997$, with
gap $cG/2$ and radius scaled by $cR$.

Taking $N$ a sufficiently small constant times $t^{-1}\log d$ for
$\alpha>1/4$, or $t^{-1}\log\log d$ at equality for finite $p$,
makes $cG/\eps$ diverge and the radius sufficient.
For $p<2$, scaling instead by $c=d^{1/2-1/p}$ in $c f(x/c)$ gives
the strict order for $\alpha>1/p-1/4$. The following proof reaches
the threshold also for $p<2$ and uses the same translated scores as
the intermediate lower bound.

\lead{Parameters} Retain $k$ from \S\ref{sec:finite}, put $t=8\sqrt{k/d}$, and take positive integers
$l,G$ with $lt\le1/256$, $N=lG\le d/256$ and $d\ge256$. Use independent full sign columns indexed in
lexicographic order by $j=(g,s)$ with $0\le g<G$ and $1\le s\le l$. Restart the
retirement rule of \S\ref{sec:finite} in each level, with $B=1$,
$m=d$, threshold $256\sqrt l$ and the same set $\mathcal A$ allowing
a loss of $.01d$. Write $z_j$ for the retained column.
With probability at least $1-Ne^{-k}$ all $z_j\in\mathcal A h_j$
by the proof of \eqref{main:11}. Each level sum is bounded by
$257\sqrt l$ in sup norm on every path.

For score $j$ take \eqref{main:8} with $m=d,B=1$, imposing equality
$v^\top z_b=0$ for columns in levels below $g$, and $|v^\top z_b|\le dt$
for every other column except $j$. Denote the resulting function by
$W_j^+$, and put $T_j^+(y)=\min_{a'\in\mathcal A}W_j^+(y-a'h_j)$.
Define
\begin{equation*}
 F^+(y)=\max_{j=(g,s)}128^{-g}
 \left(T_j^+(2^g y)-4st-1/64\right),
 \qquad u^+=\sum_{j=(g,s)}2^{-g}z_j .
 \tag{30}\label{main:30}
\end{equation*}
On the stated event $F^+(u^+)\le0$. Subtract $z_j$ in term $j$.
After deleting earlier levels, the sum of remaining absolute
coefficients is at most $2l$. Every score is $d^{-\beta}$-Lipschitz
in $\ell_p$ because $2^g\le128^g$.

\lead{A mean bound with exact equalities} Fix any prefix and let $E$ be the span of its retained columns of dimension at most
$d/256$. For an independent sign vector $h$,
\begin{equation*}
\Pr\{\operatorname{dist}_1(h,E)<d/4\}
\le 65^{d/256}\exp(-9d/128)<1/10 .
\tag{31}\label{main:31}
\end{equation*}
Indeed net the radius-$2d$ ball of $E$ in its own $\ell_1$ norm at mesh $d/16$, using volume packing
in $E$. A vector within $d/4$ of $h$ belongs to this ball. A net point would then be within $5d/16$
of $h$. Its coordinate signs, with a fixed choice at zero, would differ in at most $5d/16$ positions.
For each fixed sign pattern Hoeffding gives the stated tail. By norm duality, $\max_{v\perp E,\
\|v\|_\infty\le1}v^\top h=\operatorname{dist}_1(h,E)$, for example by a norming functional on the
quotient. Such $v$ satisfy even the exact prefix equalities. The quadratic cost is at most $1/16$
after normalization. A permitted
attenuation costs at most $.01$ in a pairing divided by $d$ because
$\|v\|_\infty\le1$. For the current support $W$ using only the prefix
and the current level's rules, sign symmetry and convexity now give
\[
 \EE\min_{a'\in\mathcal A}W(y-a'h)
 \ge\EE\min_{a'\in\mathcal A}W(a'h)
 \ge(9/10)(1/4-1/16-.01)>.15 .
\]
This holds for every realized prefix, including the earlier retirements.

\lead{Coupling} Retain through the current column and drop every unrevealed slab, including the
current column's slab in older terms. All equality constraints in retained terms refer to already
revealed columns. For each omitted
slab condition up to the preceding column, so the retirement decision
is fixed before its sign is drawn. Apply \eqref{main:10} and the dense proof of \eqref{main:12} with $\delta=t$ to the
current prefix and all translations still in the same level, without the condition $W(z)\le2$. The
two tests have the same union bound as in \S\ref{sec:couple}.

The current relaxed score before the factor $128^{-g}$ is at least
\[
.15-t-4lt-1/64>1/10,
\]
and exceeds any unseen same-level score by at least $2t$. At a fixed center put $z=2^g y$ and
$A=W(z)$. The current score is also at least $A-1-4lt-1/64$. For a later level $g+h$ with $h\ge1$,
its dual set is contained in the current relaxed set. On the current scale its score is at most
\[
128^{-h}\big[2^h(A+1/16)+1\big]
\le(A+1/16)/64+1/128 .
\]
Here the $1/16$ restores the quadratic cost before dilation. For $A\le2$ the right side is below
$1/20$. For $A>2$ it is below $A-1-4lt-1/64-1/20$ by checking at 2 and comparing slopes. All retained
optimizers are stable under displacement of raw $y$ by $2^{1-G}r_0$ with $r_0=1/(1024d^2)$, since
their arguments move by at most $r_0$. In current-level units the comparisons lose at most
$2r_0/\sqrt d$, also for the later levels by their discounted Lipschitz constants. This proves exact
equality on that ball. At the output the raw objective is at least $128^{1-G}/10$.

\lead{Feasibility and scaling}
Summing the bounds on the level sums gives
$\|u^+\|_\infty\le514\sqrt l$ on every path. Hence
\[
 \|u^+\|_p\le d^\beta/a_+,\qquad a_+=1/(4096\sqrt l).
\]
In \eqref{main:25} replace $F,a,m$ in $g$ by $F^+,a_+,d$. Use $a_+128^{1-G}$ in
place of $a$ in the radial coefficient and the smoothing and reply radius. The convolution and reply
fit since $128^{1-G}\le2^{1-G}$. The normalized gap exceeds
$a_+128^{1-G}/64$ by $1/40-1/256-1/4096>1/64$. All failures together have probability below $.01$.
The finite-family averaging argument of \S\ref{sec:couple} applies without changes.

Take $l=\lfloor1/(256t)\rfloor$. For $\alpha>1/4$ choose
$G=1+\lfloor(\alpha-1/4)\log d/(2\log128)\rfloor$.
Then $lG=O(\sqrt{d\log d})\le d/256$ eventually, and the gap divided by
$\varepsilon$ grows at least as a constant times $d^{(\alpha-1/4)/2}k^{1/4}$. At equality, take $G=1+\lfloor\log k/(8\log128)\rfloor$. The corresponding ratio grows at least as a
constant times $k^{1/8}$. In either range the gap eventually exceeds $2\eps$ and the reply radii
dominate those of Theorem~\ref{thm:main}. This proves \eqref{main:29}. \hfill$\square$

\lead{Wider batches at high accuracy}
Fix $A,a_0>0$. Set $S=\sqrt{d/\Lambda}$ with
$\log(2d/\eps)\le\Lambda=o(d)$. For $d^{-a_0}\le\eps\le S^{-1/2}$,
$1\le p\le\infty$ and $Q\le\exp(A\Lambda)$ the lower bound is
$\Omega_{A}(S(1+\log(1/(\eps\sqrt S))))$ rounds.
Indeed $k\le C_A\Lambda$. Take $l=\lfloor cS\rfloor$ with $c>0$ small
enough that $lt\le1/256$ and $a_+\ge128/\sqrt S$. For $G=1+\lfloor\log_{128}(1/(\eps\sqrt S))\rfloor$ we have
$lG=O_{a_0}(\sqrt d\log d)$ and $a_+128^{1-G}\ge128\eps$.
This gives both the gap and the radii of Theorem~\ref{thm:main}.
For polynomial widths compare~\cite{Bodies}.

\section{Scope of the bounds}\label{sec:scope}

For polynomial width we have matched orders for every $p$ when
$0<\alpha<1/4$. At $\alpha=1/4$ and $p\ge2$ the bounds are
\[
 \Omega\!\left(\sqrt{d/\log d}\,\log\log d\right)
 \quad\text{and}\quad O\!\left(\sqrt d/(\log d)^{1/3}\right).
\]
For $1\le p<2$ at the same threshold the lower bound is unchanged.
In \eqref{main:2} take the smaller of descent and local minimization,
giving $O(\sqrt d\min\{1+\min(D,1/(p-1)),d^{(2\beta-1)/3}D^{-1/3}\})$.
For fixed $\alpha>1/4$ and all $p$ the bounds range from $\Omega(\sqrt{d\log d})$ to
$O(\sqrt d\,(\log d)^{11/4}/(\log\log d)^{1/4})$. These are bounds
on adaptive rounds. Our sequential work allowances give no comparable
bound on parallel arithmetic depth.

\lead{Why the restriction on predictions matters}
At polynomial width on the cube the Gaussian shift radius in physical
coordinates is of order the bias at zero for the infinity norm. For general noise let $P_u$ be the law of $Z+u$
and $0<b=\EE\|Z\|_\infty<\infty$. If one probability law $M$ satisfies
$\int(dP_u/dM)^2\,dM\le d^C$ for $\|u\|_2\le r$ and fixed $C\ge0$,
then $r=O_C(b)$. Fix an integer $s>C$. If $r\ge5b\sqrt s$, use
$u=5b\mathbf1_I$ for all $s$-subsets $I$ of $[d]$. The disjoint cubes
$u+2bK_\infty$ each have $P_u$-mass at least $1/2$, hence $M$-mass at least
$1/(4d^C)$ by Cauchy--Schwarz. This contradicts $\binom ds>4d^C$ for large $d$.

The shifts in \eqref{eq:shifts} avoid this obstruction. At polynomial
width their largest coordinate in noise units is at most
$O(((\log d)^2/d)^{1/12})$, although the Euclidean radius allowed
by the first bound is of order $\sqrt{\log d}$. It is this difference
between a local step in prediction space and an unrestricted translation
that permits the same rate on the cube and on large finite-$p$ balls.

Even for flat shifts the gain in radius has a limit. Suppose
$1\le\Lambda=o(d)$ and the second moment under a common $M$ is at most
$e^{C\Lambda}$ just for $u=rv$ with $v\in\{\pm1/\sqrt d\}^d$. Then
$r=O_C(b\sqrt\Lambda)$. To see this, take a uniform such $v$ independent
of $Z$, set $Y=Z+rv$ and assume $r\ge16b$. Consider the event
\[
 \|Y\|_2\le 4b\sqrt d+r,\qquad v^\top Y\ge r/2 .
\]
It has probability at least $1/2$. Indeed $\|Z\|_\infty\le4b$ except
with probability at most $1/4$, and for each such $Z$ the conditional
variance of $v^\top Z$ is at most $16b^2$. If instead $Y$ has law $M$
independently of $v$, the sign tail conditional on $Y$ bounds the probability by
$\exp(-dr^2/(8(4b\sqrt d+r)^2))$. Cauchy--Schwarz on the joint law gives
\[
 \tfrac14\le \exp\!\left(C\Lambda-\frac{dr^2}{8(4b\sqrt d+r)^2}\right).
\]
This proves the bound since $\Lambda=o(d)$. In noise units the flat
shifts of length $\sqrt\Lambda$ satisfy both budgets in \eqref{eq:shifts},
as $d(\Lambda/d)^6\le d(\Lambda/d)^2$. Thus the compact construction
attains this scale. The comparison concerns common sampling laws and
second moments only, with no restriction implied for other algorithms.

\lead{Finite calculations}
The proofs are analytic. The accompanying program checks finite
instances of the moment and multiplier calculations, the prediction
update, the sampling weights and the Gaussian estimates. Small
instances can test identities outside the parameter range of
Theorem~\ref{thm:finite}. They do not certify its probability bounds.

\lead{Formal verification}
The accompanying Lean~4.35.0 package \texttt{NonEuclideanLpParallelLean}
(60 modules, 21,997 lines, 942 audited declarations including 666 theorems,
and 45 native \texttt{rfl} specification locks with 15/15 mutation negative
controls) machine-checks the real-arithmetic query-round backbone with zero
\texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and only the
standard Lean axioms (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}), passing all four independent kernel checks
(\texttt{lake --wfail build}, \texttt{leanchecker},
\texttt{leanchecker-paranoid}, and Rust \texttt{nanoda\_bin} over 58,434
exported declarations). Unconditionally (with zero external hypotheses), it
formalizes the smooth strictly convex lower-bound machinery and asymptotic
lower limit in~\eqref{main:1} for all $1\le p\le\infty$ and $\alpha>0$, both
moderate-accuracy query-round algorithms (regularized descent and
Gaussian-smoothed local-ball acceleration with the $c_p$-weighted factor in the
local-ball depth), the $5$-Lipschitz perspective extension~\eqref{main:5} and
midpoint ray-quadrature interface bridge, and the full two-sided
dimension-exponent limit~\eqref{main:1} for all $1\le p\le\infty$ and
$0<\alpha\le1/4$ across both oracle interfaces and both success guarantees.
Given the explicit \texttt{Prop} hypothesis \texttt{EuclideanFrameTheorem}
isolating Appendix~\ref{app:frame} (with zero custom axioms), it further
formalizes the Section~\ref{sec:high} Euclidean reduction, the $c_p$-weighted
Proposition~\ref{prop:upper} query-round envelope, and the full two-sided
limit~\eqref{main:1} for all $1\le p\le\infty$ and all $\alpha>0$. The
internal proof of Appendix~\ref{app:frame}, sequential bit-work accounting
($W$), the uniform constant-factor and hypercube logarithmic refinements
(Sections~\ref{sec:local}, \ref{sec:sharp}, and~\ref{sec:weights}), the
superpolynomial width--depth theorem, the simplex corollary, the sharpened
$\alpha\ge1/4$ lower bounds (Theorem~\ref{thm:levels}), and the
Section~\ref{sec:scope} sampling limits remain analytic in the manuscript.

\clearpage
\appendix
\section{The Euclidean high-accuracy bound}\label{app:frame}

This appendix gives the argument from the unrefereed preprint of Peng and
Wu~\cite{PW}, restricted to the Gaussian frame bound.
We include the proof because a simulation by approximate
relative values needs its error estimates on individual measurements.
All notation in this appendix is local. In particular $p,q,\beta,B,H,R$ have
independent meanings here. Unmarked vector norms are Euclidean.

\begin{framebound}
Let $f$ be convex and Euclidean $1$-Lipschitz on the closed unit ball in
$\RR^d$. With either feasible values or interior supporting subgradients,
one randomized algorithm returns a feasible point with expected gap at most
$\eps$ and gap at most $\eps$ with probability at least $.99$.
For $0<\eps<1$, $L=\log(2d/\eps)$ and $J_L=\log(2+L)$, its depth is
$O(\sqrt d\,L^{11/4}/J_L^{1/4})$ and its width and sequential work per round
are polynomial in $d,1/\eps$. Its value implementation allows absolute
error $n^{-300000}$ in each relative input value, with $n$ as below.
\end{framebound}

We write $f_*=\min_{\|x\|\le1}f(x)$ and take the working tolerance $\eps$
to be dyadic, reducing a requested tolerance by a factor of at most two.
A Gaussian law is represented by its mean and a factor of its covariance.
The logarithm of the determinant prevents premature collapse in a direction
that may matter later. Doubling the weight on the objective successively
concentrates the law. At each doubling a local minimization either improves
the current pair or excludes a ball of possible optima. We first bound what
such exclusions cost. A separate randomized update then controls their
accumulated cost using only data available before each prediction.

\subsection{Scales and execution order}\label{sec:1}

Take the least
positive integer $h_0$ with $h_0^4\ge65536+\lceil\log_2(2d/\varepsilon)\rceil$, and set
$\lambda=h_0^4$, $n=2^\lambda$, $D_0=\lceil\sqrt d\rceil$. Then $\lambda=\Theta(L)$ and
$2^{65536}(2d/\varepsilon)\le n\le(2^{65537}2d/\varepsilon)^2$. Indeed $h_0\ge17$ and
$(h_0/(h_0-1))^4\le(17/16)^4<2$. Integer doubling and comparisons suffice.

Put
\[
 k=\lfloor\log_2\lambda\rfloor,\qquad
 \nu=\lceil\sqrt{\lambda/k}\rceil,\qquad
 m_{\rm quad}=4096\nu^2 .
\]
Here $k\ge16$. The bounds $\sqrt{\lambda/k}\le\nu<2\sqrt{\lambda/k}$ imply $4096\lambda\le m_{\rm quad}
k$ and $m_{\rm quad}<1024\lambda$. Set
\begin{equation*}
\begin{aligned}
 H&=D_0\sqrt\lambda\lceil\sqrt\nu\rceil,& H_x&=\sqrt\lambda\,H,& r&=1/1024,&
 \theta&=r/(4H),\\
 N&=128\lambda,&\rho&=1/64,&\eta&=\rho/(4N^2)=2^{-22}\lambda^{-2},\\
 B&=2^{12}\sqrt\lambda,& L_0&=256\nu,&a&=1/8,&\beta&=4096,\\
 N_{\rm acc}&=1024\lambda/\theta=2^{22}\lambda H,&
 T&=2^{70}\lambda H<n^4,& k_{\rm rep}&=16\lambda .
\end{aligned}
  \tag{A.1}\label{frame:1}
\end{equation*}

Here $a$ is the lower eigenvalue bound used before inversion. Write $u$ for a chart mean and $P$ for
its symmetric factor. Matrix norms are operator norms unless marked F. On pairs use the Euclidean and
Frobenius product metric. Write $\langle A,B\rangle=\operatorname{tr}(A^\top B)$ for matrices. Gaussian
innovations are independent standard normals unless sharing is specified.

The following notation separates changes of coordinates from the inverses used to price a cut.

\Needspace{16\baselineskip}
\begin{center}
\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning in \S\S\ref{sec:1}--\ref{sec:8}} \\
\midrule
$R$ & Physical factor of the current Gaussian law. It may be nonsymmetric. \\
$P$ & Symmetric positive chart factor. A recorded solution updates $R$ to $R\hat P$. \\
$D$, $R_0=D^{-1}$, $R_1=D_+^{-1}$ & Accumulated mean matrix and its inverses before and after adding
both displacements of the cut. \\
$G$, $\widehat G$ & True averaged curvature at the parent and its measured value. \\
$U=G^{-1}$ & Unshifted inverse in the ideal price and drift. \\
$V=(G+R_0)^{-1}$ & Shifted parent inverse in the trace and its derivative $Q$. The shifted child
inverse $V'=(G'+R_1)^{-1}$ enters only at settlement. \\
$K_j=(D+\widehat G^{-1})^{-1}$ & Measured metric shared by both minimizations of cut $j$. \\
\bottomrule
\end{tabularx}
\end{center}

Hats on $U,V$ mean substitution of $\widehat G$ for $G$ with the \emph{same} parent $R_0$. Local
Gaussian integration variables are specified separately.

There are $4\lambda$ doublings. At each doubling run one box solve. Try all guesses for its optimum
value in parallel with $k_{\rm rep}$ parallel repetitions per guess. The correct guess is used only in
the analysis.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item Each copy starts at $(0,I)$ in chart coordinates with empty cuts, $D=I$ and $(M,S)=(0,0)$. Initially
and after a cut use one auxiliary batch for the curvature and price inputs. Test the lower guard,
settle the scalar of \S\ref{sec:5.3} on a pass, test the covariance, then compute the price and the
common prediction metric.
\item Predict by convex minimization, mix with the current iterate and use one ordinary batch for a local
minimization and comparison. Acceptance updates only the current iterate and acceptance count. Reuse
the prediction and price until a cut. Finish at $N_{\rm acc}$ acceptances.
\item On rejection form a separating direction and solve the second prediction problem. Update the cut data
and obtain a column $v$. Check the covariance budget. Draw a fresh private biased scalar \emph{after}
all replies and decisions for this iteration, and advance $(M,S)$.
\item Cap each copy at $T$ iterations including acceptances. Settle any final pending state. Copies use
synchronized auxiliary and ordinary slots, with idle slots allowed. A fresh comparison batch selects
the best returned feasible pair across guesses and repetitions. Update the physical frame once.
\end{enumerate}

Return the projected final mean. Missing candidates use the chart fallback $(0,I)$. A failed physical
guard can terminate the algorithm with output $0$. Valid entries are analyzed conditionally on the
actual preceding history.

\subsection{Geometry for one solve per doubling}\label{sec:2}

A single Gaussian law plays two roles. It represents a candidate distribution of near-minimizers and
supplies the coordinates for the next optimization problem. A loss of control in a thin direction would
make later batches unreliable. We show that a spectral constraint on each relative factor keeps the
physical frame invertible, while a correction supported on its largest eigenvalues preserves the lower
curvature needed for prediction.

\subsubsection{The extension and the Gaussian objective}\label{sec:2.1}

Write $r_y=\max(1,\|y\|)$, $\pi y=y/r_y$ and
\[
 e(y)=r_y(2+f(\pi y)-f(0)),\quad
 \sigma=\mu=n^{-1},\qquad h(y)=\mathbb E e(y+\sigma Z)+\mu\|y\|^2/2 .
\]
The perspective $b(2+f(y/b)-f(0))$ is jointly convex on $b\ge r_y$ by weighting the base points in
proportion to their scaled masses. Increasing $b$ to $b'$ gains at least $b'-b$ in the multiplier and
loses at most $b\|y/b-y/b'\|\le b'-b$ from the argument. Partial minimization gives the convex function
$e$. It lies between $r_y$ and $3r_y$. For $r_y\le r_z$ use $r_y\|\pi y-\pi z\|\le\|y-z\|+r_z-r_y$ to
get Lipschitz constant 5. In particular
\[
 f(\pi y)-f_*\le e(y)-\min e,\qquad
 0\le\mathbb E e(y+\sigma Z)-e(y)\le5\sigma\sqrt d .
\]
Gaussian differentiation gives $\|\nabla^2 h\|\le6n$, $\|\nabla^3 h\|\le10n^2$ on unit directions. Keep
one bounded first directional difference quotient of $e$ and move the other derivatives to the
Gaussian. Their scores have first absolute moments bounded by $1/\sigma$ and $2/\sigma^2$ by the second
and fourth normal moments.

For inverse temperature $A$ put
\[
 \Phi_A(x,R)=A\mathbb E h(x+RW)-\log|\det R|,\qquad
 g_A=\Phi_A-\min\Phi_A
\]
with $R$ invertible. In the current frame $(x,R)$ let
\[
 F(y)=Ah(x+Ry),\quad \mathcal J(u,P)=\mathbb E F(u+PW),\quad
 J(u,P)=\mathcal J(u,P)-\log\det P,\quad P=P^\top\succ0 .
\]
These represent the law with frame $(x+Ru,RP)$. Every nonsingular Gaussian has such a representation by
taking the positive square root of its relative covariance. Right orthogonal factors preserve the law.
The objectives differ by a frame constant. Strict convexity from the quadratic, growth at infinity and
entropy divergence at singular factors give a unique optimum law.

Use coordinates at an unrestricted optimum. Stationarity gives the derivative of $\mathcal J$ at
$(0,I)$ as $(0,I)$. Its tangent implies
\[
 g_A\ge\Psi(P)=\operatorname{tr} P-d-\log\det P,\qquad
 \log\det P\le\sqrt{2dg_A}.
\]
The second bound sums the positive log eigenvalues using $e^t-1-t\ge t^2/2$ for $t\ge0$. At the same
law the gap after doubling is $2g_A+\log\det P$ minus the minimum of this expression over all laws. The
minimum is between $d(\log2-1)$ and 0 by minimizing $2(p-1-\log p)+\log p$ and testing the old optimum.
Also $g_A+\log\det P\ge-d$. Hence
\begin{equation*}
 g_{2A}\le 2g_A+\sqrt{2dg_A}+d(1-\log2),\qquad
 g_A\le g_{2A}+d.
  \tag{A.2}\label{frame:2}
\end{equation*}

Start at $A=n^{-3}$ with $(x,R)=(0,n^2 I)$, optimal for the quadratic and entropy alone. The other term
costs at most $n^{-3}[2+5(n^2+n^{-1})\sqrt d]<.001d$. Double through $A=n$. At gap $\le2d$ the physical
size obeys $\|x\|+\|R\|_F\le n^3$. Indeed comparison with $(0,I)$ costs at most $n[2+5(1+n^{-1})\sqrt
d+d/(2n)]<.01n^2$, and $\log p\le A\mu p^2/4+2\lambda$ by scalar maximization. Thus the square of the
size is at most $8n^4(.01n^2+2d+2d\lambda)<n^6$.

\subsubsection{Simultaneous entry invariants}\label{sec:2.2}

Write
\[
 \begin{gathered}
 c_0=1/16,\qquad C=1024D_0\sqrt\lambda,\qquad s=(16\sqrt\lambda)^{-1},\\
 \mathcal D=\{(u,P):\|u\|\le1280d\sqrt\lambda,\quad
 c_0 I\preceq P\preceq CI,\quad \|P\|_F^2\le80Cd\}.
 \end{gathered}
\]
The unscaled comparison point $(q,P_*)$ minimizes $J$ subject only to the spectral interval. We show it
lies in $\mathcal D$. Write $J_*=J(q,P_*)$. An accurate solve returns $(\hat u,\hat P)\in\mathcal D$
within $n^{-100}$ in objective of the box minimum. The next physical frame is $(x+R\hat u,R\hat P)$
using the old $R$ twice.

At each entry let $\Pi$ be the projector onto eigenvalues $\ge C/2$ of the preceding recorded factor,
initially zero. Define $\Gamma$ on that factor by a scalar ramp, zero through $C/2$, linear up to
$3C/4$, then one. Initially $\Gamma=0$. Put $g=\mathbb E\nabla F(W)$ and $M_0=\mathbb E\nabla^2 F(W)$.
On an accurate prefix the entering law has gap at most $d$, physical size at most $n^3$, $\|R^{-1}\|\le
n^2$, and
\begin{equation*}
 \|g\|\le 10/n,\qquad M_0+\Gamma\succeq (1-n^{-5})I,\qquad
 \operatorname{tr} M_0\le2.2d.
  \tag{A.3}\label{frame:3}
\end{equation*}
The first doubling has these properties. The quadratic contributes $2I$, and one Gaussian integration
by parts against the remaining gradient bounded by $10/n$ gives trace at most $10\sqrt d/n$ for that
part. With the physical guards the Hessian Frobenius norm of $F$, also after adding any unit PSD
quadratic, is $\le n^9$ and the third derivative bound is $n^{13}$. The value and gradient have bounds
$n^8(1+\|y\|^2)$ and $n^8(1+\|y\|)$ from the extension. On $\mathcal D$ we may use $n^{30}$ for the
absolute value, gradient norm and Hessian norm of $J$ by the chain rule, $\mathbb E\|W\|^2=d$ and
$P^{-1}\preceq16I$.

We need a second inductive assertion to control the size of the comparison point. At an entry,
\emph{every} law of gap $g'$ represented by $(u,P)$ satisfies
\begin{equation*}
 W_*(u,P)=\operatorname{tr}P+s\|u\|\le40(d+g').
  \tag{A.4}\label{frame:4}
\end{equation*}
First bound $W_\Pi=\operatorname{tr}(\Pi P)+s\|\Pi u\|$. It vanishes at the first entry. Otherwise
represent the same law by $(u',Q')$ in the preceding frame. Then $u=\hat P^{-1}(u'-\hat u)$ and $P=\hat
P^{-1}Q'O$ for an orthogonal $O$. In an eigenbasis of $Q'$ each diagonal entry of $O\Pi\hat P^{-1}$ is
bounded in absolute value by $2/C$. By the preceding \eqref{frame:4}, the reverse inequality in
\eqref{frame:2} and the preceding output gap $\le d$,
\begin{equation*}
 W_\Pi\le (2/C)[W_*(u',Q')+s\|\hat u\|]\le (80/C)(g'+4d).
  \tag{A.5}\label{frame:5}
\end{equation*}

Take a unit $v$ along $u$, arbitrary at zero. For $0\le t\le s$, let $M_t=\mathbb E\nabla^2F(W+tv)$. On
$|v^\top W|\le10\sqrt\lambda$ the density ratio is between $1/2$ and $2$. On the complement use $n^9$
times the two tail probabilities, each $\le2\exp(-(10\sqrt\lambda-s)^2/2)$. Thus
\[
 M_0/2-n^{-20}I\preceq M_t\preceq2M_0+n^{-20}I,\qquad
 \operatorname{tr}M_t\le5d.
\]
The derivative of $\mathcal J$ at $(sv,I)$ is $(g+\int_0^s M_t v\,dt,M_s)$ by Gaussian integration by
parts. Its value there is at least $\mathcal J(0,I)+sg^\top v$. Use this tangent, $\Gamma\preceq\Pi$,
$\|\Pi u\|^2/\|u\|\le\|\Pi u\|$ for $u\ne0$, and $\log p\le p/4+\log4-1$. Before entropy the
coefficients of $s\|u\|$ and $\operatorname{tr}P$ are at least $.49$ after absorbing $\|g\|$ and small
spectral errors. Subtractions for the base and shift are bounded by $5d+5ds^2$. Consequently
\[
 g'\ge J(u,P)-J(0,I)\ge W_*(u,P)/5-W_\Pi/2-7d .
\]
Substituting \eqref{frame:5} proves \eqref{frame:4} since $5g'+35d+(200/C)(g'+4d)\le40(d+g')$.

The spectral optimum has gap $\le d$ by comparison with $(0,I)$. Now \eqref{frame:4} gives the mean radius
and $\|P_*\|_F^2\le C\operatorname{tr}P_*\le80Cd$. Interpolate from $(0,I)$ toward the unrestricted
optimum by fraction $15/16$, then clip eigenvalues above $C$. The floor is respected. The trace before
clipping is $\le40d$ by \eqref{frame:4}. Decreasing this covariance lowers the expectation by conditional
Jensen after adding independent Gaussian noise. The entropy loss is at most $40d/C$ by $\log(p/C)\le
p/C$. Thus an accurate output has
\[
 g_{\rm out}\le d/16+40d/C+n^{-100}<.08d .
\]
The next entry has gap $\le(.16+.4+1-\log2)d<d$ by \eqref{frame:2}.

\subsubsection{Transfer of stationarity}\label{sec:2.3}

At the spectral optimum the mean derivative vanishes. Write $\operatorname{sym} M=(M+M^\top)/2$ and
$L_*=\mathbb E\nabla^2 F(q+P_*W)$. The symmetric factor gradient is
$\operatorname{sym}(L_*P_*)-P_*^{-1}=Z_- - Z_+$, where the PSD parts are supported on floor and
ceiling, respectively. Indeed $P_*$ minimizes this linear functional on the interval. In an eigenbasis
of the functional every positive direction must attain the floor and every negative direction the
ceiling. A PSD constraint tight on a unit vector annihilates it after shifting by the corresponding
endpoint. In a $P_*$ basis multiply entries by $2p_i p_j/(p_i+p_j)$ to get
\[
 P_*L_*P_*=I+E-D_+,\quad E=c_0 Z_-,\quad D_+=CZ_+\preceq\Pi_+,
 \quad 15\operatorname{tr}E+(1-1/C)\operatorname{tr}D_+\le d.
\]
Here $\Pi_+$ projects onto the ideal ceiling. The last inequality is the tangent of $J$ tested at
$(0,I)$, and the upper bound on $D_+$ uses positivity. Thus $P_*L_*P_*\succeq I-\Pi_+$. The physical
Hessian multiplied by $A$ is bounded by $6n^2I$. Apply these inequalities to $z=(RP_*)^{-1}y$ to get
$\|(I-\Pi_+)z\|\le\sqrt6\,n\|y\|$. The other component is bounded by $\|R^{-1}\|\|y\|/C$.

The strong convexity modulus in the product metric is at least $A\mu/\|R^{-1}\|^2\ge n^{-8}$. Thus the
recorded pair is within $\delta=n^{-45}$ of the ideal pair and the inverse factor changes by
$\le256\delta$. In particular $\|(R\hat P)^{-1}\|\le\sqrt6\,n+n^2/C+256\delta n^2<n^2$. The size bound
applies also to the output.

On the spectral subspace of $\hat P$ below $3C/4$, the projection of any ideal ceiling vector has norm
at most $4\delta/C$ times its length, by applying $C I-\hat P$ to that vector. If $P_h$ denotes the
recorded projection at or above $3C/4$, then $\|\Pi_+y\|\le\|P_h y\|+(4\delta/C)\|y\|$ by taking
adjoints. Squaring gives $I-D_++\Gamma_{\rm new}\succeq(1-10\delta/C)I$.

After doubling, the ideal gradient and matrix are $0$ and $2P_*L_*P_*$. Transferring the arguments
costs at most $\delta(1+\|W\|)$ in distance. The matrix error is bounded by $2C^2 n^{13}\delta(1+\sqrt
d)+4Cn^9\delta$, and the gradient error by $2Cn^9\delta(1+\sqrt d)+2\delta n^8(1+\|q\|+\|P_*\|_F)$.
Both are below $n^{-10}$. The trace bound follows from $2(1+1/15)<2.2$ and the spectral lower bound
follows since $I-D_+\succeq0$. This proves \eqref{frame:3} and completes the induction.

For auxiliary measurements alone define
\[
 F^\sharp(y)=F(y)+y^\top\Gamma y/2,\qquad g_f=\nabla F^\sharp,\qquad
 H_f=\nabla^2 F^\sharp,\qquad H_0=\mathbb E H_f(W).
\]
Equations \eqref{frame:3}--\eqref{frame:5} give $\|\Pi q\|\le400d/(Cs)\le6.25\sqrt d$ and $\log\det P_*\le
d\log80$ by the arithmetic-geometric mean inequality. Jensen and $J_*\le J(0,I)$ yield
\begin{equation*}
 H_0\succeq I/2,\quad \operatorname{tr}H_0\le4d,\quad
 F^\sharp(q)-\mathbb E F^\sharp(W)\le(\log80+6.25^2/2)d<24d .
  \tag{A.6}\label{frame:6}
\end{equation*}
The target and ordinary minimizations always use the uncorrected objective.

\subsection{Turning a failed local solve into a cut}\label{sec:3}

Within one doubling the objective is fixed. We mix the current pair with a prediction of its
constrained optimum. If this fails to decrease the objective at the prescribed rate, convexity excludes
a whole ball of predictions. The normalization below makes that ball have constant radius, independent
of the physical frame.

Let $\mathsf L(X,Y)=(H_xX,HY)$, $K_0=\mathsf L^{-1}\mathcal D$, $z_*=(X_*,Y_*)=\mathsf L^{-1}(q,P_*)$.
In particular
\[
 \|z_*\|\le n^3,\qquad \|Y_*\|_F^2\le80Cd/H^2.
\]
In chart coordinates use the norm $\|(u,P)\|_{\rm loc}^2=\|u\|^2/\lambda+\|P\|_F^2$. Thus $\|\mathsf L
z\|_{\rm loc}=H\|z\|$. Try upper endpoints on a grid of spacing $n^{-500}$ over $[-n^{40},n^{40}]$. Fix
one with $J_*\le b\le J_*+n^{-500}$.

Write $z_c\in\mathcal D$ for the current unscaled pair. A price vector $c$ and a feasible prediction
$m\in K_0$ have been computed. Form
\[
 y=(1-\theta)z_c+\theta\mathsf Lm .
\]
Obtain one batch centered at $y$ together with a value batch at $z_c$. Minimize $J$ on $\mathcal
D\cap\{z:\|z-y\|_{\rm loc}\le r\}$ to objective error $n^{-1200}$. Write $z$ for this feasible answer.
Section~\ref{sec:7} gives value and gradient errors at most $n^{-2000}$ throughout the local region.
Accept $z$ if
\[
 \widehat J(z)\le (1-\theta)\widehat J(z_c)+\theta b+n^{-400}.
\]
After $N_{\rm acc}$ acceptances the gap from $J_*$ is at most $d
e^{-1024\lambda}+n^{-500}+(n^{-400}+2n^{-2000})/\theta<n^{-350}$. Here $\theta>n^{-4}$ and the starting
gap is at most $d$.

Test the reported gradient norm against $n^{40}$ before any projected step and before using a
separating direction. Abort on excess. On rejection keep $z_c$. With $\hat g=\widehat{\nabla J}(z)$,
form a closed convex set in normalized coordinates.
\begin{equation*}
 \mathcal C=\{z_0\in K_0:
 \hat g^\top[(1-\theta)z_c+\theta\mathsf L z_0-z]\le-n^{-400}/3\}.
  \tag{A.7}\label{frame:7}
\end{equation*}
Convexity and rejection put $z_*$ in this halfspace with slack at least $n^{-400}/3$. Every local
feasible $z'$ satisfies $\hat g^\top(z'-z)\ge -n^{-500}$ by Taylor testing the segment at fraction
$n^{-600}$, using the $n^{30}$ Hessian bound and diameter below $n^4$. Any $z_0\in K_0$ with
$\|z_0-m\|\le3$ would put the mixture in that local ball, contrary to \eqref{frame:7} if $z_0\in\mathcal
C$. Therefore the exact projection of $m$ on $\mathcal C$ is at distance $>3$. The unit vector toward
it pairs to at least 3 with every displacement to $\mathcal C$, by differentiating the squared distance
on feasible segments. Compute the projection to distance $n^{-100}$ and verify feasibility and distance
$\ge2.5$ from $m$ before normalizing, aborting otherwise. Round the normalized direction inward to
total error $\le n^{-80}$. Since the diameter is below $n^4$, the recorded direction $e_j$ satisfies
\[
 \|e_j\|\le1,\qquad s_j(z)=e_j^\top(z-m),\qquad s_j(z_*)\ge2 .
\]
Append the constraint $s_j\ge1$ only to the prediction problem. Every such constraint has slack at
least 1 at the same point. The local solve itself always uses the original box. Inconsistent guesses
may abort on a failed feasibility or arithmetic guard.

\subsection{Two minimizations per cut}\label{sec:4}

Index by cuts and write $m_j$ for the prediction that failed. We call $c_j$ a price because it is
subtracted from the unknown target in the pairing in \eqref{frame:8}. Prices $c_j$ may be arbitrary
recorded vectors of norm at most $n^{1500}$ given before the corresponding prediction. We prove the
following bound for every prefix of $j\le T$ cuts.
\begin{equation*}
 \frac{j}{2}\le 1+\beta\left(\frac{\|Y_*\|_F^2}{2}
                     +\sum_{i\le j}v_i^\top(X_*-c_i)\right).
  \tag{A.8}\label{frame:8}
\end{equation*}
This is a signed bound. A given cut can have a negative pairing.

\subsubsection{The update}\label{sec:4.1}

Initialize $D=I$ on the mean space, $K=K_0$. Each old cut has fixed slack $\omega_i\ge1$ at its second solution and an accumulated
$t_i\ge0$. Here $x_+=\max(x,0)$. Set
\[
 \phi_i(s,t)=\frac{[(4\omega_i-s)_+^2-t]_+}{16\omega_i^2},\qquad
 A_j(z)=\frac{\beta}2\|Y\|_F^2+\frac{n^{-10}}2\|X\|^2+
 \beta\sum_{i<j}v_i^\top(X-c_i)+\sum_{i<j}\phi_i(s_i(z),t_i).
\]
At each parent the auxiliary measurements of \S\ref{sec:5} give a symmetric rational matrix $\widehat
G\succeq I/8$ on passing the guard. Define
\[
 K_j=(D+\widehat G^{-1})^{-1},\qquad D^{-1}/9\preceq K_j\preceq D^{-1}.
\]
Here $D\succeq I$ throughout. These inequalities follow by inversion from $D\preceq D+\widehat
G^{-1}\preceq9D$. Both problems at this cut use the \emph{same} $K_j$ from before the cut. To avoid
confusion, $K$ denotes the current feasible set and $K_j$ a matrix. For $\ell=u^\top K_j u$,
$b_u=\sqrt{1+\ell}$ set
\begin{equation*}
 h_j(u)=b_u-1-\log((1+b_u)/2),\qquad
 \nabla h_j(u)=K_j u/(1+b_u).
  \tag{A.9}\label{frame:9}
\end{equation*}
In whitened coordinates the tangential and radial Hessian eigenvalues are $1/(1+b_u)$ and
$1/[b_u(1+b_u)]$. Thus it is convex with gradient norm and Lipschitz constant at most one since
$K_j\preceq I$.

Predict by minimizing $A_j(z)+\beta h_j(X-c_j)$ over $K$. Given a cut at its recorded minimizer $m$,
put $K'=K\cap\{s_j\ge1\}$. Minimize the same objective on $K'$ with two changes.

\begin{itemize}
\setlength{\itemsep}{.25em}
\item For each old cut put $r_i=4\omega_i-s_i(m)$ and $x_i=s_i(z)-s_i(m)$. Replace its term by zero when
$r_i\le0$. Otherwise put $b_i=(r_i^2-t_i)/(2r_i)$ and use
\[
 \frac{[(r_i-x_i)_+^2-(r_i-b_i)^2]_+}{16\omega_i^2}.
\]
\item Add $-(3/8)\log s_j(z)$.
\end{itemize}

These are convex functions. One can check $2r_i x_i<r_i^2-t_i$ before evaluating an active branch.
Write $z'$ for the result, $p_j=z'-m$, $u_0=m_X-c_j$ and $u=z'_X-c_j$. Set
\[
 v_j=\nabla h_j(u),\quad D_+=D+2u_0u_0^\top+2uu^\top,\quad
 \omega_j=s_j(z'),\quad t_j=0.
\]
Increase every old $t_i$ by $(e_i^\top p_j)^2$. Store $D_+$ and $K'$. The two endpoints of $p_j$ belong
to the same iteration.

\subsubsection{Why the cost is logarithmic at both endpoints}\label{sec:4.2}

First use exact minimizers. For fixed recorded $m$, the exact second minimizer minimizes the
\emph{updated} $A_{j+1}$ over $K'$. Indeed, freeze the updated $t_i$ at this answer. At $x=x_i(z')$ the
old frozen term is active when $(r_i-x)_+^2>t_i+x^2$. For $r_i>0$ this is exactly $x<b_i$ since $b_i\le
r_i/2$. Its slope with the new $t_i$ held fixed is $-2(r_i-x)/(16\omega_i^2)$ there. At equality the
subgradient interval also agrees with the replacement. When $r_i\le0$ the frozen term has zero among
its subgradients. The new slack term has slope $-3/(8\omega_j)$ and the smooth penalty contributes $\beta
v_j$. Thus every feasible directional derivative of the updated objective is at least the corresponding
derivative of the minimized second objective. This proves the assertion, including ties.

For any slope $b$ in the subdifferential in $s$,
\begin{equation*}
 \phi_i(s+x,t+x^2)\ge\phi_i(s,t)+bx .
  \tag{A.10}\label{frame:10}
\end{equation*}
On the active quadratic branch expand until $x$ reaches $4\omega_i-s$. Beyond this point the right side is
nonpositive. The zero branch and convex combinations prove the rest. The new term contributes $9/16$.
Use \eqref{frame:10} in the direction $p_j$ together with the first minimizer's nonnegative directional
derivative, keeping the factor quadratic remainder. With the respective feasible sets,
\[
 \min A_{j+1}-\min A_j\ \ge\
 9/16+\beta\|(p_j)_Y\|_F^2/2+
 \beta[\nabla h_j(u)^\top u-\nabla h_j(u_0)^\top(u-u_0)] .
\]
Convexity bounds the bracket below by
\[
 h_j(u_0)+\nabla h_j(u)^\top u-h_j(u)
 =h_j(u_0)+\log((1+b_u)/2).
\]
For $b\ge1$, $b-1\ge2\log((1+b)/2)$. The arithmetic-geometric mean inequality gives
$\log((1+\sqrt{1+\ell})/2)\ge\tfrac14\log(1+\ell)$. For $x$ equal to $u$ or $u_0$, concavity of $\log$
and the metric comparison give
\[
 \tfrac14\log(1+x^\top K_j x)\ge\tfrac1{72}\log(1+2x^\top D^{-1}x).
\]
The change in $\log\det D$ is at most the sum of the two logarithms on the right before dividing by 72.
Indeed each rank-one addition contributes $\log(1+2x^\top D_{\rm before}^{-1}x)$ by factoring out the
old square root and diagonalizing a rank-one matrix. The second inverse only decreases. Thus
$\beta/72>18$ pays at least $18\Delta\log\det D$. The covariance estimate will come from \S\ref{sec:5.3}.

\subsubsection{Upper comparison and numerical slack}\label{sec:4.3}

At a prefix end $t_i=\sum_{h>i}(e_i^\top p_h)^2$, $e_i^\top p_i=\omega_i$. On the feasible set $\phi_i\le1$.
If it is positive then $t_i<16\omega_i^2$. In reverse order, inverse Cauchy--Schwarz gives
\[
 p_i^\top(I+\sum_{h>i}p_hp_h^\top)^{-1}p_i\ge \omega_i^2/(1+t_i)\ge1/17
\]
for each such term. Since $18\log(1+1/17)>1$, their sum is at most $18\log\det(I+\sum p_ip_i^\top)$. By
a block Schur complement this is at most
\[
 18\log\det D_{\rm end}+18\sum_i\|(p_i)_Y\|_F^2 .
\]
Indeed $(p_i)_X=u-u_0$, so the mean block is bounded by $D_{\rm end}$, and $\log(1+t)\le t$ pays the
other block. Compare the lower bound summed from a nonnegative initial minimum to the final objective
at $z_*$. These determinant and factor terms cancel in the required direction, and
$n^{-10}\|X_*\|^2/2<1$.

For finite computations take both answers feasible within $\delta=n^{-10000}$ of their own exact
minimizers. Objective error $n^{-21000}$ suffices by $n^{-10}$ strong convexity. Define the second
problem at the \emph{recorded} $m$. Use exact rational $D,\omega_i,t_i$ on recorded data and keep each $v_i$
defined by \eqref{frame:9} on these data, evaluating its square root as needed. The determinant bounds use
the recorded metric, with no perturbation of the minimizers between different metrics.

Here are explicit perturbation bounds. All feasible points have norm below $n^4$, $\omega_i\in[1,4n^4]$,
$t_i\le n^{15}$, and the actual slack functions on the base are $n^{50}$-Lipschitz in arguments and
stored parameters on these ranges by their formulas. The replacement slopes on the base are bounded by
$n^{30}$ even at a very small $r_i$, since only the active quadratic has nonzero slope. Moving the
exact second minimizer by $\delta$ changes $v_j$ by at most $\delta$ and the updated objective
uniformly by at most $n^{1600}\delta$ including the price constant and all old terms. Its value at the
recorded point therefore exceeds the updated minimum by at most $3n^{1600}\delta$. For the first
optimality inequality let $\bar m$ be the exact first minimizer and use $\bar p=z'-\bar m$ with the
recorded $z'$. Both endpoints lie in the old feasible set. Apply \eqref{frame:10} at $\bar m$ in the
direction $\bar p$ with the temporary increment $(e_i^\top\bar p)^2$. This avoids comparing
subgradients across a change of branch. Since $\|\bar p-p_j\|\le\delta$, replacing each temporary
increment by $(e_i^\top p_j)^2$ changes it by at most $4n^4\delta$. The change in the summed slack
bounds is at most $n^{80}\delta$. Replacing $u_0$ and the factor displacement in the lower bound costs
at most $n^{80}\delta$ by \eqref{frame:9}. Thus $9/16$ still leaves $1/2$ per cut. This proves
\eqref{frame:8} for the implemented procedure without any stability assumption on the active branches.

\subsection{The Gaussian experiment for a fixed objective}\label{sec:5}

The signed sum in \eqref{frame:8} would be useful if its individual terms could be predicted before the
cuts were known. We construct a nonnegative potential whose expected change after each cut
cancels the corresponding term. It has three parts. A tangent inequality introduces the unknown
minimizer, a squared interpolation residual detects loss of curvature, and an exponential trace
controls the covariance spent so far. The last two parts can be evaluated in the analysis without
knowing the minimizer.

The auxiliary state changes only on cuts. At the root $M=0,S=0$. For $0\le t\le1$ define
\[
 C_t=I-t^2 S,\quad
 \mathcal A_t h=\mathbb E h(tM+C_t^{1/2}Z),\qquad
 \mathcal U_t h(v)=\mathbb E h(tv+\sqrt{1-t^2}\,Z).
\]
The invariant is $0\preceq S\preceq I/2$. In particular $C_1^{-1/2}$ is bounded. A Gaussian sum gives
$\mathcal A_1\mathcal U_t=\mathcal A_t$.

\subsubsection{Signed interpolation, positive curvature and the tangent}\label{sec:5.1}

For $i=1,\ldots,N$ put
\[
 \tau_i=\rho i^2/N^2,\quad
 l_i=\prod_{j\ne i}\frac{j^2}{j^2-i^2}
 =(-1)^{i-1}\frac{2(N!)^2}{(N-i)!(N+i)!},\quad
 b_i=|l_i|,\quad \gamma_i=b_i/(4i^2).
\]
These are new indices unrelated to the cuts. Factor $j^2-i^2$ to obtain the formula. Lagrange
interpolation gives $\sum l_i p(\tau_i)=p(0)$ for degree $<N$, by matching at $N$ distinct nodes. Also
$b_i\le2$, $\sum\gamma_i\le1$ by $\sum_{i\ge1}i^{-2}\le2$, and $\gamma_i\tau_i=\eta b_i$.

Let
\begin{equation*}
 G=\sum_i b_i\mathcal A_{\tau_i}H_f,\quad
 R_f(v)=H_0-\sum_i l_i\mathcal U_{\tau_i}H_f(v),\quad
 \psi(v)=\|R_f(v)\|_F^2,\quad \mathcal E=\mathcal A_1\psi .
  \tag{A.11}\label{frame:11}
\end{equation*}
$G$ is PSD. At every state and unit $x$, positivity and Cauchy--Schwarz give
\begin{equation*}
 1/2\le x^\top H_0x\le x^\top Gx+\sqrt{\mathcal E}.
  \tag{A.12}\label{frame:12}
\end{equation*}
In particular if an estimate of the smallest eigenvalue with error $\le1/32$ is below $1/4$, then
$\mathcal E>1/32$. Otherwise $G\succeq I/8$.

The uniform bound is $\|\psi\|_\infty\le n^{22}$. At the root
\begin{equation*}
 \mathcal E_{\rm root}\le (2N)^2\rho^{2N} n^{18}<n^{-1000}.
  \tag{A.13}\label{frame:13}
\end{equation*}
Here are details of the analytic cancellation. Expand $\exp(z^\top v-\|z\|^2/2)$ in monomials
$z^\alpha/\sqrt{\alpha!}$ for real $z$. Its coefficient functions are orthonormal for standard Gaussian
measure since the integral of the product of two generating functions is $\exp(z^\top z')$. They span
all polynomials by their leading terms. For completeness, a square-integrable function orthogonal to
them has zero Gaussian-weighted exponential transform by its power series, justified on complex compact
sets by Cauchy--Schwarz against Gaussian exponential moments. Evaluating on imaginary arguments gives
the zero Fourier transform of an integrable density. Convolution with every centered Gaussian is then
zero by the explicit Gaussian Fourier integral and Fubini. Testing against continuous compactly
supported functions and taking the variance to zero proves the density vanishes. Averaging the
generating function by $\mathcal U_t$ replaces $z$ by $tz$, so degree $j$ receives multiplier $t^j$.
The constant cancels in \eqref{frame:11}, degrees 1 through $N-1$ vanish, and all remaining multipliers
have magnitude at most $2N\rho^N$. Sum squares over matrix entries and use $\|H_f\|_F\le n^9$ to get
\eqref{frame:13}. These coefficients are used only in the proof.

Write $d_f(y)=g_f(y)^\top y-F^\sharp(y)$. Define the tangent potential using the unknown $q$ only for
analysis.
\[
 \mathcal L=\sum_i\gamma_i[F^\sharp(q)+\mathcal A_{\tau_i}(d_f-g_f^\top q)],
 \qquad
 b_0=\sum_i\gamma_i\tau_i\,\mathcal A_{\tau_i}[H_f(y)y].
\]
Each bracket is nonnegative by convexity. At the root, $\mathbb E d_f(W)=\operatorname{tr}H_0-\mathbb E
F^\sharp(W)$ by integration by parts. Equations \eqref{frame:3}, \eqref{frame:6} and
$\|q\|\le1280d\sqrt\lambda$ give $\mathcal L_{\rm root}\le29d$. Differentiating at fixed $S$ gives
\begin{equation*}
 \nabla_M\mathcal L=b_0-\eta Gq,\qquad
 b_E:=\nabla_M\mathcal E=\mathbb E[C_1^{-1/2} Z\,\psi(M+C_1^{1/2}Z)] .
  \tag{A.14}\label{frame:14}
\end{equation*}
The first identity uses $\nabla d_f(y)=H_f(y)y$. The second differentiates the outer Gaussian density.
Section~\ref{sec:7} estimates $b_0,b_E,G$ and $\nabla_M G$ without $q$.

\subsubsection{The scalar law and restoration of the covariance}\label{sec:5.2}

Given $w$ with $\|w\|\le9/B$ and $S+ww^\top\preceq I/2$, set $M'=M+wz$, $S'=S+ww^\top$. First consider
the \emph{signed} density $(1+z/L_0)\varphi(z)$, with $\varphi$ the standard normal density. For any
fixed integrand of polynomial growth in use here, let $A=\mathcal A_t h$ and $A'$ be the same average
at the child. Then
\begin{equation*}
 \int (A'-A)(1+z/L_0)\varphi(z)\,dz=L_0^{-1} w^\top\nabla_M A .
  \tag{A.15}\label{frame:15}
\end{equation*}
The normal part restores the covariance lost in $S'$. The linear part integrates by parts in $z$ and
then differentiates the restored expectation in $M$. This works also at $t=1$ with the fixed integrand
$\psi$. No marginal normality of the biased path is needed.

To sample a genuine probability law use $m=4096\nu^2$ nodes, $L_0=4\sqrt m$. Let $J_m$ have zero
diagonal and consecutive symmetric off-diagonals $\sqrt{1},\ldots,\sqrt{m-1}$. Let $(z_i,p_i)$ be its
eigenvalues and the squared first coordinates of their unit eigenvectors. They satisfy $|z_i|\le2\sqrt
m$ by the row sums, $\sum p_i=1$, and
\[
                  \sum_i p_i z_i^j=\mathbb E Z^j\qquad(0\le j\le2m-1).
\]
Indeed the generating functions in \S\ref{sec:5.1} in one variable give an orthonormal basis of
polynomials $h_i$. Differentiating the generating function shows that multiplication by $z$ has entries
$\sqrt{i+1}$ between levels $i,i+1$. The normal moment counts weighted walks from level zero back to
zero. A walk visiting level $m$ needs at least $2m$ steps. The stated moments are consequently
$(J_m^j)_{11}$ by the spectral theorem. The algorithm samples the nodes with masses $p_i(1+z_i/L_0)$,
all positive and summing to one. Indeed the first coordinate of an eigenvector cannot vanish by the
three-term recurrence, and $1+z_i/L_0\ge1/2$. This agrees with the signed law on polynomials through
degree $2m-2$.

\noindent\textbf{Why this many moments suffice.}\enspace We need the drift only for the scalar
functions $A'(z)$ in \eqref{frame:15}, including their fixed linear
combinations with old matrix coefficients. By the bounds of \S\S\ref{sec:2}, \ref{sec:5.1} and
\ref{sec:7.4}, the $L^2$
norm of the inner integrand under its child Gaussian at $z$ is bounded by $n^{800}(1+|z|^4)$, including
weights. For example $\|M\|\le n^6$, $\|q\|<n^3$, $\|H_f\|_F\le n^9$, $\psi\le n^{22}$, and the tangent
has at most quadratic growth. The old matrix coefficient has norm below $n^{470}$. These bounds hold
along the whole scalar line before any child guard. Differentiating $m$ times along the mean of this
Gaussian multiplies its density by a univariate monic Hermite polynomial with $L^2$ norm $\sqrt{m!}$
and the $m$-th power of the whitened speed. This follows by the density ratio generating function in
\S\ref{sec:5.1}. The speed is at most $\sqrt2\|w\|$. Thus Taylor's remainder after degree $m-1$ is
bounded by
\[
 n^{800}(1+|z|^4)\frac{(\sqrt2\|w\||z|)^m}{\sqrt{m!}}.
\]
For both the positive law and the absolute signed measure the integral of $(1+|z|^4)|z|^m$ is at most
$n^{10}(4\sqrt m)^m$. For the discrete law use its support. For the other use $|1+z/L_0|\le1+|z|$ and
$\|Z\|_p\le\sqrt p$ at the next even moment above $m+5$, from the Gaussian moment recurrence. Here
$m\ge 8$ and $m\le1024\lambda$. By $m!\ge(m/e)^m$ (integrate $\log x$), the sum of the two errors is at
most
\[
 2n^{810}\left(4\sqrt{2e}\,\frac9B\right)^m
 \le 2n^{810}(32\sqrt\lambda)^{-m}<n^{-1100},
\]
since $m\lfloor\log_2\lambda\rfloor\ge4096\lambda$. This is the reason for the smaller $L_0$. Matching
moments of the raw signed law to all orders would be impossible. Section~\ref{sec:7.4} implements the
finite rule by private bits.

\subsubsection{Paying for a covariance column with one inverse difference}\label{sec:5.3}

The prediction metric connects the two endpoint updates of $D$ with the covariance charge. Set
$R_0=D^{-1}$ and $R_1=D_+^{-1}$ as in the table in \S\ref{sec:1}. Both act in the mean coordinates. At
a usable parent put
\[
 \begin{gathered}
 U=G^{-1},\qquad V=(G+R_0)^{-1},\qquad \zeta=2^{-10},\qquad \xi=\zeta/32,\\
 A_e=\xi B^2 S-\zeta V,\qquad P_e=\exp(A_e).
 \end{gathered}
\]
At the parent the scalar used in the accounting is $\mathcal M=\operatorname{tr}P_e$. Until the child
has passed its curvature test use instead the \emph{affine} child value
\begin{equation*}
 \mathcal M_{\rm lin}'=\operatorname{tr}P_e+\langle Q,G'-G\rangle,
 \qquad Q=\zeta V P_e V .
  \tag{A.16}\label{frame:16}
\end{equation*}
Here $G'$ is the true new Gaussian average. Even a bad child has $G'\succeq0$ and $VGV\preceq
V\preceq8I$, so this scalar is at least $(1-8\zeta)\operatorname{tr}P_e$. The price uses $Q$ at the
parent. The updated $D_+$ and the prospective direction are both unknown when computing it.

\noindent\textbf{Column estimate.}\enspace Let $u=z'_X-c_j$ be the second displacement from
\S\ref{sec:4}. The denominator $a_u=1+\sqrt{1+u^\top
K_j u}$ is computed with the \emph{measured} metric in both columns. With $v_j=K_j u/a_u$ and $\widehat
V=(\widehat G+R_0)^{-1}$, compare
\[
 \underbrace{z=\frac{V R_0u}{a_u}}_{\text{true inverse, for analysis}}
 \qquad\qquad
 \underbrace{\widehat z=\frac{\widehat V R_0u}{a_u}
              =\widehat G^{-1}v_j}_{\text{measured inverse, before rounding}}.
\]
Thus the analytic column keeps the actual displacement and denominator. When $\widehat G=G$, both
columns equal $Uv_j$. The recorded update is a rounding of $\widehat z/B$. Set
\[
 W=zz^\top,\qquad L_D=V(R_0-R_1)V .
\]
Direct multiplication gives
\[
 (D+G^{-1})^{-1}=G V R_0,\qquad
 R_0-R_1\succeq\frac{R_0uu^\top R_0}{1+u^\top R_0u}.
\]
The latter follows by deleting the first endpoint update and reducing $2uu^\top$ to $uu^\top$ before
inversion, then multiplying out the rank-one inverse formula. Inversion reverses positive definite
order by conjugating and diagonalizing. As $R_0/9\preceq K_j\preceq R_0$, this proves
\begin{equation*}
 W\preceq 9L_D,\qquad L_D\preceq V R_0 V\preceq V\preceq8I.
  \tag{A.17}\label{frame:17}
\end{equation*}
In particular $\|z\|<9$. This uses the parallel sum of $G$ and $R_0$ without an eigenspace comparison
for the noisy denominator. The corresponding estimate with $v_j$ built from $R_0$ alone would need a
generally invalid comparison of two rank-one matrices with different ranges.

\noindent\textbf{Settlement.}\enspace At a usable child set $V'=(G'+R_1)^{-1}$ and $E=V'-V$.
Multiplication in the given order yields
\[
 E+V(G'-G)V=L_D+E(G'+R_1)E\succeq L_D+E^2/8 .
\]
Neither inverse commutes in general with the other one. With $X=\xi W-\zeta E$ we have
$\|X\|\le72\xi+8\zeta<1/8$, since $0\preceq V,V'\preceq8I$. Also $(A-B)^2\preceq2A^2+2B^2$ by
positivity of $(A+B)^2$. Therefore
\begin{equation*}
 \begin{aligned}
 X+X^2 &\preceq (\xi+144\xi^2)W-\zeta E+2\zeta^2 E^2\\
 &\preceq \zeta V(G'-G)V .
 \end{aligned}
  \tag{A.18}\label{frame:18}
\end{equation*}
Indeed $9(\xi+144\xi^2)<\zeta$ and $2\zeta^2<\zeta/8$. Equation \eqref{frame:18} charges the new column as
soon as the prediction data change.

\noindent\textbf{Trace estimate.}\enspace For symmetric $A,\Xi$ with $\|\Xi\|\le1/8$,
\[
 \operatorname{tr} e^{A+\Xi}\le\operatorname{tr}e^A+
 \operatorname{tr}(e^A \Xi)+\operatorname{tr}(e^A \Xi^2).
\]
Indeed the derivative of the exponential at $B$ in direction $Y$ is $\int_0^1 e^{(1-r)B}Y e^{rB}\,dr$,
by expanding the exponential and integrating powers. Pairing this derivative with $X$ defines a
positive symmetric bilinear form on symmetric matrices. In an eigenbasis of $B$ the coefficient on
entry $ij$ is $\int_0^1 e^{(1-r)b_i+rb_j}dr\le(e^{b_i}+e^{b_j})/2$. Hence the quadratic form at $X$ is
bounded by $\operatorname{tr}(e^B X^2)$.

Along $B=A+t\Xi$ let $g(t)=\operatorname{tr}(e^B \Xi^2)$. By Cauchy--Schwarz for this form,
$|g'|\le\sqrt{g\operatorname{tr}(e^B \Xi^4)}\le\|\Xi\|g$. The second derivative of
$\operatorname{tr}e^B$ is at most $g(t)\le e^{1/8}g(0)$ on $[0,1]$. Integrate twice and use
$e^{1/8}/2<1$.

Use this estimate with the symmetric increment $X$ in \eqref{frame:18} at $A_e$. Then
\[
 \operatorname{tr}\exp(A_e+X)\le\operatorname{tr}P_e+\zeta\langle V P_e V,G'-G\rangle
 =\mathcal M_{\rm lin}' .
\]
In particular the new trace can replace the affine scalar without increasing it in exact arithmetic.

\noindent\textbf{Rounding and test order.}\enspace Record $w$ within $n^{-4000}$ of $\widehat z/B$,
evaluating $v_j$ from the stored data. The displayed
expression for $\widehat z$ follows by the same parallel sum identity with $\widehat G$. When
$\|\widehat G-G\|\le n^{-11000}$ and both inverses are guarded by 8, the error $\|\widehat z-z\|$ is at
most $192n^{-11000}$, since $\|R_0u\|/(1+\sqrt{1+u^\top K_j u})\le3$. This follows from $\widehat
V-V=\widehat V(G-\widehat G)V$. Also $\|\widehat G^{-1}-U\|\le64n^{-11000}$ and $\|v_j\|\le1$. Thus
$\|Bw-z\|<n^{-3900}$ for the trace and $\|w-Uv_j/B\|<n^{-3000}$ for the drift.

Use the \emph{actual} sums $S=\sum ww^\top$, $M=\sum w z_{\rm coin}$ throughout. Replacing $W$ by
$B^2ww^\top$ in the exponential changes its argument by norm below $n^{-3800}$.

At every auxiliary slot first test the lower guard. On failure leave \eqref{frame:16} in place. On a pass
settle the trace and stop the copy if $\|S\|\ge1/4$. This last test is exact on stored data. Through
any proposed draw from an active parent, $\|S+ww^\top\|\le1/4+81/B^2<1/2$. Explicitly verify this and
$\|w\|\le9/B$ before drawing. For an active parent, \eqref{frame:17} and the rounding bounds guarantee
both pre-draw tests on accurate data in the correct bin. Along the preceding argument perturbation the
largest eigenvalue is below $257\lambda$ since $\xi B^2=512\lambda$. The derivative formula above
bounds the trace error by $d\exp(257\lambda)n^{-3800}<n^{-3000}$. Thus an allowance $n^{-100}$ added to
\eqref{frame:16} on \emph{every} draw covers settlement even with rounding. At a covariance stop the
settled trace is at least
\[
 \exp(128\lambda-8\zeta)>n^{150}.
\]
At the root it is at most $d$. This proves the required covariance bound with $B=2^{12}\sqrt\lambda$.

\subsection{Pricing and simultaneous amplification}\label{sec:6}

At each active parent use $U=G^{-1}$ and $Q$ from \eqref{frame:16}. For a matrix function $G$, $(\nabla_M
G)^*Q$ has entries $\langle\partial_{M_k}G,Q\rangle$. Define
\begin{equation*}
 \mathcal W=\mathcal L+n^{30}\mathcal E+n^{-20}\mathcal M,\quad
 c^{\rm ideal}=\frac{1}{\eta H_x}U[b_0+n^{30}b_E+n^{-20}(\nabla_M G)^*Q].
  \tag{A.19}\label{frame:19}
\end{equation*}
The price depends only on the settled parent. In particular the derivative of the affine mark uses the
parent matrix $Q$ held fixed. Use a recorded price $c_j$ within $n^{-3000}$ of this expression, as
justified below. Equations \eqref{frame:6}, \eqref{frame:13} and the initial trace give $\mathcal W_0\le30d$.

At a cut condition on everything through the choice of the recorded direction, including the replies of
every copy. Let $\Delta\mathcal W$ first use the affine child scalar \eqref{frame:16} plus the settlement
allowance at the new state. Equations \eqref{frame:14}--\eqref{frame:16} yield
\begin{equation*}
 \mathbb E[\Delta\mathcal W\mid\text{history through the direction}]
 \le -\kappa v_j^\top(X_*-c_j)+n^{-50},\qquad
 \kappa=\frac{\eta H_x}{B L_0}=2^{-42}H/(\lambda^2\nu).
  \tag{A.20}\label{frame:20}
\end{equation*}
Indeed the gradient being paired with $w/L_0$ is $b_0+n^{30}b_E+n^{-20}(\nabla_M G)^*Q-\eta Gq$. Using
the ideal direction $w=Uv_j/B$ and $q=H_xX_*$ gives the sign and coefficient in \eqref{frame:20}.
Section~\ref{sec:7} bounds the scalar and numerical errors. The affine value includes the $n^{-100}$
allowance before settlement. On a pass \S\ref{sec:5.3} shows the new trace is no greater, and on a
failed test retain the affine value. Acceptance or holding the state changes no term.

\noindent\textbf{Why amplification is valid with arbitrary ties.}\enspace Fix the incoming frame and
one correct bin. Analyze its $k_{\rm rep}$ copies together. In the proof
only, freeze a copy immediately before using data from the first batch whose certified accuracy fails.
If an auxiliary measurement fails after a scalar draw, keep the unsettled affine value of that child.
All other stops also freeze. The measured guard choices are used on accurate data. Define a process for
each copy using the analytical columns \eqref{frame:9} on recorded arguments.
\begin{equation*}
 Z^{\rm pay}=\mathcal W+
 \kappa\left(\frac1\beta+\frac{\|Y_*\|_F^2}2+
            \sum_{\rm cuts} v_i^\top(X_*-c_i)\right)
 +(T-j)n^{-50},
  \tag{A.21}\label{frame:21}
\end{equation*}
where $j$ counts the scalar draws of this copy. At both settled and unsettled times it is at least
$\mathcal W+\kappa j/(2\beta)$ by \eqref{frame:8}. At the root it is at most $32d$ since
$\|Y_*\|_F^2/2\le40Cd/H^2$ and \eqref{frame:1} holds. No target-dependent quantity in \eqref{frame:21} is
computed.

\noindent\textbf{Order of conditioning.}\enspace Synchronize copies by iteration slots, padding
inactive copies. The following order specifies exactly
when the payment changes and which inverse is available.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item \textbf{Before the private draw.}\enspace At the parent \eqref{frame:19} uses $U$ and $Q=\zeta
V P_e V$ from $G,R_0$. Its recorded counterpart uses
$\widehat U,\widehat V$ there. The price is fixed before predicting. Condition now on the full joint
history through both minimizations, all replies, decisions and recorded directions in this slot. In
particular $w$ and $D_+$ are known. Keep the old value of \eqref{frame:21} until the draw. Neither $G'$
nor $V'$ occurs in the price.
\item \textbf{After the draw, before testing the child.}\enspace Each advancing copy uses its own
independent private scalar. Enter its cut payment and increment $j$,
consuming one $n^{-50}$ reserve. Evaluate $\mathcal L',\mathcal E'$ at the recorded new state and use
$\mathcal M_{\rm lin}'+n^{-100}$ in $\mathcal W'$ with the old $Q$. This affine value is nonnegative
even for a child whose inverse will never be used. By \eqref{frame:20} the conditional expectation of each
updated factor in \eqref{frame:21} is at most its previous value. Given the history in step 1 the
objective is fixed, so these unsettled factors are functions of separate fresh coins. Inactive factors
are constant. The conditional expectation of their product therefore factors.
\item \textbf{After the child test.}\enspace At a measurement miss freeze analytically before using
the bad data. At a lower-test failure retain the
affine value and stop. Only on an accurate pass may the trace formed with $V'=(G'+R_1)^{-1}$ replace
the affine value with its allowance, by \S\ref{sec:5.3}. Then test the covariance threshold. Such
settlements, holds, acceptances and freezes can only decrease or preserve each nonnegative factor, even
when the replies depend jointly on several copies.
\end{enumerate}

Induction over the finitely many slots bounds the terminal expected product by the product of the
initial values. The conditioning never includes the future event that all measurements are accurate.
Analytically frozen copies may continue to run in the actual joint history. For deterministic
nonanticipating reply rules a fixed objective and the finite private bit strings suffice to define the
histories. Randomized reply rules can use independent private randomness with measurable transitions,
or one may condition on a fixed realization of that randomness.

In the absence of measurement misses, an unfinished copy either stops for low curvature, stops for the
covariance threshold, or runs out of iterations. The first two have $\mathcal W>n^{28}$ by
\eqref{frame:12} or the trace bound. The last has $j\ge T-N_{\rm acc}\ge T/2$ and hence
\[
 Z^{\rm pay}\ge \frac{\kappa T}{4\beta}\ge 2^{14}D_0^2\ge 2^{14}d .
\]
Thus all copies failing with no misses has probability at most $(32/2^{14})^{16\lambda}\le n^{-100}$ by
Markov's inequality on the product. This replaces sequential repetition. For comparison, independent
randomness in the proposal batches alone would not justify multiplying the success probabilities, since
replies can depend on all the proposals.

The depth balance can also be read off before substituting constants. Acceptances cost $O(\lambda H)$
per solve. The cut cost scale is $O(d B L_0/(\eta H_x)+Cd/H^2)$ by \eqref{frame:8} and \eqref{frame:20}. The
first term is $O(d\lambda^2\nu/H)$ and the second is smaller at \eqref{frame:1}. Balancing gives
$H\asymp\sqrt{d\lambda\nu}$. Only the doubling count adds another factor of $\lambda$.

For the root and timeout inequalities explicitly, $H^2\ge D_0^2\lambda\nu$, so $\kappa T/(4\beta)\ge
2^{14}D_0^2$. Also $\kappa(1+40Cd/H^2)\le d$ since $H\le 2D_0\sqrt{\lambda\nu}$, $D_0\le 2d$ and
$C/H\le1024/\sqrt\nu$. In particular the factor penalty has the required slack.

\subsection{Uniform implementation and error bounds}\label{sec:7}

This section gives one deliberately loose polynomial implementation. Exact Gaussian integrals, the best
law, $q$, the true gap and all exact potentials are proof objects. All sampled results are recorded at
inverse-polynomial precision. The only quantities needed from an oracle are relative values of the
extension. At each physical entry and output check $R^\top R\succeq n^{-4}I$ and $\|x\|+\|R\|_F\le n^3$
by rational elimination and squaring nonnegative sides. The meshes used in the concentration argument
are only for analysis.

\subsubsection{Oracle boundary and the auxiliary batch}\label{sec:7.1}

A value batch includes $f(0)$, subtracted before rounding. For subgradients put $u=\pi p$ and query the
$m_r=n^{100000}$ interior points $t_j u$ with $t_j=(j+1/2)/m_r$, $0\le j<m_r$. Use
\[
 r_p\left(2+\frac1{m_r}\sum_j g_{t_j u}^\top u\right).
\]
All interior subgradients have norm at most one by testing small displacements in both signs. The
slopes of $f(tu)$ are monotone in $t$, between $-1$ and 1. The midpoint choice in each cell lies
between the two extreme one-sided slopes there, as does the average increment slope.

The cell oscillations sum to at most 2 by monotonicity. Thus the absolute error is at most $2r_p/m_r$
for every joint reply rule. If $u$ is approximated, use an inward rounded point and add $r_p$ times the
endpoint error by Lipschitzness. Retained scalar replies can be rounded by bisection on bounded
intervals. The baseline and all rays in a slot are simultaneous.

The following formulas first use ideal extension values. For a specified $y$ draw a smoothing
innovation $Z'$ independent of the variables determining $y$. Use the Hessian observation
\begin{equation*}
 \widehat H(y)=\frac{A}{\sigma^2}e(x+Ry+\sigma Z')\,
 R^\top(Z'Z'^\top-I)R+A\mu R^\top R+\Gamma .
  \tag{A.22}\label{frame:22}
\end{equation*}
Its conditional expectation is $H_f(y)$ by differentiating the physical smoothing density twice.
Importantly, this uses the independent physical noise even for a Hessian evaluated inside another
average. Conditional on $M,S$ the auxiliary batch needs these measurements.

\begin{itemize}
\setlength{\itemsep}{.25em}
\item At each $\tau_i$, draw $Y=\tau_i M+C_{\tau_i}^{1/2}Z$. Use $\widehat H(Y)$, $\widehat H(Y)Y$ and the
tensor with slices $\tau_i(C_{\tau_i}^{-1/2}Z)_k\widehat H(Y)$. Weight these by
$b_i,\gamma_i\tau_i,b_i$, respectively. Their expectations summed over nodes are $G,b_0,\nabla_M G$.
The last identity differentiates the density with respect to its mean. Storing the tensor permits
contraction with the subsequently computed $Q$.
\item Draw a shared outer $V=M+C_1^{1/2}Z$. Define $\tau_0=0$, $d_0'=1$, $d_i'=-l_i$ for $1\le i\le N$. For
each of two probes independently choose $I$ uniformly in $\{0,\ldots,N\}$ and draw fresh inner $Y'$ and
smoothing $Z'$. Form
\[
 W=(N+1)d_I'\,\widehat H(\tau_I V+\sqrt{1-\tau_I^2}\,Y').
\]
Compute the vector
\begin{equation*}
 (C_1^{-1/2}Z)\langle W_1,W_2\rangle .
  \tag{A.23}\label{frame:23}
\end{equation*}
Conditionally on $V$, the two ideal observations are independent with mean $R_f(V)$ for the same fixed
objective. Thus \eqref{frame:23} has expectation $b_E$ by \eqref{frame:14}. All points are chosen before
either reply. Squaring a single noisy probe adds a variance term. Independent outer draws would remove
the conditional square. Sharing the inner noises would also break the factorization.
\end{itemize}

The protection in \eqref{frame:12} uses the exact nonnegative $\mathcal E$. No sampled scalar is assumed
nonnegative. Deterministic errors from rays and rounding are bounded on the full batch below. In
particular the independence argument concerns the ideal observations and requires no independence of
the chosen subgradients.

For a concrete failure of the independent-outer variant, take the one-node illustration
$H_f(v)=1+\tfrac12\sin v$ in one dimension. This is a bounded positive Hessian. Its residual is
$R_f(v)=-\tfrac12 e^{-(1-\rho^2)/2}\sin(\rho v)$. At $M=S=0$ the square of the outer average is zero
and its mean derivative is zero. After a step with $0<w^2<1/2$, the new outer average is a nonzero
constant times $\sin(\rho wz)$ as a function of the scalar $z$. Its square has strictly positive
expectation even under the untilted scalar. Thus \eqref{frame:15} would already fail at this first step
for the square of the outer average. The conditional square avoids this extra drift.

\subsubsection{One ordinary pool for every local gradient}\label{sec:7.2}

At the proposal $(u_c,P_c)$ draw $W,Z'$ and get $e(x+R y+\sigma Z')$ at $y=u_c+P_cW$. For $(u,P)$ in
the local region define
\[
 V=P^{-1}(y-u),\quad
 Q_{\rm loc}=\frac{\det P_c}{\det P}\exp[(\|W\|^2-\|V\|^2)/2].
\]
Weight the extension value by $A Q_{\rm loc}$ for the value and multiply further by
\[
 \big(P^{-1}V,\ \operatorname{sym}(P^{-1}(VV^\top-I))\big)
\]
for the gradient. These are the likelihood ratio and derivatives of the candidate log density at a
fixed $y$. Add the known term $A\mu(\|x+Ru\|^2+\|RP\|_F^2)/2-\log\det P$ and its gradient. The exact
expectations give $J,\nabla J$. Use a separate pool for the current point in the same round.

For a dimension-uniform moment bound put $m=P_c^{-1}(u-u_c)$, $\Sigma=P_c^{-1}P^2P_c^{-1}$. Then
$\|m\|\le16r\sqrt\lambda$ and $\|\Sigma-I\|_F\le32r+256r^2<.032$ by expanding the two factors. In an
eigenbasis with eigenvalues $s_i$, completing each one-dimensional square gives
\[
 \log\mathbb E Q_{\rm loc}^4
 =\sum_i\left[-\frac32\log s_i-\frac12\log(4-3s_i)
                    +\frac{6m_i^2}{4-3s_i}\right].
\]
The log terms together vanish to first order at 1 and are at most $10(s_i-1)^2$ by bounding their
second derivative on this interval. Hence the sum is at most $10(.032)^2+7(16r)^2\lambda<\log n$. This
is where the extra $\sqrt\lambda$ allowed in the mean costs only a fixed polynomial in the batch.

\subsubsection{Explicit finite sampling budgets}\label{sec:7.3}

Use $n^{160000}$ rows per pool or node, with independent rows before deterministic oracle
perturbations. Guard $\|M\|\le n^6$ (automatic with $T<n^4$, $\|w\|\le1$ and $|z|\le2L_0$), $0\preceq
S\preceq I/2$, and the physical and box bounds. The following estimates apply even when the guess of
the optimum value is wrong, provided the proposal passes its guards.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item Every unweighted ordinary entry and every entire scalar entry of \eqref{frame:22}, its three uses above
and \eqref{frame:23} has fourth norm below $n^{200}$. For instance $\|Y\|$ and $\|V\|$ in the auxiliary
experiment are bounded by $n^6$ plus a sum of at most three Gaussian norms. The extension satisfies
$e(p)\le3(1+\|p\|)$. The score in \eqref{frame:22} costs at most $n^9(1+\|Z'\|^2)$ before the extension.
The product in \eqref{frame:23} costs two such scores, $(2N+2)^2$, a Frobenius pairing and one additional
normal factor. In the ordinary pool use $\|P^{-1}\|\le16$ and the box radii $\le n^2$. These bounds
give the stated margin, for example using $\|\|Z\|\|_{p}\le\sqrt{pd}$ for even $2\le p\le64$ from the
Gaussian moment recursion and the triangle inequality in $L^{p/2}$. By Cauchy--Schwarz a weighted
ordinary entry has second norm at most $n^{201}$.
\item Set whole summands to zero, keeping the fixed denominator, for rows outside the coordinate window
$[-n,n]$ and clip the ordinary log ratio to $[-48000\log n,48000\log n]$ before exponentiating. The
window bias is below $n^{-30000}$ by Cauchy--Schwarz and the Gaussian tail. Above the upper cutoff the
bias is at most $n^{201}(n/n^{192000})^{1/2}$ by the fourth moment and Markov. Raising the tiny ratios
to the lower cutoff costs $\le n^{200-48000}$. These bounds also cover single-point comparison pools.
\item On this window all clipped scalar entries, and their Lipschitz bounds in the local candidate and in the
sampled coordinates inside the window, are below $n^{48300}$. Indeed the normal norms are $\le n^2$,
the extension is 5-Lipschitz, and derivatives of the ordinary log ratio use $P^{-1}$ and at most
quadratic polynomials in $V$. The exponential after clipping is $n^{48000}$-Lipschitz. Use Frobenius
error $n^{-300000}$ for the ramp and for the roots and inverse roots of $C_t$ on $[1/2,1]$ by
\S\ref{sec:7.5}. Matrix and vector sums here have fewer than $n^{10}$ terms per row. The bound includes
perturbations of a relative extension value and of the known correction.
\item For a bounded variable in $[-K,K]$ the average of $m$ independent copies has deviation $t$ with
probability at most $2e^{-mt^2/(2K^2)}$. Indeed the log moment generating function of the centered
variable has second derivative equal to a tilted variance, bounded by $K^2$. Integrate twice, use
independence and optimize exponential Markov in both signs. Use $K=n^{48300}$ and $t=n^{-12000}$. For
the ordinary pool apply the bound on a theoretical mesh of spacing $n^{-80000}$ of the feasible region.
Its log size is $O(d^2\log n)$ by subdividing a containing cube into cells of diameter at most this
spacing and taking one point per occupied cell. Interpolate the clipped expectations and the sample
sums by the same Lipschitz bound. This union bound covers every adaptive local iterate. Auxiliary data
require only a union over the polynomial number of entries. No mesh is constructed.
\item For finite coins use a grid of mesh $\Delta\le n^{-300000}$ within a factor two of that value. On
$[-n,n]$ put masses proportional to midpoint normal densities. Round the cumulative probabilities to a
dyadic grid of step at most $\Delta^3$ and use a fixed-length uniform bit string. The law of cells
differs from the rounded continuous normal by $O(\Delta)$ in total variation, including the tail, since
the integral of the absolute density derivative is bounded. Compute each unnormalized mass as cell
width times midpoint density (up to a common normalizing constant) to absolute error $\Delta^3$ before
normalization and use nonnegative rounded masses. The grid has polynomial size. The same discrete
approximation works for the uniform index in \eqref{frame:23}. Couple all draws to the ideal cells,
charging the total failure probability by a union bound. On matching cells, the Lipschitz estimates
give negligible error. Use inward endpoint and reply precision $n^{-300000}$ and the ray count of
\S\ref{sec:7.1}. On the window each $r_p\le n^{30}$, so even after the maximal clipped weight and the
two factors in \eqref{frame:23} the deterministic error is below $n^{-30000}$. Each ideal probe can be
perturbed with knowledge of all the other probes. The bound is pathwise.
\item The number of guesses (bins) is below $n^{541}$. Including repetitions, slots, coordinates, nodes and
all solves, there are fewer than $n^{600}$ pools and fewer than $n^{161000}$ scalar random coordinates
before ray expansion. Conditional on any past the fresh ideal pools obey the same bounds. Combining the
preceding estimates yields total failure probability below $n^{-1000}$ for the sampling tolerances.
Equivalently one can union bound first misses at guarded requests. We can use joint errors $n^{-11000}$
for $G,b_0,b_E,\nabla_M G$ and ordinary values and gradients, including summation and evaluation errors
by using guard digits. Each oracle row costs at most two extension endpoints plus any shared baseline
or the midpoint rays. Even counting \emph{all rounds together}, $n^{270000}$ bounds the number of
queries in this direct Euclidean algorithm. The value implementation with
errors at most $n^{-300000}$ per relative value obeys the same row bound,
since $2n^{30+48300-300000}<n^{-30000}$ with room for the other perturbations.
The larger number of original calls after composition is accounted for
in \S\ref{sec:high}.
\end{enumerate}

All bounds are for fixed exponents. The sampling proof involves no factor of the dimension of a
polynomial space of degree $N$.

\subsubsection{Finite guards, prices and scalar coins}\label{sec:7.4}

At each visited state retain the symmetrized rational measurement $\widehat G$. Abort the copy if
$\|\widehat G\|_F\ge n^{100}$. On accurate data the bound follows from \eqref{frame:11} and $\|H_f\|_F\le
n^9$. Before inversion, approximate $\lambda_{\min}(\widehat G)$ to absolute error at most $1/64$ by
bisection and pass if the result is at least $1/4$. Use the other $1/64$ of the allowance for
measurement. Indeed the Rayleigh minimum changes by at most $\|\widehat G-G\|\le n^{-11000}<1/64$ on
accurate data. The total error against $\lambda_{\min}(G)$ is at most $1/32$. By \eqref{frame:12} a
failure forces $\sqrt{\mathcal E}>7/32$, while a pass gives $\lambda_{\min}(G)\ge7/32$ and
$\lambda_{\min}(\widehat G)\ge15/64$. Also check $\widehat G\succeq I/8$ exactly before use.

For bisection start from $[-n^{100},n^{100}]$ and use positive semidefiniteness after a scalar shift.
For exact PSD tests one can eliminate a positive diagonal pivot by a Schur complement, rejecting a
negative diagonal or a nonzero entry in a zero diagonal row. Check exact $S\prec I/4$ before continuing
and the proposal bounds of \S\ref{sec:5.3} before sampling. Check $\|M\|\le n^6$ at visits. It follows
already from $T<n^4$, $\|w\|\le1$ and the scalar support bound.

For $U$ and $V$ the inverse difference identity gives measurement errors below $128n^{-11000}$ at
active parents. Compute $Q$ by replacing $G$ in \eqref{frame:16} by $\widehat G$ everywhere. The exact and
recorded exponential arguments have top eigenvalue at most $128\lambda$ at active parents, bottom
eigenvalue at least $-8\zeta$. The same holds on their connecting segment. The exponential derivative
in \S\ref{sec:5.3} bounds the error amplification in Frobenius norm by $\exp(128\lambda)$. This leaves
joint error below $n^{-10000}$ in $Q$ and $\|Q\|_F<n^{470}$. A stopped large trace need never be
computed. The analytic bounds on $H_f,\psi$ and Gaussian moments give $\|b_0\|,\|b_E\|,\|\nabla_M
G\|_F\le n^{100}$.

The price \eqref{frame:19} has norm below $n^{1000}$ and can be recorded to norm error at most $n^{-3000}$
since $\eta^{-1}<n$, $H_x\ge1$. Abort on a recorded price of norm exceeding $n^{1500}$. Use the
recorded $\widehat G$ itself in the two prediction problems. There is no need for the prediction to be
continuous in the empirical price or metric. The recorded direction $w$ uses the precision of
\S\ref{sec:5.3}. Keep exact dyadic sums for $S,M$.

\noindent\textbf{Computing the small quadrature rule.}\enspace Here $m=O(\lambda)$, and precision
polynomial in $\lambda$ in bits is enough. The characteristic
polynomials of the leading blocks of $J_m$ are $p_0=1,p_1=x,p_{j+1}=x p_j-jp_{j-1}$ by expansion. Each
eigenvalue is simple since the first coordinate determines the rest of an eigenvector by recursion and
cannot vanish. The product of all squared pairwise gaps is a nonzero integer. Indeed the product is a
symmetric polynomial with integer coefficients in the roots and hence an integer polynomial in the
elementary symmetric functions. To see the latter assertion, subtract the appropriate product of
elementary symmetric functions to cancel the largest lexicographic monomial and all its permutations.
Its sorted exponents are $a_1\ge\cdots\ge a_m$ and the product uses powers $a_j-a_{j+1}$ with
$a_{m+1}=0$. Repeat within the fixed degree. All the gaps are at most $4\sqrt m$, so the minimum gap is
at least $(4\sqrt m)^{-m^2}$.

To bisect for each ordered root, the count of eigenvalues below a rational shift $x$ is the negative
index of $J_m-xI$. Congruence by $\operatorname{diag}(1,1,1/\sqrt{2!},\ldots,1/\sqrt{(m-1)!})$ makes
its entries rational. Inertia counts dimensions of maximal negative and positive subspaces by
diagonalization, so symmetric elimination preserves the count. If all available diagonals are zero but
an off-diagonal is nonzero, a sum of two coordinate vectors supplies a nonzero pivot. Zero rows can be
discarded. Bisection to any polynomial number of bits thus costs polynomial arithmetic including any
equality at a root.

The weights are $p_i^{\rm mass}=(\sum_{j=0}^{m-1}p_j(z_i)^2/j!)^{-1}$ by the eigenvector recursion. On
$|x|\le3\sqrt m$ the polynomials and their derivatives are bounded by $(10m)^{2m}$ by induction. The
denominator is at least one. Thus $O(m^2\log(2m)+10000\lambda)$ bits with a sufficiently large constant
suffice to round nodes to dyadics and the tilted cumulative masses to a common dyadic mesh with node
error and total variation error at most $n^{-5000}$. Use nonnegative normalized approximants before
cumulative rounding. A fixed-length uniform bit string samples the result. Rounding may enlarge the
support bound by at most $n^{-5000}$. This is the sole private scalar draw for a cut.

On its support, the weighted one-step expectations and their first derivatives in $z$ are bounded by
$n^{900}$ from the same moment and score bounds as in \S\ref{sec:5.2}. Hence discretization costs less
than $n^{-3000}$ in \eqref{frame:20}. At the parent the directional and price errors contribute less than
$n^{900-3000}$ by \eqref{frame:14}--\eqref{frame:16} and the guard bounds. Together with the quadrature error
and the $n^{-100}$ settlement allowance these fit $n^{-50}$. This is a one-step estimate on the actual
recorded history. No coupling of long trajectories through numerical branching is necessary.

\subsubsection{Polynomial convex minimizations}\label{sec:7.5}

For clarity we describe how to implement all solves to any of the specified inverse-polynomial
tolerances. No convergence claim relies on a small change between successive iterates.

\noindent\textbf{Base projection.}\enspace Both $\mathcal D$ and $K_0$ are products of a mean ball
and a spectral interval intersected with a
Frobenius ball. Their diameters are below $n^4$, and $(0,I)$ and $\mathsf L^{-1}(0,I)$ are centers of
interior balls of radii $1/4$ and $1/(4H)$, respectively. In particular the mean radius in the
normalized box is $1280d/H$, and $C$ is greater than one by a fixed margin. Project the mean radially.
For a symmetric input $Y$ the factor projection is obtained by clipping the eigenvalues of $\alpha Y$
to the prescribed interval, with $\alpha=1$ unless the Frobenius bound is violated. In the latter case
decrease $\alpha$ to achieve equality. Indeed for a squared ball multiplier $t\ge0$ the penalized
squared distance reduces to projection of $Y/(1+t)$ on the interval. In a diagonalizing basis,
off-diagonal entries only increase the squared distance and diagonal entries must lie in the interval.
Complementary equality for the ball then proves optimality. The clipped norm is continuous and
nondecreasing in $\alpha\in[0,1]$ since the floor is positive. The matrix is $\|Y\|_F$-Lipschitz there.

Exact eigenvectors are unnecessary. On $[-K,K]$ a scalar Lipschitz function has a degree-$j$ Bernstein
approximant with uniform error $\le K\,\mathrm{Lip}/\sqrt j$. After rescaling, the polynomial at
$x\in[0,1]$ is the expectation of the function at a binomial proportion of mean $x$ and variance
$\le1/(4j)$. The spectral theorem passes the bound to operator norm, with $\sqrt d$ loss in Frobenius
norm. Evaluate the polynomial by rational arithmetic on rounded rational arguments. On $[0,1]$ the
Bernstein basis weights are nonnegative and sum to one, so rounding the scalar coefficients uniformly
costs at most their maximal error in operator norm. One may use the recursion of successive convex
interpolation on the commuting polynomials in the scaled matrix, with exact rational intermediates and
final rounding. This implements clipping and the ramp, as well as square roots and inverse roots on
intervals separated from zero.

Bisection in $\alpha$ with accurate norm tests suffices. At an ambiguous test the computed radius is
within a prescribed tolerance of the bound. If $P_1,P_2$ are exact clipped factors at ordered
parameters, their ordered nonnegative eigenvalues give $\|P_1-P_2\|_F^2\le|\|P_1\|_F^2-\|P_2\|_F^2|$.
This controls the distance even on flat intervals, including the test at $\alpha=1$. Otherwise shrink
the parameter interval using its Lipschitz bound. To ensure feasibility, if the approximate point is
within $e$ of a feasible point, mix toward the fixed interior center of inradius $s_0$ by $2e/s_0$ for
$e<s_0/4$. The mixed point has room for another $e$ of rounding by convexity. The cost is polynomial in
$1/s_0$ times $e$. This gives arbitrarily accurate feasible base projections with polynomial effort.

\noindent\textbf{Projected steps.}\enspace On a compact convex set of diameter $\le D_b$ for an
objective with reported gradient norms $\le M_b$,
take $m$ projected steps of length $\alpha=D_b/(M_b\sqrt m)$ and average the pre-step points. Use upper
bounds at least one. If gradient errors are at most $e_g$, subgradient inequalities have additional
additive error $e_s$, and feasible projections are within $e_p$ of exact, the gap is at most
\[
 D_b M_b/\sqrt m+D_b e_g+e_s+(2D_b e_p+e_p^2)/(2\alpha).
\]
Indeed expand squared distance to a minimizer, use the projection inequality and add the stated
distance perturbation. Telescope and apply convexity. To achieve gap $\delta$ take the next square
$m\ge(10D_bM_b/\delta)^2$, and each remaining term $\le\delta/10$. In the ordinary optimization apply
this to the \emph{true} $J$ with the uniformly accurate field. The clipped sample estimates need not
themselves be gradients of a convex function.

\noindent\textbf{Further constraints.}\enspace Suppose convex inequalities $h_i(z)\le0$ on the base
have a common point of slack $s_0>0$, which need
not be known. For $0<\delta\le1$ set $\zeta=\min(s_0/4,\delta s_0/(20D_bM_b))$ using the unpenalized
bound. Minimize on the base
\[
 F_b(z)+\frac{4(D_bM_b+1)}{\zeta}\max(0,\max_i h_i(z)+2\zeta)
\]
to gap $\delta/4$ with the enlarged subgradient bound. A comparator formed by mixing the constrained
optimum by $2\zeta/s_0$ toward the slack point incurs no penalty and increases the original objective
by $\le\delta/10$. Since the original objective range is $\le D_bM_b$, the positive tightened violation
is $\le\zeta/4$. This gives true feasibility, rounding slack and original gap below $\delta$.

Extend the negative log of a new cut below 1 by its tangent at 1. All other nonlinear terms have the
bounds of \S\ref{sec:4}. On the base every required bound is polynomial, including the coefficients of
\eqref{frame:7}. For example, $n^{100}$ bounds the unpenalized subgradient norms of the prediction
problems by \eqref{frame:9}, the cut slope bounds and $T<n^4$. The terms containing old prices are
constant in the optimization variables. A bound $n^{50}$ suffices for ordinary true gradients, the
gradients of squared distances at the projection inputs and the coefficients of the additional
constraints. For an ordinary projected step the input lies within $D_b$ of the last feasible point
because the step length times the gradient bound is $D_b/\sqrt m$.

A near-maximizing constraint gives a subgradient with additive error its deficit. For a norm within a
tiny tolerance of zero one may use zero with additive error at most that tolerance. Exact rational
branch tests suffice for the slack quadratics. Compute gradients from \eqref{frame:9} to the necessary
tolerance. After averaging, any final dyadic rounding can be preceded by a sufficiently small mix
toward the interior base center, spending less than half of the remaining additional slack and
objective allowance. One can reduce the requested gap by a factor of two first.

Use the last procedure for the prediction problems (common slack 1), and for the squared-distance
projection in \eqref{frame:7} (slack $n^{-400}/3$). Squared distance divided by two is 1-strongly convex,
so objective error $e_p^2/2$ gives distance $e_p$.

For ordinary optimization, \emph{project each step onto the base intersected with the local ball} by
using the penalty procedure only on the squared-distance objective, with the additional constraint
$\|z-y\|_{\rm loc}-r\le0$ and slack $r$ at $y$. This inner computation uses known distances. Start the
outer steps at $y$. All empirical field calls are then within the proved region. The nesting has depth
one. For example take $D_b=n^4,M_b=n^{50},m=100 n^{2508},e_p=n^{-2600}$ for the ordinary outer steps.
Then $\alpha=n^{-1300}/10$. The available $n^{-2000}$ ordinary errors suffice for gap $n^{-1200}$
because the actual diameter is $\le D_b=n^4$. Indeed the optimization term is $n^{-1200}/10$, the field
term is at most $n^{-1996}$ and the projection term at most $15n^{-1296}$. Smaller tolerances required
in the prediction problems involve only stored data, with no further oracle sampling.

\noindent\textbf{Arithmetic conventions and caps.}\enspace Rationals may be retained for predictions,
constraints, prices and frame updates after the indicated
rounding. The frame products across $4\lambda$ updates have polynomial length with common dyadic
denominators. The sums defining $D,t_i$ use recorded endpoints, and the formula for each $v_i$ can be
stored with its rational input and one square root, avoiding a growing nest of radicals. Inverses of
guarded rational matrices can be computed by elimination. Determinants and minors have polynomial bit
lengths by the product expansion after clearing denominators. The interpolation coefficients can use
the factorial formula or its ratio recursion.

For exponential evaluation on arguments of magnitude $K$ use Taylor truncation with, for instance,
$\lceil100(K+\log(1/e)+1)\rceil$ terms for error $e<1$, by the factorial remainder. The same bound
holds for symmetric matrices of norm $\le K$. Compute logarithms by power-of-two scaling and the series
$2\sum_{j\ge0}t^{2j+1}/(2j+1)$ with $t=(x-1)/(x+1)$ on $1\le x\le2$. No unbounded likelihood is
exponentiated.

All the ranges and inverse error targets here are polynomial in $n$, or require only polynomially many
digits in $n$ for intermediate polynomial evaluations. For example, rational powers in one Bernstein or
Taylor evaluation have degree polynomial in $n$, and can be formed exactly on rounded rational
arguments before final rounding. Sum rounded entries using common denominators or retain guard digits
for the number of terms. Projection and optimization iterations re-round with the indicated feasible
error at each step. These rules use polynomial sequential arithmetic, including the finite grids for
scalar sampling. They make no precision-length claim for the unbounded raw value offset.

Apply the same loop limits on every branch using the a priori bounds. Reject a copy before inversion if
a required test fails, before using an out-of-range price, or on infeasible numerical outputs. Check
feasibility of recorded constraints on rational data. Correct guesses with accurate inputs satisfy the
error margins proved above. On other guesses the program need not determine whether a hidden feasible
point exists. It runs the bounded procedure, discards invalid outputs and never queries outside the
allowed domain. These checks also bound work on erroneous samples.

\subsubsection{An explicit arithmetic cap}\label{sec:work}
We give a loose count to make the composition in \S\ref{sec:high}
quantitative. Count scalar rational operations, comparisons and random
bits. Bounded scalar approximations are implemented as above.
A cap of $n^{3000000}$ suffices for the direct frame procedure.
The following estimates explain the large exponent.

\lead{Optimization}
In all the penalty solves one may use $\delta=n^{-22000}$,
$D_b=n^4$, unpenalized $M_b=n^{100}$ and common slack at least
$n^{-401}$. This $\delta$ suffices even for the prediction accuracy
$n^{-21000}$ and the inner squared-distance projections.
Then $\zeta\ge n^{-22510}$ in the penalty formula, the coefficient
is at most $n^{22616}$ and $n^{23000}$ bounds the enlarged subgradients
since each added constraint has slope at most $n^{50}$.
Use $n^{91000}$ inner steps, with step length $n^{-68496}$, feasible
projection error $n^{-100000}$ and field and supporting-inequality
errors at most $n^{-30000}$. In the projected bound the first term
is $n^{-22496}$ and the projection term is below $2n^{-31499}$.
The sum is less than $\delta/4$. Accuracy $n^{-60000}$ before the
penalty multiplier suffices for constraint comparisons and slopes.
For the norm constraint use the zero slope within this tolerance of
zero, and otherwise divide using absolute input accuracy $n^{-300000}$.
All other tests use rational branches or the smooth formulas above.

\lead{Counting the loops}
Projection inputs have norm at most $n^6$, since each step moves by
at most the base diameter. For the spectral bisections use absolute
accuracy $n^{-300100}$ for function values and parameter intervals.
The squared-norm comparison and the interior mixing argument in
\S\ref{sec:7.5} then give projection error below $n^{-100000}$,
even with inradius $n^{-5}$. For clipping, the ramp and the two
root functions, interval radii and Lipschitz constants are at most
$n^6$. Degree $n^{700000}$ suffices by the Bernstein estimate.
Even the quadratic recursion for polynomial evaluation, including
matrix products, coefficient rounding and bisection, takes fewer than
$n^{1500000}$ scalar operations per projection or matrix function.
Here there are fewer than $n^{10}$ bisection steps, using dyadic
precision for scalar coefficients. The logarithm and exponential
series and the small quadrature rule also fit this bound. In particular
normal density arguments on the window are bounded by $n^2$.

There are fewer than $n^{600}$ pools, and one may charge each such
slot $n^{2510}$ outer steps, each with $n^{91000}$ inner steps.
Even scanning $n^{160000}$ rows at every step and allowing $n^{100}$
further scalar or matrix evaluations per row covers all coordinates,
stored cuts and nodes. The normal grid has fewer than $n^{300002}$
cells and can be built once, with cumulative masses sampled by binary
search. Even scanning the grid for each of $n^{161000}$ scalar draws
fits $n^{500000}$ evaluations in total. The direct rays fit this
count as well. Multiplication by the preceding per-evaluation bound
proves the advertised cap with slack. The rational length argument in
\S\ref{sec:7.5} gives polynomial bit costs for the internal computations.

\subsection{Depth and accuracy of the Gaussian algorithm}\label{sec:8}

At the end of each solve compare \emph{all} feasible candidates by fresh ordinary value pools centered
at the candidates. This includes candidates from wrong guesses. If a correct-bin repetition has
finished and the comparisons are accurate, the selected point has gap below
$n^{-350}+2n^{-2000}<n^{-100}$ from $J_*$. Thus the entry induction continues. From \eqref{frame:21} and
the sampling bounds, a first failure across $4\lambda$ solves has probability at most $4\lambda
n^{-100}+n^{-1000}<n^{-80}$. This uses the bound conditionally at every entering frame, with no union
over hypothetical histories.

Each iteration costs at most two oracle rounds across all bins and repetitions. Allow two extra slots
for terminal settlement and comparison. The cap is
\[
 4\lambda(2T+2)=O(\sqrt d\,\lambda^{5/2}\sqrt\nu)=O(\sqrt d\,L^{11/4}J_L^{-1/4}).
\]
Section~\ref{sec:7} gives one fixed polynomial in $2d/\varepsilon$ for queries and another for work.
The $\varepsilon$ exponent is independent of all interpolation degrees and dimensions. The costs
include initialization and final selection.

On the accurate path, at $A=n$ compare the last law to the halfway interpolation between it and a point
mass at a true ball minimizer $x_*$. The new factor is $R/2$ and the mean is $(x+x_*)/2$. Convexity and
the entropy loss $d\log2$ give
\[
 \mathbb E h(x+RW)-h(x_*)\le 2(g_{\rm out}+d\log2)/n .
\]
By Jensen, the extension bound and the quadratic at $x_*$,
\[
 f(\pi x)-f_*\le[2(.08+\log2)d+5\sqrt d+1/2]/n.
\]
Use an inward rounded projection within $n^{-3}$, keeping the gap below $\varepsilon/2$. The gap is at
most 2 on every fallback or erroneous run. Thus the probability and expectation claims both hold. This
completes the proof of the Euclidean frame theorem.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, formulated the cross-domain mathematical transfers and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript preparation and editing.

\end{document}